\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=15pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype}
\usepackage{fancyhdr,booktabs,xcolor,enumitem,needspace}
\usepackage{hyperref,bookmark}
\definecolor{link}{HTML}{184362}
\definecolor{source}{HTML}{106052}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=source,urlcolor=source,
 pdftitle={Recognition of fixed compact orientable three-manifolds},
 pdfauthor={Saijun Wang},pdfsubject={K3 Problem 3.27(c)},
 pdfkeywords={three-manifold recognition, computational complexity, normal surfaces, finite covers, JSJ decomposition}}
\setlist{leftmargin=*,itemsep=3pt,parsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{mainclaim}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\R}{\mathbb R}
\newcommand{\NP}{\mathsf{NP}}\newcommand{\coNP}{\mathsf{coNP}}
\newcommand{\FNP}{\mathsf{FNP}}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Recognition of fixed compact orientable three-manifolds}
\author{Saijun Wang}
\date{December 20, 2026}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Recognition of fixed compact orientable\\[4pt] three-manifolds\par}
\vspace{9pt}
{\large Saijun Wang\par}
\vspace{3pt}
{\small December 20, 2026\par}
\end{center}

\begin{abstract}
For a fixed compact orientable three-manifold $M$, let $R_M$ denote recognition of $M$ from a triangulation. We propose a proof that $R_M$ lies in $\NP$, also when orientations and a correspondence of boundary components are prescribed. The argument uses a marked fibre in a finite cover of each hyperbolic block. It recovers torus identifications by following homology classes through cuts, using partial cuts for closed graph manifolds. For higher-genus boundary we distinguish the two halves of a hyperbolic double by cohomology in a finite cover. Independently, we show that recognition of the three-sphere reduces in polynomial time to $R_M$ for every nonempty target. For connected spherical targets with solvable fundamental group this reduction is an equivalence. Recognition of any connected spherical target reduces to recognition of the Poincar\'e homology sphere.
\end{abstract}
\smallskip
\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 57K30, 68Q25. Secondary 57K35, 57Q15.\par}
\noindent{\small\textit{Keywords.} Three-manifold recognition, normal surfaces, finite covers, JSJ decomposition.\par}
\section{Introduction}\label{sec:intro}
A triangulation can describe a three-manifold with very little visible evidence of its topology. Even for a prescribed manifold, a surface needed to recognise it may contain exponentially many normal discs. A second difficulty arises after cutting. Small triangulations of the pieces can be found while the identifications of their boundaries are still unknown. We address both difficulties in the recognition problem recorded by Lackenby in the K3 list \cite[Problem~3.27(c), pp.~150--151]{K3}.

For a fixed compact three-manifold $M$ write $R_M$ for the language of triangulations whose underlying spaces are homeomorphic to $M$. In the \emph{oriented labelled problem}, orient each connected component of $M$ and give each connected component of $\partial M$ a distinct name. The input has corresponding data. A homeomorphism must preserve orientations and names. A name specifies a whole surface and carries no parametrisation.
\Needspace{5\baselineskip}
\begin{mainclaim}\label{thm:main}
For each fixed compact orientable three-manifold $M$, both $R_M$ and its oriented labelled version belong to $\NP$.
\end{mainclaim}
The target may be disconnected or reducible. The empty target is recognised directly. There is no bound on the allowed genera of its boundary components as $M$ varies. The verifier and its polynomial depend on $M$. In particular the theorem gives no uniform bound for the homeomorphism problem with both manifolds as input.
\clearpage
\tableofcontents
\medskip

\Needspace{7\baselineskip}
\subsection{Comparisons with the three-sphere}
Write $\leq_m^{\mathsf P}$ for deterministic polynomial-time many-one reduction and $\equiv_m^{\mathsf P}$ for reduction in both directions. Our second result uses no part of the proof of Theorem~\ref{thm:main}.
\Needspace{5\baselineskip}
\begin{mainclaim}\label{thm:compare}
For every nonempty fixed compact orientable three-manifold $M$ one has $R_{S^3}\leq_m^{\mathsf P} R_M$. If $M$ is connected, closed and spherical, then
\[
 R_{S^3}\ \leq_m^{\mathsf P}\ R_M\ \leq_m^{\mathsf P}\ R_{\Sigma},
\]
where $\Sigma$ is the Poincar\'e homology sphere. If in addition $\pi_1 M$ is solvable, then $R_M\equiv_m^{\mathsf P}R_{S^3}$.
\end{mainclaim}
The first assertion is proved below. The upper reductions, including the case of punctured spherical targets, are proved in Theorem~\ref{thm:sphdegree}. In particular, even a polynomial-time recognition algorithm for a single fixed lens space would give one for the three-sphere. We do not separate the two extreme degrees.
\Needspace{5\baselineskip}
\begin{proposition}\label{prop:lower}
If $M$ is nonempty, compact and orientable, then $R_{S^3}\leq_m^{\mathsf P}R_M$.
\end{proposition}
\begin{proof}
Reject an invalid, disconnected, nonorientable or nonclosed input by outputting a fixed no-instance. Otherwise let $X$ be the input and form $X\#M_1$ in one fixed component $M_1$ of $M$, keeping all other components unchanged. Excising two interior tetrahedra after bounded subdivision and matching their boundaries takes polynomial time. A three-sphere gives back $M$.

Conversely, cancel the unchanged components as a multiset of homeomorphism types. Then $X\#M_1\cong M_1$. By the Seifert--van Kampen theorem \cite[Section~1.2]{HatAT}, $\pi_1 X * \pi_1 M_1\cong\pi_1 M_1$. For every finite group $A$, the numbers of homomorphisms into $A$ multiply under free products and are finite and positive here. Thus $\pi_1 X$ has only the trivial homomorphism to each $A$. Residual finiteness of three-manifold groups \cite{HempelRF,AFW} gives $\pi_1 X=1$. Perelman's theorem \cite{Per1,Per2,Per3,MT} gives $X\cong S^3$. No finite group has to be found by the reduction.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Previous work}
Rubinstein's almost normal surfaces and Thompson's thin-position argument led to the recognition algorithm for $S^3$ \cite{Rub,Rub97,Thomp}. Schleimer and Ivanov established the $\NP$ bound \cite{Sch,Iv}. Ivanov's results also cover handlebodies. Lackenby developed polynomial verification methods for product structures, hierarchies and the Thurston norm \cite{Lack}. Lackenby and Yazdi gave algorithms for cutting while retaining cohomological information \cite{LYcut}. These results build on the normal-surface method of Haken \cite{Haken}, coordinate bounds of Hass, Lagarias and Pippenger \cite{HLP}, and the orbit algorithms of Agol, Hass and Thurston \cite{AHT}.

Lackenby and Schleimer gave certificates for ellipticity and for the type of an elliptic manifold \cite{LS}. Jackson gave corresponding results for Seifert spaces with nonempty boundary \cite{Jrec}. Her doctoral thesis also treats closed Euclidean and Nil manifolds \cite[Theorems~4.2.1--4.2.2]{GMJTh}. We explain the additional orientation checks needed when these results are used for individual summands. For lens spaces Kuperberg's polynomial algorithm identifies the parameters under a promise \cite{KupLens}. Section~\ref{sec:degreeIII} explains how to use this promise inside an unconditional reduction. When both manifolds vary, Scott and Short give a geometric algorithm for comparing closed hyperbolic manifolds \cite{ScSh}. Kuperberg gives an elementary recursive bound for the homeomorphism problem for closed oriented three-manifolds \cite{KuperbergER}.

For a hyperbolic target the essential algorithmic input is Baroni's work. His result on fibredness \cite{BarFib} certifies the existence of a fibration. We also use the more detailed results in his doctoral thesis \cite[Chapters~2--5]{Bar} that certify the images of individual curves under monodromy. We give a simultaneous marking argument to identify the return map of a \emph{specified} bundle. The action of the covering group is then detected using a finite collection of conjugacy classes. For a closed Seifert target of Euler number zero, Hempel's examples \cite{GMHem} explain why a comparison by abstract finite quotients alone would be insufficient. We use Wilkes's analysis of the profinite completion \cite{Wil}, with additional tests of integral data in a cover.

The claims about positive certificates do not require a number-theoretic hypothesis. A separate consequence for negative certificates in the spherical case, Corollary~\ref{cor:bs}, is stated with the precise hypothesis used by Baldwin and Sivek \cite[Hypothesis~1.2]{BS}, following the approach of Zentner \cite{Zen}.

\Needspace{7\baselineskip}
\subsection{Why boundary maps enter the certificate}
\Needspace{5\baselineskip}
\begin{example}\label{ex:two}
Let $F$ be a once-punctured torus. Take two copies of $F\times S^1$, with oriented boundary bases $(s_i,f_i)$ given by a section and a regular fibre. Glue their boundaries by the matrix
\[
 A_q=\begin{pmatrix}1&1\\q&q-1\end{pmatrix},\qquad q\ge 2,
\]
whose columns give the images of $s_1,f_1$ in the second basis. Its determinant is $-1$. Each $s_i$ vanishes in the first homology of its block. Thus the gluing gives $qf_2=0$ and $f_1=(q-1)f_2$. The four handle generators remain free, so the first homology is $\Z^4\oplus\Z/q$. Even the two block types together with the absolute intersection number of the fibre slopes, which is one for every $q$, miss the integer $q$.
\end{example}

A marked hyperbolic block must supply the boundary maps of a single homeomorphism. In a Seifert block, choices of section at different ends satisfy one simultaneous equation. A gluing of annuli has a simpler feature. When their ends are named but have no marked points, an integral twist disappears by an isotopy of a boundary circle. For a sphere or disc cut even the positions of the scars can be changed by isotopy. These distinctions determine what information we have to retain at each stage.

\Needspace{7\baselineskip}
\subsection{Organisation of the proof}
Sections~\ref{sec:fibre}--\ref{sec:geomorient} treat the geometric manifolds. For a hyperbolic block we fix a fibred regular cover, encode a filling family on the actual normal fibre and recover the action on the cover. For a closed Seifert manifold we recognise a circle bundle cover before using the additional tests that distinguish its quotients. For a Sol semi-bundle we determine the two end involutions in a torus bundle cover.

Sections~\ref{sec:joint} and~\ref{sec:descent} treat torus gluings. When the ambient manifold has a hyperbolic piece or has nonempty torus boundary, a finite cover permits the use of the images of individual torus lattices in first homology. For closed graph manifolds we use two kinds of partial cut. Keeping just one gluing recovers its signed intersection number and the two section residues. Keeping the gluings incident to one vertex then gives the rational weight at that vertex. Lemma~\ref{lem:nestedguts} ensures that all these computations use the same signed fibre classes.

In Sections~\ref{sec:pairedhyp}--\ref{sec:leafIII} the boundary may have higher genus. We distinguish the two halves of a double, keep track of the ends of cutting annuli, then cut along residual tori. The second normal coordinate bound is given separately in Lemma~\ref{lem:afterannIII}. Finally Section~\ref{sec:compressionIII} handles reductions along spheres and discs. An essential decomposition guarantees the existence of a short certificate. For soundness it is enough to reconstruct the required manifold from the certified pieces.

\Needspace{7\baselineskip}
\subsection{Conventions and computational preliminaries}
We work in the piecewise linear category, using the equivalence with the topological category in dimension three \cite{Moise}. We use the JSJ theorem of Jaco--Shalen and Johannson \cite{JS,Johannson}, the formulation of Neumann and Swarup for boundary patterns \cite{NSIII}, and geometrisation \cite{Per1,Per2,Per3,MTG,AFW}. A hyperbolic core is a compact three-manifold whose interior has a complete finite-volume hyperbolic metric. Cusps are truncated at disjoint horotori. The orientation of a boundary is given by the outward-normal-first convention. Cutting means taking the completion of the complement, with one copy for each local side.

The input lists tetrahedra and affine pairings of faces. Local link and incidence tests reject invalid triangulations. After a bounded number of derived subdivisions one may work with simplicial complexes. We check connected components, orientability and boundary types directly. We count bit operations, using $t$ for the number of tetrahedra in the triangulation currently under consideration. A fixed target allows finite tables and fixed covering degrees. Each such choice is made once for the entire language. The existence of a finite table suffices even when the proof gives no useful bound for computing it from a variable target.

A normal surface meets a tetrahedron in disjoint triangles cutting off vertices and quadrilaterals separating pairs of opposite edges. We record the seven counts per tetrahedron in binary. The matching equations identify arc counts on paired faces, and at most one quadrilateral type is present in a tetrahedron. The weight is the number of intersections with the one-skeleton. A disc in a parallel stack can be named by its type, tetrahedron and rank. We call such a name an address. For the interval orbit algorithms \cite[Theorems~12 and~16]{AHT}, face identifications pair subintervals by rank, possibly in reverse order. Their number is polynomial even when the intervals are long. We use unweighted counting to reject excessive component counts before requesting lists of individual components. In weighted calculations an indicator at a single address distinguishes its orbit, and a weight on a subinterval counts the points of each orbit there. Signed sums can always be obtained as differences of nonnegative sums. Where only a fixed set of orbits is wanted, the weights on the specified addresses identify them in the compressed output.

We compute homology, lattice bases, saturations and solutions of integral linear systems by polynomial-time integer normal forms \cite{KB}. Rational systems are solved by exact elimination. Minors of polynomial-size matrices of polynomial-bit entries have polynomial bit length. We use the simplicial cup product and duality, including the relative version at the boundary \cite{HatAT}. A presentation from a maximal tree in a triangulation has polynomial length. A cover of fixed degree is described by permutations on oriented edges, inverse under reversal, with product one around each triangle. The corresponding lifted triangulation is explicit. Connectedness, simplicial deck transformations and their multiplication table can be checked on the finite covering fibre and propagated over the complex.

At every stage the verifier bounds the size of the data and the running time of subroutines by the polynomials supplied by the completeness arguments. A subroutine with a promise is either applied after verifying that promise or used only on a branch where the promise follows independently. The number of successive rounds of cutting and covering is bounded in terms of the target, so polynomial bounds compose.

\Needspace{9\baselineskip}
\section{Reading a marked fibre from a triangulation}\label{sec:fibre}

Fix a compact connected orientable surface $F_0$ of genus at least three, possibly with boundary, and an orientation-preserving pseudo-Anosov mapping class $f$ on $F_0$. Boundary components may be permuted and boundary points are free to move. In particular we can regard the boundary components as punctures when discussing mapping classes. The mapping torus is
\[
 Y_f=(F_0\times[0,1])/((x,1)\sim(f(x),0)),
\]
where a representative of $f$ is understood. If $F_0$ has boundary this is the compact core. We are given a triangulated orientable three-manifold $Y$ with $t$ tetrahedra. No fibration is specified.

For the descent to a quotient in Section~\ref{sec:hyp}, we need a single homeomorphism from $Y_f$ to $Y$ and information about its action on the fibre subgroup. The main difficulty is the possible exponential size of a normal fibre. We first find a small part of the fibre carrying its topology. Next we bound the number of bits needed to draw a prescribed collection of marked curves on this part. Finally we verify that the drawings determine one common marking and compute the lifts of the marked paths.

\Needspace{7\baselineskip}
\subsection{Normal surfaces and transport of curves}
On a normal surface $F$ of weight $w(F)$ we use the triangulation of \cite[Section~2.2.6]{Bar} obtained by coning each normal disc from an interior vertex. We identify a triangle by the ambient tetrahedron, the type and index of the disc in its stack, and the chosen side of that disc. The usual matching equations determine adjacencies by matching ordered arcs on tetrahedron faces. A triangle address uses $O(\log(2+t)+\log(2+w(F)))$ bits.

A normal curve meets triangles in arcs joining distinct sides. Its weight is its number of crossings with the surface one-skeleton. Its support consists of all the closed triangles containing such arcs, and $s(a)$ is the number of these triangles. The encoding lists the addresses in the support and the three normal arc counts in each listed triangle. Counts and indices are written in binary. We recall precisely the results we use from Baroni's thesis \cite{Bar}.
\begin{enumerate}
\item For a connected transversely oriented normal surface $F$, Certificate~1 verifies that the manifold cut along $F$ is a product with the two copies of $F$ as horizontal boundary. A least-weight normal fibre admits such a certificate. See Propositions~3.9, 3.11 and 3.12. The size bound is polynomial in $t$ and $\log(2+w(F))$, where $w$ denotes normal weight.
\item Given a valid Certificate~1, let $\varphi$ denote the monodromy in the chosen transverse direction. For an essential normal curve $a$ one can certify a representative $a'$ of the monodromy image, with
\[
 s(a')\le s(a)+32t,\qquad
 w(a')\le (1+2^{8426t+63})w(a).
\]
These are the bounds of Certificate~2, condition (j.2), and Propositions~4.11--4.13. The verification and certificate sizes are polynomial in the input parameters, support sizes and logarithms of weights, with the fibre type fixed. Thus polynomially many iterates still cost polynomially many bits if the initial support and logarithmic weight are polynomial. The isotopy and geometric intersection tests of Propositions~2.19--2.21 use Lackenby's algorithms \cite{LackCurves}. The output of a transport certificate need only be isotopic to a desired curve.
\item Given a nonempty list of polynomially many fibre triangles, Proposition~2.19 gives a small triangulated model of the whole surface preserving the listed subcomplex by a simplicial identification that extends to a homeomorphism. In particular, one can test complementary topology without expanding the fibre. The extension itself is never used as a marking of the ambient three-manifold.
\end{enumerate}
For the second assertion, the bound on $w(a')$ follows by replacing the weight of a subcollection of arcs by the total weight. For $r$ successive transports the support grows by at most $32rt$ triangles and the logarithm of the weight increases by at most $r(8426t+64)$ in base two. No choice of a common product parametrisation is needed in using separate transport certificates. The family of interval fibres over a loop gives a free homotopy between a loop on the first horizontal boundary and its image on the second. Since both inclusions induce isomorphisms on fundamental groups, the induced map of free homotopy classes is independent of the product structure. Essential simple closed curves in the same free homotopy class are isotopic \cite{FM}.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:smallpatch}
In any triangulation of $Y_f$, the prescribed fibre has a least-weight normal representative $F$ with polynomial-bit coordinates. A polynomial number of its triangles suffice to support a connected subsurface whose complementary regions are discs and peripheral annuli.
\end{lemma}
\begin{proof}
We use the argument of \cite[Proposition~3.13]{Bar} with the fibre class kept fixed. A fibre is incompressible and boundary-incompressible, so we may take a normal representative $F$ of least weight in its isotopy class \cite[Proposition~2.7]{Bar}. Here a taut representative is incompressible, boundary-incompressible, minimises the Thurston norm and has no nonempty null-homologous subcollection of components. The fibre is taut and every taut representative of its primitive class is isotopic to it \cite[Section~3]{ThurNorm}. Thus $F$ is least-weight taut in its homology class. By Tollefson and Wang \cite[Theorem~3.3 and Corollary~3.4]{TW}, as stated in \cite[Theorem~3.14]{Bar}, normal surfaces carried by the minimal normal face of $F$ are orientable and taut and have no homologically trivial component. If the vector of $F$ is a sum of nonnegative integral solutions, each summand vanishes on the zero coordinates of $F$. Consequently all fundamental summands lie on this face, and they satisfy the quadrilateral constraints. The Thurston norm is a norm on a finite-volume hyperbolic core. Indeed spheres, discs, annuli and tori give no nonzero norm-zero class by irreducibility, boundary incompressibility, atoroidality and anannularity. Hence each nonempty fundamental summand has negative Euler characteristic. There are at most $-\chi(F_0)$ summands counted with multiplicity. The coordinate bound of Hass, Lagarias and Pippenger \cite[Lemma~6.1]{HLP}, in the weight form \cite[Proposition~2.6]{Bar}, gives
\[
                 w(F)\le -\chi(F_0)t^2 2^{7t+5}.
\]
In particular, no replacement of the specified fibre class by a different one is needed.

By \cite[Proposition~5.11]{Bar} there is a normal essential curve $a$ of weight at most $2^{53}t^7\chi(F)^2$. On our surface the vertices of the curve graph are essential nonperipheral curve classes, with distinct vertices adjacent when they have disjoint representatives. Masur and Minsky \cite{MasurMinsky} give a positive lower bound on the translation length of pseudo-Anosov classes. The quantitative version of Gadre and Tsai \cite{GadreTsai}, as used by Baroni \cite{BarSurf} and stated in \cite[Proposition~5.4]{Bar}, gives
\[
 d_{\mathcal C(F)}(a,\varphi^j a)\ge j/(162\chi(F)^2).
\]
Choose a fixed integer $j>324\chi(F_0)^2$. Consequently these two curves fill. The preceding bounds show that their representatives together use polynomially many triangles. After putting them in general position they intersect, and no essential nonperipheral curve is disjoint from their union. A connected regular neighbourhood of their supporting triangles, trimmed off $\partial F$, therefore has only disc and peripheral annulus complements. Indeed each frontier circle must be inessential or peripheral and the neighbourhood contains intersecting essential classes. If needed include incident triangles in the list. A vertex of a normal fibre has valence $O(t)$ from the link of an ambient edge or from a bounded subdivision. Only a bounded number of such enlargements is needed.
\end{proof}

We distinguish the union $P$ of the listed closed triangles from a compact connected subsurface $S\subset\operatorname{int} P$ used to draw curves. For example, take a small regular neighbourhood of the supporting subcomplex, intersected with the complement of a sufficiently thin collar of $\partial F$, and include all necessary incident triangles in $P$. Only a polynomial number is needed by the valence bound. The derived neighbourhood and its overlay with the original edges have polynomial size. Its complementary topology can be checked on the small surface supplied by \cite[Proposition~2.19]{Bar}. In the argument below $S$ is used to prove existence. The final verifier may simply list the normal curves' support afresh. All replacement triangles in the small surface must be empty of the curves, with zero crossings on its interface with the listed triangles. In particular all path computations in an ambient cover use only original triangles.

\Needspace{7\baselineskip}
\subsection{A marking of bounded bit length}

A curve will mean an unoriented essential nonperipheral simple closed curve, considered up to isotopy unless a particular drawing is specified. A tuple fills if every curve meets at least one of its entries essentially. For tuples, $i(A,B)$ denotes the sum
of geometric intersections over all pairs, with multiplicities.

Fix a finite ordered filling tuple $B$ on a model fibre $F_0$ whose
pointwise stabiliser in the extended mapping class group is trivial.
For existence, take a pants decomposition with transverse curves.
Its pointwise stabiliser is finite, since after a finite permutation
action the pants stabiliser consists of twists and the transverse curves
detect all twist exponents. Add one curve moved by each remaining
nonidentity element, using faithfulness of the curve action in genus
at least three. Here we use the pants decomposition and Alexander method of \cite{FM}. For the extended group, an orientation-reversing element fixing all curves would conjugate every twist to its inverse but would act trivially on the curve set. This contradicts the different actions of a twist and its inverse on a transverse curve. We may use such a
tuple on any of finitely many reference surfaces below.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:balance}
Fix a pseudo-Anosov $f$ on $F_0$ and a finite tuple $C$ of curves there.
There are constants $K$ and $D$ depending only on $f,C$ and the length
of a filling tuple $A$ on a surface $F$ of the same type, with the
following property. If $\varphi=hfh^{-1}$ in the mapping class group,
we can choose the conjugator $h:F_0\to F$ so that
\[
 i(A,hC)^2\le D\max_{1\le k\le K} i(A,\varphi^k A).
\]
\end{lemma}

\begin{proof}
Use the standard measured lamination theory of Thurston, as in
Fathi, Laudenbach and Po\'enaru \cite{FLP} and \cite[Section~3.3]{MasurMinsky}, with compactly supported measured
laminations on the punctured surface. Let $\mu_+,\mu_-$ be the
attracting and repelling laminations of $f$, with stretch factor
$\lambda>1$. For a tuple $x$ of measured laminations write
$L_\pm(x)=\sum_j i(x_j,\mu_\pm)$ and $L=L_++L_-$.
This last function is positive on nonzero tuples because the two
laminations jointly fill. Its unit level is compact by compactness
of projective measured lamination space, applied separately to each
entry with zero allowed.

Put $x=h^{-1}A$. Both $L_\pm(x)$ are positive. Replacing $h$ by
$hf^m$ multiplies their ratio by $\lambda^{2m}$, so we can arrange
$1\le L_+(x)/L_-(x)\le\lambda^2$. On the compact subset of $L=1$
satisfying these inequalities, every tuple $y$ has
$i(y,f^k y)>0$ for some positive $k$. Indeed, choose $y_j$ meeting
$\mu_-$ and $y_i$ meeting $\mu_+$. The projective classes of $f^k y_j$ tend to $[\mu_+]$. Indeed the ratio
$i(f^ky_j,\mu_+)/i(f^ky_j,\mu_-)$ is multiplied by $\lambda^{-2}$ at each step. Hence every projective limit has zero intersection with $\mu_+$, whose unique ergodicity and filling property force the limit to be $[\mu_+]$. Thus $y_i$
meets $f^k y_j$ for all sufficiently large $k$. Compactness gives a finite subcover of the open sets on which each such intersection is positive. Continuity then gives a uniform positive lower bound for
$\max_{1\le k\le K}i(y,f^k y)$. On the same compact set $i(y,C)$
has a uniform upper bound. Rescale by $L(x)$ and use
$i(x,f^k x)=i(A,\varphi^k A)$.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:spine-model}
Suppose $S\subset\operatorname{int} P\subset F$ is as above, with $m$ the total size of the triangulation of $P$ and its overlay with $S$. There is a filling tuple $A$ of bounded cardinality and polynomial weight supported in $P$ such that every tuple $E$ of a fixed number of distinct curve classes has simultaneous pairwise minimal representatives of total weight at most
\[
                 \operatorname{poly}(m)\bigl(1+i(A,E)\bigr).
\]
They can be drawn in $\operatorname{int} S$ before normalisation. After normalisation with respect to the original triangles they are supported in $P$ and satisfy the same bound. This applies also to $A$ itself.
\end{lemma}

\begin{proof}
Work first with a spine. Retain the boundary circles of $S$ leading
to punctures, or just one disc boundary if there are no punctures.
If $S=F$ is closed, first delete a small open disc. Join each
unretained disc to a retained boundary by a forest of bands, so
each tree has exactly one retained root. For example collapse
boundary circles to vertices, take a spanning forest rooted at the
retained vertices, and thicken its trees together with the boundary
collars. Each tree with its incident collars is planar. Removing
these neighbourhoods only enlarges discs or peripheral collars in $F$.
The connected surface left over has one boundary circle per root.
The operation uses polynomially many triangles by taking small
vertex discs and edge strips in a bounded subdivision.

Collapse this surface onto a graph by successively removing triangles
along free edges in the order given by a dual spanning tree rooted
at the boundary. Trim pendant trees, suppress bivalent vertices and
take a small regular neighbourhood of the resulting spine inside
$S$. This neighbourhood has the same surface type as before, by
the elementary collapses. Each strip and vertex disc has a
polygonal description of polynomial size. The graph has bounded
size after suppression since its rank is fixed and all valences are
at least three. Hence there are only finitely many oriented ribbon
graph models. The identification of a model by the cyclic orders
gives a marking, extended over the complementary discs and collars.
Transfer a fixed filling tuple from this model using its strips
and vertex discs to get $A$.

Here are details of the weight estimate. Fix a complete finite-area
hyperbolic metric on each model with the genuine punctures removed.
Use geodesic representatives of $E$ and $A$. Their geodesic lengths
for $E$ sum to at most a constant times $1+i(A,E)$. Indeed, each
segment cut out by the filling graph of $A$ lies in a disc or
once-punctured disc. In a disc it is homotopic relative endpoints to
a boundary path of bounded length. In a once-punctured disc the
segment is a simple arc with both ends on the outer boundary and
cuts off a disc on one side, giving the same bound. Geodesics
minimise length relative to their homotopy class. A coincident
component of $A$ has bounded length already. Intersections at
vertices of the graph can be counted with multiplicity.

Choose arcs dual to the strips of the fixed spine, cutting the
punctured model into polygons, with one auxiliary marked point in
the closed case. They can be taken piecewise geodesic, with ends
geodesic near the punctures. All simple closed geodesics lie in a
common compact subset. In a cusp normalised by translation by one,
a lifted semicircle of radius greater than one meets its translate,
which is impossible for a simple geodesic. Thus only fixed compact
portions of the dual arcs matter. Subdivide these and the geodesics
of $E$ into segments shorter than a fixed convexity radius on
an enlarged compact set. Two such geodesic segments meet at most
once, so the number of crossings with the dual arcs is bounded by
a constant times one plus the total length. Use generic arcs and, in the closed case,
an auxiliary point avoiding the countably many simple closed
geodesics. A small perturbation resolves any
triple intersections among the curves without changing pairwise
minimality.

Truncate at the punctures and at the auxiliary point, if present,
beyond these curves. Map the polygons to the vertex discs with
half-strips of the actual spine neighbourhood. In each polygon the
curve arcs can be drawn with polynomial cost per arc. Explicitly,
triangulate the polygonal disc respecting its overlay with the
given triangulation and send it piecewise linearly to a convex
polygon by a straight-line planar drawing with convex boundary.
Use a simplicial subdivision with no interior edge joining boundary vertices. This may be achieved by a barycentric subdivision. Such a triangulated disc has an internally three-connected graph, since adding a vertex outside and coning the boundary gives a simple triangulation of the sphere. Tutte's convex embedding theorem \cite{Tutte} applies with the boundary vertices fixed on a strictly convex polygon.
Take a small circle strictly inside the convex polygon. For each endpoint on the polygon boundary run radially to the circle, and connect the two resulting points of each arc by a chord of the circle. Choose the boundary points generically in the prescribed order. In this way even two endpoints on the same straight boundary side are joined by an arc whose interior lies in the open polygon. The radial segments have disjoint interiors and the cyclic order on the circle is the prescribed one.
Two arcs from different curves cannot intersect twice within a
disc by minimality, so crossing exactly for alternating endpoints
preserves each individual curve class and all pairwise intersection
numbers. The construction need not preserve triple orders.
Matching the endpoints across the strips gives the asserted bound, since each of the three straight segments per arc crosses each edge of the polygonal triangulation at most once. The same argument places $A$ in pairwise minimal position at polynomial cost, as the markings of $A$ on the finitely many models are fixed.

Finally remove triangle returns simultaneously. A returning arc
$\alpha$ cuts off a disc against a segment $\beta$ of a triangle
edge. No arc inside that disc can join $\alpha$ to itself by the
bigon criterion for the two curves. Push the entire part of the
arrangement in the disc across $\beta$ into a thin collar in the
adjacent triangle by an ambient isotopy, including the short
extensions across $\beta$. This removes the two endpoints of
$\alpha$ on the edge. A strand from $\alpha$ to $\beta$ still
crosses the edge once, and a strand from $\beta$ to itself loses
two crossings. The collar can avoid all other strands except the
extensions just described. Equivalently, slide the edge past the
disc and then pull the curves back. The weight strictly decreases. Both triangles involved were already occupied, since the ends of $\alpha$ pass into the neighbouring triangle. Hence this operation never uses triangles outside $P$, although it may leave $S$. Iteration terminates. This is an existence argument, so there is no need to perform a number of elementary operations proportional to the weight of $E$.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Verifying the marked curves}

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:curve-cert}
Fix the labelled tuple $C=B\cup fB$ on $F_0$, merging repeated curve classes while retaining all their labels. Suppose an arrangement on $F$ is in normal and pairwise minimal position, has only transverse double crossings away from the edges, and has total weight $W$. There is a verifier accepting a compressed description of such an arrangement precisely when its curves represent the labelled images of $C$ under one homeomorphism $h:F_0\to F$. The verifier recovers the individual normal coordinates, a marking on a graph surjecting on $\pi_1 F$, and, in any given fixed-degree covering, transport along each edge of that graph. Its time and the certificate length are polynomial in $t$, $\log(2+w(F))$, the number of triangles supporting the arrangement, and $\log(2+W)$.
\end{lemma}

\begin{proof}
There are only finitely many labelled cellular patterns of the fixed
tuple on the model in pairwise minimal position. Indeed, the total
number of transverse double points is fixed, and the tuple fills.
The graph is connected, every curve meets another, and the complementary
regions are discs or once-punctured discs. Record the rotation system,
the labelled paths going straight through crossings, and which faces
contain a puncture. Fix one actual model representative for each
realisable pattern, allowing reversal of the whole orientation. Include a base vertex and fixed edge paths representing a generating list of the model surface group. At verification require a single isomorphism of labelled patterns, and transport all paths and peripheral face labels by that isomorphism.
These are constants for the fixed target. A matching pattern
extends from the graph to a homeomorphism by extending across
the discs and peripheral annuli. The inclusion of the model graph
surjects on the fundamental group since only discs and collars
remain to be attached.

The certificate describes piecewise linear normal arcs. In a triangle record explicitly all normal arcs containing a
crossing, with their planar arrangement, exit order and crossing
labels. There are only boundedly many such arcs in total. In each
remaining polygonal region the ordinary disjoint arcs are described
by binary counts of parallel strands joining pairs of side intervals
on distinct original sides. Verify local planar orders, disjointness of ordinary strands and matching counts on glued edges. Require zero endpoints on boundary edges and on the interface with unlisted triangles.
For precision, check each exceptional arrangement as a planar graph in a disc with the specified boundary order. Since its size is bounded one may use a finite list of local patterns. Each ordinary region is a disc. Replace each nonempty band of parallel strands there by a single arc, verifying that its endpoints do not alternate with those of any other such arc. Expanding these arcs to bands and matching the endpoint orders produces an actual embedded graph. Conversely, disjoint arcs between any fixed pair of open side intervals constitute one band, since no strand between them can exit along a third interval. No colours on the individual strands of a long band are required.

Split at all crossings, keeping four distinct ends there. The strand
pieces are indexed by intervals, a single index for each exceptional
piece and consecutive indices for a band. Across each triangulation
edge, the two ordered lists match by rank, giving affine interval
pairings with sign after splitting at the union of their breakpoints.
There are polynomially many intervals. The weighted orbit algorithm
of Agol, Hass and Thurston, Theorem~16 \cite{AHT}, with one indicator for each
split end and each triangle arc type, gives the two ends of every
path and its normal counts. For a split exceptional arc put its
count on just one of its pieces. Require each orbit to contain exactly two marked ends and the orbit count to equal the model edge count. In particular no extra closed path is allowed. Recover the graph, match the marked ends and the crossings with one fixed pattern, and check the cyclic orders with one global sign. Following the paired half-edges through crossings recovers each labelled curve and its normal vector. The check that every curve is simple and has the required pairwise intersection numbers follows from the pattern and the face test below.

For completeness of the face test apply the same orbit algorithm
to the regions between strands in each triangle. Ordinary parallel
bands contribute intervals of rectangles, and all other regions
are listed individually. Match across successive gaps on each
triangulation edge, again by rank. Mark the sectors at the graph
crossings and one point on each boundary circle of the small model of $F$.
The orbits give exactly the components outside the graph and
identify all their incident sectors and peripheral ends, with the empty replacement triangles included. Use the weighted output in compressed form, retaining multiplicities, in every such computation. Only components containing marked addresses need to be read individually. An orbit count larger than the required one results in rejection.
Require precisely the model incidences, including one distinct
component for each face cycle. Each such component has a single
graph boundary cycle and the prescribed number of punctures.
The sum of their genera is zero by Euler characteristic, since
the model and actual surfaces and ribbon graphs have the same
Euler characteristics. Thus the comparison really does give
the required extension.

Finally choose local sheet numbers in each triangle of the given
cover. Replace every strand interval by one copy per sheet and
use the given sheet transition across each edge. Orbit testing
with the split ends marked separately on each sheet tells which
lifted end is reached from each starting sheet. This computes
transport along each graph edge, including for a nonabelian
permutation action. All orbit computations use polynomially many
intervals, coordinates and bits, with multiplicities kept in binary.
\end{proof}

\Needspace{7\baselineskip}
\subsection{The marked certificate}
\Needspace{5\baselineskip}
\begin{theorem}\label{thm:marked}
For fixed $f$ there is a polynomial-time verifier whose acceptance certifies a normal fibre $F\subset Y$ with monodromy conjugate to $f$. In any triangulation of $Y_f$ the prescribed fibre admits a least-weight representative with a polynomial-size certificate. The certificate includes a marking of $\pi_1 F$ up to basepoint, in the sense that the images of any fixed list of model fibre words can be evaluated in any supplied finite permutation action of fixed degree on the ambient group.
\end{theorem}

\begin{proof}
Supply the fibre and product certificate and check the surface type. Its transverse orientation specifies the direction of the monodromy. For the size estimate assume that the input is homeomorphic to $Y_f$ and choose the prescribed fibre and transverse direction. Use Lemmas~\ref{lem:smallpatch} and~\ref{lem:spine-model} to obtain a filling tuple $A$. Apply Lemma~\ref{lem:balance} with $C=B\cup fB$. For each fixed $k\le K$, Baroni's estimates give
\[
             \log(2+i(A,\varphi^k A))\le \operatorname{poly}(t).
\]
Indeed, count at most one intersection per pair of straight normal arcs per triangle after perturbation. Hence there is a conjugator with $i(A,hC)\le 2^{\operatorname{poly}(t)}$. Lemma~\ref{lem:spine-model} puts its arrangement on polynomial support with polynomial logarithmic weight. These estimates are for completeness. A verifier can cap all lengths by the resulting polynomial.

For verification use Lemma~\ref{lem:curve-cert} to check the arrangement of $hC$ and identify the labelled curves. For every $b\in B$ certify by transport and isotopy that
\[
                            \varphi(hb)=h(fb).
\]
A model pattern supplies one common homeomorphism $h$, which is essential to the inference. The equations imply that $(hf)^{-1}\varphi h$ fixes $B$ pointwise and thus is the identity in the extended mapping class group. Conversely the bounded conjugator provides these equations. Isotopy of the two bundle maps gives a homeomorphism of mapping tori extending the specified marking of one fibre. Choices of basepoint path act by simultaneous conjugation.

In a covering of $Y$, every addressed fibre triangle has a sheet over it in each lift of the ambient tetrahedron. Transition across fibre edges is given by the face permutations, or the identity within a tetrahedron. The labelled crossing graph carries a predetermined generating list, using the chosen model pattern. Applying the last part of Lemma~\ref{lem:curve-cert} evaluates the fixed words, including based paths on the graph. All transitions used here are on the actual normal fibre in the input.
\end{proof}

\Needspace{9\baselineskip}
\section{Recognition of a fixed hyperbolic manifold}
\label{sec:hyp}
\Needspace{5\baselineskip}
\begin{theorem}\label{thm:fixedhyp}
Let $M$ be any fixed compact connected orientable core of a complete finite-volume hyperbolic three-manifold. Then $R_M\in\NP$.
\end{theorem}
By virtual fibring \cite{AgR,Agol,Wise,AFW}, fix a connected regular finite cover $Y_f\to M$ whose fibre has genus at least three. Indeed, take a fibred cover, pass to a surface cover of high genus preserved by a power of its monodromy and take a normal core downstairs. To see the genus assertion take the characteristic kernel of mod-five abelianisation of the fibre group. For genus $g$ with $r$ boundary circles, write $q$ for the degree. For $r\ge2$ there are $rq/5$ lifted boundary circles and $2g'-2=q(2g-2+r-r/5)$. This gives $g'\ge3$ even for pants. For $r=0,1$ one has $2g'-2=q(2g-2)$. A once-punctured torus first lifts to genus one with 25 boundary circles, so applying the construction twice suffices. Every further connected finite cover of a bundle fibres, with connected fibre a finite cover of the original one, by factoring the map to the circle through the cover given by its image on fundamental groups. The monodromy of a hyperbolic bundle is pseudo-Anosov by Thurston's hyperbolisation theorem for surface bundles \cite{Otal}, also stated in \cite[Theorem~5.1]{Bar}.

\Needspace{7\baselineskip}
\subsection{Recovering the deck action on a moving fibre}
Let $\Gamma=\pi_1Y_f$, $H=\pi_1F_0$, and $N=[\Gamma,\Gamma]$. Thus $N$ is nontrivial and characteristic, and $N\subset H$ since $\Gamma/H=\Z$. Mostow--Prasad rigidity \cite{Mostow,Prasad} identifies the finite group $\operatorname{Out}(\Gamma)$ with the full isometry group of the interior. Choose representatives $\alpha$ of its elements.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:deck}
There are a finite quotient $q:\Gamma\to Q$ and finitely many $u_i\in N$ such that the rows
\[
               \bigl([q(\alpha(u_i))]_Q\bigr)_i ,
               \qquad [v]_Q=\text{conjugacy class of }v\text{ in }Q,
\]
are all different. A permutation action realising a homomorphism $r:\Gamma\to Q$ agreeing with $q$ on $H$ gives the same rows even if its values off $H$ are unknown.
\end{lemma}
\begin{proof}
The lattice $\Gamma$ is torsion free and non-elementary. Its proper action on $\mathbb H^3$ contains a loxodromic element, which automatically satisfies weak proper discontinuity. As $\Gamma$ is not virtually cyclic, Osin's criterion \cite[Theorem~1.2]{Osin} gives acylindrical hyperbolicity. The finite radical is trivial by torsion-freeness. For distinct outer classes apply \cite[Theorem~2.11]{MSV} to $\beta^{-1}\alpha$ and $N$. Some $u\in N$ has $\alpha(u)$ and $\beta(u)$ noncommensurable, in particular nonconjugate. By conjugacy separability \cite[Theorem~1.3]{HWZ}, a finite quotient separates their conjugacy classes. Take the image of the product of these maps over all pairs. For the last assertion, $\alpha(u_i)$ belongs to $N\subset H$ for every $\alpha$. Simultaneous conjugation of a restriction also leaves the rows unchanged.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixedhyp}]
Write $D$ for the deck group of the chosen cover. Supply a regular connected $D$-cover $Y\to X$ of the input and certify a marking $Y_f\to Y$ by Theorem~\ref{thm:marked}. Covering data use permutations on faces, with the covering tested around links, or equivalently a simplicial covering after subdivision. Supply flat $Q$-labels on $Y$ by assigning group elements to oriented edges, inverse under reversal and with trivial product round each triangle. They describe a homomorphism based at any point, with changes of local frames acting by conjugation at basepoints. Check on a common based generating list of the marked fibre that it agrees with $q|_H$ up to one simultaneous conjugation. Use the regular action of $Q$ with a fixed choice of frame over the common basepoint. For example, lift a copy of each tetrahedron per sheet, using local frames from the flat edge labels, and compute transport by Theorem~\ref{thm:marked}. Read group elements in the chosen regular action and test simultaneous conjugacy inside $Q$. Such labels exist by transporting $q$ through a marking.

For each deck transformation read the labels on the translates of the marked loops for the $u_i$. Equivalently pull the entire labelling back by that simplicial transformation before running the same computation. The translates need not lie on the marked fibre. Their free homotopy classes are represented in $N$, so Lemma~\ref{lem:deck} gives exactly the outer automorphism of each transformation in the chosen marking. This also explains why independent, unmarked lists of finite quotients would not perform the test.

Require equality to the fixed action on $Y_f$, up to a deck group isomorphism and conjugacy in $\operatorname{Out}(\Gamma)$. Both groups have constant size. For necessity a homeomorphism pulls back the chosen cover, and changing the marking conjugates the action. For sufficiency use that $\Gamma$ is centreless. An extension $E$ with quotient $D$ and given outer action $\rho$ is isomorphic to
\[
             \{(a,d)\in\operatorname{Aut}(\Gamma)\times D:
                                  [a]=\rho(d)\}.
\]
The map takes an element to conjugation on $\Gamma$ and its quotient. Its kernel is the centre of $\Gamma$, and composing a chosen lift with an element of $\Gamma$ realises every inner adjustment. Hence $\pi_1X\cong\pi_1 M$.
To see directly that this comparison descends the marking, smooth the input and lift the smoothing to its cover. By Dinkelbach and Leeb \cite[Theorems~H and 5.5]{DL} each deck action on a hyperbolic cover is conjugate to an isometric one, with invariant cusp truncations when there is boundary. Equip the covers with the corresponding hyperbolic metrics on their interiors. Adjust the marking by the model outer automorphism used in the comparison. By Mostow--Prasad rigidity \cite{Mostow,Prasad} there is an isometry inducing this adjusted marking on fundamental groups up to inner automorphism. The isometry intertwines the deck actions, since isometries with equal outer actions coincide. It descends to the required homeomorphism, extending over the compact cores by the cusp product structure. Its induced extension isomorphism restricts to the adjusted marking on the kernel up to inner automorphism. All covering degrees, finite tables and lists of test words were chosen for the fixed $M$.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:nonfib}
A connected two-sided oriented normal surface supplied with an address and a transverse side has computable signed intersection numbers with the oriented edges in polynomial time in the triangulation size and coordinate bit length. In the presence of boundary the corresponding cohomology class is interpreted by Poincar\'e--Lefschetz duality.
\end{lemma}
\begin{proof}
Lift the interval identifications of the normal discs to the two transverse side states. In a fixed ambient tetrahedron at each edge use one distinguished incident sector to count each intersection once. Assign a vector of signed edge weights on each disc interval for each state. The signs follow from the edge directions and the local side. Summing the orbit containing the addressed side by \cite[Theorem~16]{AHT} gives the signed totals. The other side orbit reverses all signs. For a closed interior surface the resulting cocycle is relative to the boundary. For a proper surface with boundary it is absolute.
\end{proof}

\Needspace{9\baselineskip}
\section{Recognition of a fixed closed Seifert space}
\label{sec:fixedseifert}

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:fixedseifert}
Let $M$ be a fixed closed connected orientable Seifert space with hyperbolic base orbifold. Recognition of $M$ from an arbitrary triangulation is in $\NP$. This includes small Seifert spaces and the case of vanishing rational Euler number.
\end{theorem}

The distinction between a fixed target and a variable target matters here. We will use a finite quotient depending on $M$, with no polynomial bound on its size as $M$ varies. Hempel constructed pairs of Seifert spaces of zero rational Euler number that have the same finite quotients and distinct fundamental groups \cite{GMHem}. Wilkes classified such ambiguities among closed orientable Seifert spaces \cite{Wil}. We keep additional integral information on a single regular cover.

\Needspace{7\baselineskip}
\subsection{An oriented circle bundle as a cover}
Write $C(g,e)$ for the oriented circle bundle of Euler number $e$ over a closed orientable surface $\Sigma_g$, where $g\geq 2$. In this section homeomorphisms may reverse orientation. We use the classification of Seifert fibrations \cite{GMSeif,Ha,Scott}. With the total space oriented, take local base and fibre orientations whose product is the given orientation. For a cone point of order $p_i$, the relation
$x_i^{p_i}=h^{-q_i}$
uses the lifted positive cone generator $x_i$ and local regular fibre $h$. Changing the lift changes $q_i$ by a multiple of $p_i$. Reversing both local orientations preserves its residue. The base orbifold, these residues and the rational Euler number determine the oriented fibred space. In fact, after choosing $0<q_i<p_i$ the Euler number determines the remaining integral obstruction. Reversing the total orientation negates all residues and the Euler number.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:circlefixed}
Recognition of each fixed $C(g,e)$ lies in $\NP$.
\end{lemma}
\begin{proof}
Require a closed connected orientable input $Y$ and check
$H_1(Y;\Z)\cong\Z^{2g}\oplus\Z/e\Z$, with $\Z/0\Z=\Z$. Exhibit a connected nonseparating normal torus $T$ whose exterior is $F_{g-1,2}\times S^1$, where $F_{g-1,2}$ is the orientable surface of genus $g-1$ with two boundary components. Check normal components by \cite{AHT}, triangulate the cut using \cite[Theorem~11.4]{Lack}, and certify the product by both recognition and naming in \cite[Theorems~1.1 and~1.2]{Jrec}.

Here is a way to verify that the two fibre slopes agree without needing a parametrisation of the normal torus. Supply a six-sheeted cover in which $T$ has six lifts and the full cut has two connected components, each with six boundary tori. Require that omitting one specified lift from the cut gives a connected manifold $Z$. Pull the normal coordinates to the specified cover and decompose the result into connected components using the orbit algorithm \cite[Theorem~16]{AHT}, with one counting coordinate per disc type. Subtract the coordinates of the specified connected lift for the second cut, and apply \cite[Theorem~11.4]{Lack} to both systems. The six lifts all have degree one. Each block has covering degree three, since its six boundary components cover two tori by degree-one maps. Each block covering subgroup contains the fibre generator, as it contains a boundary group and the fibre is central. Thus each block is a product pulled back from a three-sheeted cover of the base. At a positive instance such a cover exists. Map one handle generator of the base of the cut product to a generator of $\Z/3$, all other block generators to zero, and the stable letter to a generator of $\Z/2$. Both boundary groups map trivially, so this gives a homomorphism for any gluing. In the translation action on $\Z/3\times\Z/2$ the block has two orbits and the stable letter interchanges them. Each lifted torus therefore joins the two blocks.

Require the images of the boundary tori of $Z$ in $H_1(Z;\Q)$ to have nonzero common intersection. Indeed, in the homology of either block the section on the internal torus is minus the sum of the five external sections. The internal torus injects on rational homology. By Mayer--Vietoris its image is precisely the intersection of the two block images in $Z$. Inside either block every external boundary plane meets the internal plane exactly in the fibre line, since the five external sections are independent modulo the fibre. Thus the test is equivalent to matching fibre lines upstairs and hence downstairs. The test uses just the boundary inclusions in the small triangulation of $Z$.

Matching primitive slopes up to sign allows a gluing isotopy to a fibre-preserving map, by the torus mapping class calculation \cite[Chapter~2]{FM}. This gives a circle bundle over the surface obtained by identifying the two boundary circles. A nonorientable base would have genus $2g$ and give first Betti number $2g-1$, since some loop inverts the fibre and the abelianised surface relation has rank one over the rationals. This is excluded. For the orientable base, homology determines $|e|$.

To see that a short certificate always exists, take a nonzero integral class in $H^1(C(g,e);\Z)$ vanishing on the fibre. It comes from the base, so has Thurston norm zero. When $e\ne0$ every class vanishes on the fibre. When $e=0$ the primitive fibre in first homology is computable by the linear equations below. In either case integer linear algebra gives a nonzero such cocycle of polynomial bit length. By \cite[Theorem~8.3]{Lack} its dual has a norm-minimising normal representative with polynomial-bit coordinates. A nonseparating torus occurs because spheres are null-homologous. It is incompressible by irreducibility, and vertical up to isotopy since a horizontal torus cannot cover $\Sigma_g$ \cite[Propositions~1.12--1.13]{Ha}. Cutting along it gives the required product. The covering degree is constant and the cut computations are polynomial.
\end{proof}

For $C=C(g,0)$ put $H=H^1(C;\Q)$ and let $\Omega\in\bigwedge^3 H^*$ be the triple cup form for an orientation. The oriented fibre $f\in H_1(C;\Z)$ is primitive and determined up to sign by
\[
                     \{v\in H^*:v\wedge\Omega=0\}=\Q f .
\]
Indeed $\Omega=f\wedge\omega$, where $\omega$ restricts on $W=\ker f$ to the surface intersection form. Wedging a one-form on $W$ with this symplectic form is injective since $\dim W\ge4$, as follows by using a symplectic basis. The primitive lattice generator of the line is therefore available by polynomial-time linear algebra. For $a,b\in W$ one recovers the form by $\omega(a,b)=\Omega(a,b,t)$ with $t(f)=1$. These integral identities also compute the corresponding forms modulo every integer $m\ge2$.

\Needspace{7\baselineskip}
\subsection{Separating the finitely many possible quotients}
Choose a normal torsion-free finite-index subgroup of the orbifold group of the base of $M$ contained in its orientation subgroup. Such a subgroup exists by the surface cover theorem for good compact orbifolds \cite[Sections~2--3]{Scott} and passage to a normal core. Its inverse image gives a regular cover $C=C(g,e)\to M$ with deck group $D$ of order $d$. Write $G=\pi_1 M$ and $K=\pi_1 C\triangleleft G$. In particular $K$ contains the full regular fibre subgroup of $G$.

Only finitely many closed connected orientable $X$ admit a regular $D$-cover $C_X$ homeomorphic to $C$. Indeed, $X$ is aspherical and the characteristic centre of $\pi_1 C_X$ is infinite cyclic and normal in $\pi_1 X$. Asphericity implies irreducibility by the sphere theorem and the Poincar\'e theorem \cite{AFW}. Thus $X$ is Seifert fibred by the Seifert fibre space theorem \cite{GMCJ,GMGab}, in the form of \cite[Theorem~3.5 in the preprint]{AFW}. Its base is hyperbolic since its group is not virtually solvable. The lifted fibration on $C_X$ is the unique Seifert fibration up to isomorphism \cite[Theorem~3.9]{Scott}. If the base and fibre degrees are $u,v$, then $uv=d$, its downstairs orbifold Euler characteristic is $(2-2g)/u$, all cone orders are at most $u$, and the absolute rational Euler number downstairs is $|e|v/u$ by the covering formula of Neumann and Raymond \cite{GMNR}, as stated in \cite[Theorem~3.6]{Scott}. Indeed the surface group upstairs has no torsion, so the action of each local cyclic group on the $u$ cosets is free. The orbifold Euler characteristic bounds the underlying genus and the number of cone points since each cone contributes a deficit at least $1/2$. This leaves finitely many normalised Seifert data. Each such $X$ has only finitely many epimorphisms to $D$.

For $j\ge2$ let $N_j$ be the intersection of the subgroups of $K$ of index at most $j$ and the kernels of the maps $K\to H_1(C;\Z/m)$ for $2\le m\le j$. This is characteristic of finite index in $K$ and normal in $G$. Put $Q_j=G/N_j$. Test for an epimorphism
\[
        \pi_1 X\longrightarrow Q_j\longrightarrow D
\]
whose associated $D$-cover is certified to be $C$ by Lemma~\ref{lem:circlefixed}. In the case $e=0$, impose the following two extra tests on the induced maps
\[
        A_m:H_1(C_X;\Z/m)\longrightarrow H_1(C;\Z/m),
             \qquad 2\le m\le j .
\]
For signs $\lambda,\delta\in\{1,-1\}$ independent of $m$, require $A_m f_X=\lambda f$ and
\[
 \Omega_X(A_m^*a,A_m^*b,A_m^*c)=\delta\,\Omega(a,b,c).
\]
Here $\Omega_X$ and $\Omega$ are the reductions of the integral triple cup forms, and the equality is tested on all triples of a basis. Use any fixed choices of orientations and primitive fibre signs at this stage. The displayed maps exist because the preimage of $K/N_j$ is the subgroup defining $C_X$, and the abelian reduction modulo $m$ of $K$ factors through $K/N_j$. The tests use only integral homology and simplicial cup products. For fixed $j$ the quotient multiplication table is constant. A certificate assigns images to the generators of a presentation from the triangulation and verifies the relators and surjectivity. Choosing a maximal tree upstairs and evaluating the projections of the resulting based edge loops in $K/N_j$ computes the maps to the given abelian quotients. Conjugation by a change of lift over the basepoint acts via a deck transformation of the model cover. Its orientation is positive and its action on the fibre is a sign independent of $m$, which is absorbed by the choice of $\lambda$. Thus these are polynomial-time checks. A homeomorphism to $M$ supplies all certificates.

\begin{proof}[Proof of Theorem~\ref{thm:fixedseifert}]
Suppose a fixed $X$ with a fixed map onto $D$ passes for arbitrarily large $j$. Fix basepoints and fibre signs on these two covers. The possible epimorphisms with their signs form a finitely branching tree under projection, with an initial root if necessary. All congruences at lower levels persist under projection. An infinite path gives a continuous epimorphism
$\Phi:\widehat{\pi_1 X}\to\widehat G$ over $D$, since the $N_j$ are cofinal among finite-index normal subgroups of $G$ and the image is compact. On the kernels over $D$ this is a surjection between isomorphic finitely generated profinite groups, so is an isomorphism. Here finite-index subgroups carry the full induced profinite topology. Hopficity follows since pulling back by a surjection permutes the finite set of open normal subgroups of each index. Thus $\Phi$ is an isomorphism.

For $e\ne0$ the conclusion $X\cong M$ follows from \cite[Theorem~6.1]{Wil}. Suppose $e=0$. By \cite[Theorem~6.2]{Wil} the full profinite fibre subgroups correspond and the base orbifolds agree. Since the fibre of $G$ lies in $K$, the fibre of $\pi_1 X$ lies in $\pi_1 C_X$ as well. Hence both covers have fibre degree one. With signs chosen for the regular fibres, $\Phi$ acts on the procyclic fibre by the sign $\lambda$, as seen in the abelianisations of the product covers modulo all $m$. Orient the surface quotients by the total and fibre orientations. On the surface subgroups obtained by dividing out the fibre, the action on degree-two cohomology has sign $\delta\lambda$ by the cup formula above. Indeed the pullback of $t$ takes value $\lambda$ on $f_X$, and cups of two surface classes generate surface $H^2$. We use the comparison with finite-coefficient continuous cohomology for surface and orbifold groups as in \cite[Sections~3 and~6]{Wil}.

If the base is nonorientable, restrict to its orientation double on both sides. The relevant subgroup is the centraliser of the fibre, hence preserved, and contains the surface subgroup just used. Orient the two resulting base orbifolds so that the maps from the oriented covering surfaces have positive degrees. In the orientable base groups the given isomorphism permutes the conjugacy classes of maximal finite subgroups, preserving their orders \cite[Proposition~4.3 and proof of Proposition~6.5]{Wil}. Identify the two orientable orbifolds by an orientation-preserving homeomorphism realising this permutation of their cone points. This relabelling leaves the orientation classes unchanged. For each modulus $m$ the induced map on degree-two cohomology with coefficients $\Z/m$ is multiplication by a profinite integer $\mu_m$ whose residue modulo each cone order $p_i$ is the exponent induced on its cone generator up to conjugacy \cite[Proposition~6.6]{Wil}. The class pulled back from the orientation class of the underlying closed surface restricts to $d'$ times the surface generator, where $d'$ is the base covering degree over this orientable orbifold. This follows from the degree of the branched covering on underlying surfaces, or by composing the classifying map of the surface with the projection from the orbifold classifying space. Naturality gives
\[
                   d'\mu_m\equiv d'\delta\lambda\pmod m .
\]
For each cone point take $m=d'p_i$. Cancelling $d'$ gives $\mu_m\equiv\delta\lambda\pmod{p_i}$. Comparing the relations $x_i^{p_i}=h^{-q_i}$ for the cone lifts and regular fibre $h$ yields $\lambda q_i(X)\equiv\mu_m q_i(M)\pmod{p_i}$. Indeed the image of a lift of a cone generator differs from a conjugate of the prescribed power of its mate by a profinite fibre element. On taking $p_i$th powers this contributes a multiple of $p_i$ to the exponent because the fibre in the orientable-base group is central. The residues therefore agree up to one simultaneous sign. Together with zero Euler number these determine the manifold. In the nonorientable case each exceptional pair occurs twice in the orientation cover, with the same residue on the two lifts because both local base and fibre orientations reverse. Halving these multiplicities recovers the original data \cite[Section~8]{GMNR}.

Each incorrect candidate with its map to $D$ now fails at some finite level and all later levels. Finiteness gives one level working for all of them. Hardwiring that level gives a verifier for the fixed target.
\end{proof}

\Needspace{9\baselineskip}
\section{Torus bundles and the remaining Seifert geometries}
\Needspace{7\baselineskip}
\subsection{A short basis on a Sol fibre}

For a torus bundle we make the calculation directly in the fibre lattice. We use the surface and monodromy algorithms of Baroni \cite[Chapters~2--4]{Bar}. We first explain how to obtain short representatives of a basis on the potentially very large normal torus.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:torusshort}
In a triangulation with $t$ tetrahedra of an orientable Sol torus bundle there exists a least-weight normal torus fibre $F$ of polynomial coordinate bit length. On $F$ there is an essential normal curve of weight $O(t^7)$. Moreover there are oriented simple curves $c_1,c_2$ on $F$ with one transverse intersection, both given by polynomially many ordinary arcs in addressed triangles.
\end{lemma}
\begin{proof}
Use \cite[Proposition~3.16]{Bar} for the normal fibre, then minimise its weight. Baroni's short-curve result \cite[Proposition~5.11]{Bar} is stated for hyperbolic manifolds. We retain the part of its proof that precedes the curve-graph estimate and give the growth estimate needed for Sol.

Let $\omega$ be the minimum weight of an essential curve on $F$. In the notation of \cite[Section~5.4]{Bar}, the subsurfaces $F_g,F'_g$ are the two horizontal parts of the complement of the parallelity bundle in the cut product, identified with subsets of $F$. If either thickening contains an essential curve, \cite[Lemmas~5.8--5.9]{Bar} gives $\omega\le5184t^2$. Otherwise assume $\omega>912384t^3$, since a smaller value suffices. Let $a_0$ attain $\omega$ and take least-weight normal representatives $a_i$ of its successive monodromy images. Fix one product certificate \cite[Proposition~3.9]{Bar}. For each $a_i$, use \cite[Propositions~4.11--4.12]{Bar} to obtain a certified representative of the next image before minimising weight. Proposition~5.6 of \cite{Bar} requires an essential curve on the surface and no essential curve within the chosen thickening. The thickening has at most $32t$ components and total frontier weight at most $2592t^2$. Together with Lemma~5.10 there, which concerns the product obtained by cutting on the fibre and the inessentiality of the other thickening, this gives
\[
\begin{split}
w(a_i\cap F_g)&\le 127401984\,t^4 w(a_i)/\omega,\\
w(a_{i+1})&\le w(a_i)+125712\,t^3 w(a_i\cap F_g).
\end{split}
\]
These are the estimates leading to \cite[Eq.~(5.11)]{Bar}. Neither uses negative Euler characteristic. Thus $w(a_i)\le \omega(1+C t^7/\omega)^i$ for an absolute constant $C$.

Let $v$ be the primitive class of $a_0$ and $P$ the hyperbolic monodromy matrix in any integral basis. Geometric intersection on the torus gives
\[
 |\det(v,P^iv)|=i(a_0,a_i)\le w(a_0)w(a_i).
\]
Both coordinates of $v$ in an eigenbasis are nonzero since the eigenlines are irrational. The $i$th root on the left therefore tends to $\rho(P)$, the spectral radius of $P$. Now $(3+\sqrt5)/2\le\rho(P)\le1+C t^7/\omega$, proving the bound.

Choose a representative $b$ of the first monodromy image of $a_0$ by \cite[Certificate~2 and Proposition~4.11]{Bar}. Its support has at most $32t$ more triangles than that of $a_0$. In their joint support consider the graph with one vertex per triangle and an edge crossing each shared side, embedded as part of the dual graph. Both curves are represented by walks in a common connected component, since their algebraic intersection is nonzero. In this component take a spanning tree. Fundamental cycles for its non-tree edges generate the graph homology. Some pair of these cycles has nonzero algebraic intersection in $F$ by bilinearity. A thin neighbourhood of the tree is a disc. The two extra edges give disjoint bands attached to the disc, and the ends must interleave since otherwise the cycles can be disjoint. Join opposite ends by chords crossing once. This realises the two cycles with one intersection. For a polynomial arc bound, take the chords along the two tree paths in the thickening. Their common path is connected. Draw parallel copies there, with one crossing in a rectangle or vertex disc as required by the end order. This uses a bounded number of arcs per visited triangle. As a result the two curves are an integral basis of torus homology, and their oriented smoothing also has polynomial weight.
\end{proof}

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:solmark}
Recognition of each fixed orientable Sol torus bundle belongs to $\NP$. The certificate can specify the direction on the base circle and an integral marking of the fibre group. For any fixed finite group, the values of the two marked fibre generators under a supplied flat labelling can be computed in polynomial time, in a common frame.
\end{theorem}
\begin{proof}
Write $P\in\mathrm{SL}_2(\Z)$ for the fixed monodromy matrix, with $|\operatorname{tr}P|>2$. Certify a transversely oriented normal torus fibre using \cite[Propositions~3.9, 3.11 and 3.12]{Bar}. Supply $c_1,c_2$ as in Lemma~\ref{lem:torusshort}. Their embeddedness, unique crossing, and orientation at the crossing are checked on explicit arcs. Orient $F$ by the ambient orientation and positive transverse direction, and require the intersection sign to be positive. Let $c_3$ be the oriented smoothing, representing the sum of the two basis vectors. Normalising these simple curves by removing returning arcs requires at most their initial weights in elementary pushes. Each push stays on the same two incident triangles. We keep the original based loops at the crossing for evaluating group elements.

For each of the three slopes use the same product certificate to certify an image under monodromy by \cite[Propositions~4.11--4.13]{Bar}, using polynomial support and polynomial logarithmic weight. The geometric intersections of a resulting slope $(x,y)$ with the three input curves are $|y|,|x|,|x-y|$. Compute these using \cite[Proposition~2.21]{Bar}. They recover $(x,y)$ up to simultaneous negation, since they determine $xy$. The third image fixes the relative sign of the first two, as independent vectors have distinct sum and difference up to sign. Thus the return matrix in this basis is determined up to one overall sign. Reject unless it is unimodular with determinant one and hyperbolic for either sign.

To determine the sign, compute $u=|\operatorname{Tor}H_1(Y;\Z)|$ for the bundle $Y$ and $v$ for its double cover associated to reduction modulo two of a primitive integral character. Such a character is unique up to sign since the matrix is hyperbolic. If the true trace is $s$, abelianising the semidirect product for the bundle and its cyclic double cover gives
\[
        u=|2-s|,\qquad v=|4-s^2|,\qquad
        s=\big((v/u)^2-u^2\big)/8 .
\]
Let $A$ be the matrix with the resulting sign. Check an integral matrix $B$ of determinant $\pm1$ with $AB=BP$. Isotopy classes of torus homeomorphisms are determined by their integral homology actions \cite[Chapter~2]{FM}, so $B$ gives a bundle homeomorphism from the model to $Y$. Its total orientation sign is $\det B$ when the two basis and base orientations are chosen as above. Conversely a homeomorphism induces such a conjugacy after choosing the transverse direction, because the fibre group is the kernel of either primitive character. Indeed the conjugation action of a lift of the positive cyclic generator on this kernel is the monodromy or its inverse according to the convention for path products, with the same choice on both sides.

We record the size of a witness for any prescribed conjugator modulo right powers of $P$. Take unit eigenvectors $p_+,p_-$ of $P$ in decreasing order of eigenvalue modulus. If $\theta$ is the angle between $Bp_+$ and $Bp_-$, then
\[
 \|Bp_+\|\,\|Bp_-\|=\frac{|\det(p_+,p_-)|}{|\sin\theta|}.
\]
The norm of the projection onto the expanding line parallel to the contracting line is $1/|\sin\theta|$. For eigenvalues $\lambda_+,\lambda_-$ this projection is $(A-\lambda_- I)/(\lambda_+-\lambda_-)$, so the product is $O_P(1+\|A\|)$. Replacing $B$ by $BP^j$ puts the ratio of the two lengths in $[1,\rho(P)^2)$. Both lengths and hence the entries of this integral conjugator have polynomial bit length. The replacement preserves its orientation sign.

Finally read the given flat labelling along the two original based loops, using face transitions across addressed triangles. The two values commute. Powering by the entries of each column of $B$ and multiplying gives the values on the marked generators by repeated squaring. All bounds are polynomial in the input length for fixed $P$.
\end{proof}

\Needspace{7\baselineskip}
\subsection{The Euclidean, Nil and sphere-product geometries}

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:smallgeom}
Recognition of each fixed connected closed orientable Euclidean, Nil or $S^2\times\mathbb R$ manifold lies in $\NP$.
\end{proposition}
\begin{proof}
Jackson already proves recognition and naming for the closed Euclidean and Nil cases \cite[Theorem~4.2.1]{GMJTh}. We include the argument for fixed targets to specify the cover used in the orientation test. We follow the torus cut and first-homology calculation of \cite[Theorem~4.2.2]{GMJTh} and use the preceding finite quotient argument for descent in the Nil case.

For Euclidean and Nil targets take a fixed regular finite cover that is an oriented circle bundle $C(1,e)$ over the torus. It is obtained from the translation subgroup of a Euclidean base orbifold \cite[Sections~4--5]{Scott}. For a circle bundle of this type a nonseparating vertical torus cuts it into $T^2\times I$. To obtain a short witness take a nonzero small integral class of norm zero and use \cite[Theorem~8.3]{Lack}. When $e\ne0$ all integral classes come from the base and an incompressible torus is vertical since a horizontal surface would force $e=0$. In the three-torus each incompressible torus has product exterior, by the classification of incompressible surfaces or \cite[Proposition~3.15]{Bar}. Verify the product by \cite[Theorems~1.1--1.2]{Jrec}. Conversely such a cut gives a torus bundle with matrix $A$. If $b_1=3$ then $A=I$. If $b_1=2$ then $A-I$ has rank one, and a basis beginning with a primitive fixed vector makes $A$ upper unitriangular. Its off-diagonal entry has absolute value given by the torsion order in $H_1$. These are exactly the circle bundles $C(1,e)$ up to sign. Indeed, the matrix $\left(\begin{smallmatrix}1&a\\0&1\end{smallmatrix}\right)$ acts by $(u,v)\mapsto(u+av,v)$ on $\R^2/\Z^2$. Projection off the $u$ coordinate makes the mapping torus a circle bundle whose clutching function has degree $a$.

For either prescribed cover the quotient has the same geometry. For the torus this is the classification of manifolds covered by $T^3$ \cite[Section~4]{Scott}. For a nontrivial circle bundle over the torus, the covering group of the universal cover is virtually nilpotent and not virtually abelian. Its characteristic central fibre subgroup in the finite-index normal bundle group is normal in the full group. Thus the same Seifert fibre space theorem applies, and the Seifert geometry table forces Nil \cite[Theorem~5.3]{Scott}. In the Euclidean case the six orientable types are separated by their first homologies \cite{Wil,Scott}. For Nil all quotient types have Euclidean bases. Only finitely many occur, by the same degree and Euler-number bounds as in Section~\ref{sec:fixedseifert}. The lifted fibration on a Nil bundle is unique \cite{Scott}. Its base is the torus and the base and fibre covering degrees have fixed product, so the cone orders and the absolute rational Euler number have only finitely many possibilities. Apply the finite quotient argument there for nonzero Euler number, using \cite[Theorem~6.1]{Wil}.

For $S^2\times S^1$ use a nonseparating sphere with cut-and-capped result $S^3$, verified by sphere recognition in $\NP$ \cite{Sch}. A complete normal sphere system with vertex components exists by \cite[Theorem~5.2]{JT}, with the coordinate bound of \cite[Theorem~8.1]{Lack}. Such a system contains a nonseparating component by primeness of $S^2\times S^1$ and the connected-sum description of cutting and capping spheres \cite[Chapter~1]{Ha}. The only other closed orientable type in this geometry is $\mathbb RP^3\#\mathbb RP^3$. Certify a double cover by $S^2\times S^1$ and distinguish it by first homology using the classification \cite{Scott}.
\end{proof}

\Needspace{7\baselineskip}
\subsection{The canonical cover of a Sol semi-bundle}
\Needspace{4\baselineskip}
\begin{lemma}\label{thm:solprofile}
A closed oriented Sol semi-bundle has a unique connected two-sheeted cover with positive first Betti number. This is a Sol torus bundle. Conversely a closed connected orientable manifold with $b_1=0$ and such a torus bundle cover is a Sol semi-bundle.
\end{lemma}
\begin{proof}
The semi-bundle is two orientable twisted interval bundles over the Klein bottle glued along their torus boundaries. Each group $\langle x,y\mid xyx^{-1}=y^{-1}\rangle$ contains the boundary group $\langle x^2,y\rangle$ with index two. The common torus group $H$ is normal and the quotient is the infinite dihedral group. The preimage of the translations is the torus bundle double cover, obtained by gluing two torus collars. Its monodromy $A$ is hyperbolic by Sol geometry \cite{Scott,Zem}. In any finite-index subgroup a rational character vanishes on the intersection with $H$, since a positive power of $A$ acts there with no eigenvalue one. Every index-two subgroup whose image still contains a reflection thus has zero first Betti number, as does the original group. This proves uniqueness. For the converse use finite-cover descent of the geometry \cite[Theorem~5.3]{Scott} and the classification of closed orientable Sol manifolds, since a torus bundle has positive first Betti number.
\end{proof}

\Needspace{9\baselineskip}
\section{Orientations of geometric prime factors}\label{sec:geomorient}
The following refinement is useful when connected sums are allowed. All orientations on finite covers in this section are pulled back, and are part of the comparison.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:orientgeom}
Using the preceding fixed-target certificates, recognition of any fixed oriented closed geometric three-manifold up to orientation-preserving homeomorphism is in $\NP$.
\end{proposition}

\begin{proof}
For spherical targets use the recognition and naming theorems of Lackenby and Schleimer \cite[Theorems~1.1--1.2]{LS} to test the unoriented type. Equivalently, for the fixed target one may certify a regular universal cover by $S^3$ with the fixed deck group using \cite{Sch}, and identify the cyclic cases by \cite{KupLens}. Elliptisation and the classification invoked in Section~\ref{sec:degreeIII} justify this alternative. For hyperbolic, closed Seifert and torus bundle targets first use Theorems~\ref{thm:fixedhyp}, \ref{thm:fixedseifert}, \ref{thm:solmark} and Proposition~\ref{prop:smallgeom} as applicable. We refine these tests by keeping orientations. For Sol semi-bundles the double cover and coset tests below directly certify the oriented type.

\Needspace{7\baselineskip}
\subsection{Spherical and \texorpdfstring{$S^2\times\R$}{sphere times line} geometries}
We will use the oriented linking pairing $\ell$ on the torsion of first homology. To compute $\ell(x,y)$, take the Poincar\'e dual of $x$, choose a preimage in $H^1(-;\Q/\Z)$ under the connecting map from $0\to\Z\to\Q\to\Q/\Z\to0$, and evaluate it on $y$. The ambiguity comes from a rational character, which vanishes on torsion. The universal coefficient theorem identifies the quotient of all such characters by the rational ones with the character group of the torsion, proving nonsingularity. Equivalently, solve for a rational cochain bounding an integral cocycle dual to $x$, then reduce its evaluation on $y$ modulo $\Z$. This calculation has polynomial bit complexity and changes sign under reversal of orientation.

For lens spaces we give a fixed-order version of the torsion method of \cite[Section~3, Eq.~(2)]{KupLens}, retaining the linking form to handle signs. Suppose $H_1=\Z/n$ and $n>2$. Choose a generator and calculate Reidemeister torsions at \emph{all} nontrivial $n$th roots of unity, using coherent lifts of cells. Write the convention of \cite{KupLens}, inverting torsions if necessary, so the two-factor formula in a standard lens cell structure is
\[
                       (1-z^a)(1-z^b),\qquad a/b=k^{\pm1}\pmod n
\]
for $L(n,k)$, where both exponents are units. The same cellular calculation applies to every $z^n=1$, $z\ne1$, since the two factors are nonzero. The ambiguity across this whole list is \emph{one} signed monomial $\pm z^c$. Indeed cell lift changes and elementary cellular expansions multiply all specializations by the same signed group element. PL homeomorphisms preserve this class by common subdivision \cite{MilW,Moise}. All fields and the number of specializations are bounded since $n$ is fixed. The determinants are computable by exact polynomial-bit elimination.

Require an identification of the cyclic groups matching both the torsion list up to this ambiguity and the oriented linking pairing. If a wrong orientation passes, comparison with an unoriented homeomorphism gives an automorphism $u$ of the cyclic group negating the linking form and preserving the torsion list. Nonsingularity implies $u^2=-1\bmod n$. Equality of the torsion lists implies equality of the two-factor polynomials up to a signed monomial in $\Z[z]/(z^n-1)$, since both vanish at $1$ as well. In the expanded polynomial the positive exponents with multiplicity are $0,a+b$ and the negative ones are $a,b$. There is no cancellation between signs. Their four cross-differences form the multiset $\{\pm a,\pm b\}$, unchanged by overall sign or translation. Hence multiplication by $u$ preserves this multiset. Since $u\ne\pm1$, one has $ua=\pm b$ and $k^2=-1\bmod n$. Such a lens space is amphichiral, by interchanging the two complex coordinates and conjugating one of them. The orders one and two are amphichiral too.

For a noncyclic spherical group $G$ use the cover corresponding to an order-four cyclic subgroup, following the obstruction of Neumann and Raymond \cite[Section~8]{GMNR}. View $G$ as acting freely by orientation-preserving round isometries. Every involution is $-I$ by freeness. There is an element of order four. Indeed, otherwise the order of $G$ is odd or twice odd, by the Sylow theorem and uniqueness of an involution. Its projection into $\mathrm{SO}(3)\times\mathrm{SO}(3)$ under the quotient of $\mathrm{SO}(4)$ by $\{\pm I\}$ then has odd order. Both factor images are cyclic. Indeed, a nontrivial odd-order rotation group of order $r$ acts on the two-sphere with exceptional orbit sizes $r/m_i$ for odd $m_i\ge3$. Counting pairs of a nonidentity rotation and a fixed point gives $\sum_i (1-1/m_i)=2-2/r$, forcing two exceptional orbits with $m_1=m_2=r$. The group therefore fixes an axis pointwise. Their inverse image lies in a torus of $\mathrm{SO}(4)$, and a finite subgroup of this torus acting freely is cyclic since its projection to a rotation circle on a coordinate plane is injective.

Every element of order four squares to $-I$. In quaternionic coordinates $q\mapsto a q b^{-1}$ this forces exactly one factor to be $\pm1$ and the other a pure imaginary unit. The two types cannot occur together in one group. The product of one of each type would be nonidentity with a fixed point since pure imaginary units are conjugate. All order-four cyclic subgroups therefore give the same oriented quotient of the three-sphere, an oriented lens space with first homology $\Z/4$. Its linking pairing distinguishes its two orientations since all units square to one modulo four. Certify an epimorphism of the input group to the fixed $G$, automatically an isomorphism after the first test. Construct the cover for an order-four subgroup by its coset action and compare the oriented pairing to that of the fixed model. Both oriented types in the $S^2\times\R$ case admit reflections, using the product or the connected sum of two copies of $\mathbb{R}P^3$.

\Needspace{7\baselineskip}
\subsection{Seifert spaces with infinite group}
For a hyperbolic base of zero rational Euler number keep the orientations in the finite quotient argument of Section~\ref{sec:fixedseifert} and require $\delta=+1$. Choose the fibre signs and orient the surface quotients so that base followed by fibre gives the prescribed total orientation. The same inverse-limit argument with oriented candidates gives $\mu_{d^{\prime}p_i}\equiv\lambda\pmod{p_i}$ for each $i$ and hence equal oriented cone residues. The orientation double of a nonorientable base duplicates each oriented residue, so equality persists after halving multiplicities. This yields the oriented type by Seifert classification.

For nonzero Euler number and aspherical base, including Nil, the same circle bundle cover $C_X\cong C(g,e)$, $g\ge1$, gives a short orientation test. Choose a primitive integral character of $C_X$ and reduce it modulo four. Every such character kills the fibre because its homology class is torsion. Its reduction therefore defines the pullback of the bundle under a connected four-sheeted base cover. By the Euler covering formula this is, up to orientation,
\[
                 C(4g-3,4e).
\]
All choices give the same oriented type once the orientation of $C_X$ is fixed, since the signed Euler number is multiplied by four. Compare its linking pairing with that of the corresponding oriented model cover. The torsion group is cyclic of order $4|e|$. A nonsingular pairing on it cannot be isomorphic to its negative, since an isomorphism would have to multiply a generator by a unit $u$ satisfying $u^2\equiv-1\pmod4$. Thus the test determines the sign upstairs. The sign also determines the oriented type downstairs after the unoriented test. Indeed the Seifert structure is unique up to isomorphism in these geometries, and the signed Euler number is multiplied by the positive ratio of the base and fibre degrees under every oriented covering \cite[Theorems~3.6 and~3.9]{Scott}.

The Euclidean case admits a direct integral test. Among the six orientable flat types \cite{Scott}, five models are the torus bundles of cyclic orders $n=1,2,3,4,6$ in $\mathrm{SL}_2(\Z)$. In this order their first homologies are
\[
  \Z^3,\qquad \Z\oplus(\Z/2)^2,\qquad
  \Z\oplus\Z/3,\qquad \Z\oplus\Z/2,\qquad \Z ,
\]
by the bundle presentation. The sixth has diagonal half-turn holonomy and can be represented by the group generated by unit translations and
\[
 (x,y,z)\mapsto(x+\tfrac12,-y,-z),\qquad
 (x,y,z)\mapsto(-x,y+\tfrac12,-z+\tfrac12).
\]
Each nontranslation coset has a half translation along its fixed axis. The linear parts have no common invariant vector, so the quotient is flat with $b_1=0$. Negation of all coordinates normalises this group. The first two torus bundles also admit reflections. For $n=3,4,6$, take either primitive integral generator $\alpha$ of $H^1$ and the cyclic cover of degree $n$ obtained by reduction. This is a three-torus. Orient its first homology lattice by triple cups and take the oriented plane kernel of the pulled back $\alpha$, using the positive quotient direction. Let $A$ be the action on this plane of the deck generator corresponding to $1$ modulo $n$. For any nonzero plane vector $v$, the sign of $\det(v,Av)$ is independent of the vector since there is no real eigenline. Replacing $\alpha$ by $-\alpha$ reverses the plane orientation and inverts the generator, preserving the sign. Reversing the total orientation changes the sign. This is the required comparison.

\Needspace{7\baselineskip}
\subsection{Marked bundles and Sol semi-bundles}
For a hyperbolic core the oriented marking of a fibred cover can be tested in the proof of Theorem~\ref{thm:marked}. Use the orientation of the labelled crossing pattern relative to the ambient orientation and the chosen positive transverse direction. This is read at one addressed crossing. Include the sign of any adjustment by a model outer automorphism in Theorem~\ref{thm:fixedhyp}. The resulting isometry has the required sign since its lift realises the adjusted marking up to homotopy, and the covers use the pulled-back orientations.

For Sol bundles use the oriented basis of Theorem~\ref{thm:solmark} and the determinant of its conjugator. To see why this also captures the sign of an arbitrary homeomorphism, choose the primitive character in the direction carried over from the model. The restriction to its kernel is then an integral matrix intertwining the two actions. Its determinant is the degree of the lift on the second homology of the infinite cyclic cover, since this cover retracts onto a fibre. The fibre class downstairs is dual to the chosen character, so naturality of cap product identifies that determinant with the total degree. Thus an oriented homeomorphism supplies a positive marking even if it was not initially given as a bundle map.

For a fixed Sol semi-bundle first require $b_1=0$. Supply a connected double cover $Y$ identified as an oriented marked torus bundle with the canonical double of the model by Theorem~\ref{thm:solmark} with the sign test above. By Lemma~\ref{thm:solprofile} this forces the input to be a Sol semi-bundle and identifies its canonical double. Write its group as $\Gamma=H\rtimes_A\Z$ with $H=\Z^2$ the fibre group and $A$ the conjugation by a positive generator, using one convention on the model and input. The fibre subgroup is intrinsically the kernel of a primitive integral character of this bundle since $b_1(Y)=1$. In the semi-bundle group $H$ is normal with quotient the infinite dihedral group, by the two Klein presentations. A representative outside the bundle group acts on $H$ by a matrix $S$ of determinant $-1$ with $S^2=I$ and $SAS=A^{-1}$. Changing the representative multiplies $S$ on the left by a power of $A$. Require that the coset $\langle A\rangle S$ agree with the model coset $\langle A\rangle S_0$.

This is sufficient with orientations. View the $H$-cover as the chain of torus collars over the real line obtained by unfolding the two Klein pieces. The positive cyclic generator chooses a direction. Consecutive endpoint reflections of an interval in this direction act by $S,AS$, after choosing its first reflection. Every reflection in the dihedral quotient occurs as such a first reflection. In the common fibre lattice the two primitive eigenlines of each reflection are exactly the two Klein boundary basis lines $(x^2,y)$. Each choice of their signs is realised by a Klein piece map by independently changing the signs of $u,v$ in the standard model $(\R^2/\Z^2\times[-1,1])/\tau$, where $\tau(u,v,t)=(u+\tfrac12,-v,-t)$. Thus equality of the ordered pair of reflections allows the marked torus map to extend over both ends, using collar isotopy. Its sign on the interior is the sign of the marked torus times the chosen interval direction, precisely the sign tested on $Y$. Conversely an oriented homeomorphism lifts to the canonical bundle cover and carries this reflection coset to the corresponding coset. The transported fibre marking can be used in the certificate. The conjugator adjustment of Theorem~\ref{thm:solmark} preserves this coset, since conjugating $S$ by $A^j$ gives $A^{2j}S$.

For the finite test fix a large integer $k$ and put
\[
       P=H/(A^k-I)H,\qquad Q=P\rtimes_A(\Z/k).
\]
Give flat $Q$-labels on $Y$ restricting on the two marked torus generators to their reductions in $P$ in a common frame. Such labels exist by the bundle presentation. Evaluate the deck translates of these two loops in another common frame by pulling the labels back, using the based loops and matrix powers of Theorem~\ref{thm:solmark}. The values, compared up to simultaneous conjugation, give $S$ on $P$ up to powers of $A$. Indeed conjugation on $P$ by any element of $Q$ is such a power and the outside conjugates of fibre words lie in $H$. The sublattice $(A^k-I)H$ is preserved by a reversing matrix. No choice of a based path downstairs has to be certified.

To prove that a fixed $k$ suffices, let $C=SS_0^{-1}$. It commutes with $A$ and has determinant one. After left multiplication by a power of $A$ it lies in a bounded set, since in a real eigenbasis it is diagonal with reciprocal entries and the absolute value of the expanding entry can be placed in $[1,\rho(A)]$. Keep this normalised $C$. A passing finite test gives $C\equiv A^j$ on $P$ with $|j|\le k/2$. Then $\det(CA^{-j}-I)$ is divisible by $\det(A^k-I)$, by inclusion of the image lattice. Its absolute value is $O(1+\rho(A)^{k/2})$ by the determinant-one trace formula, uniformly for the normalised matrices. The divisor grows as $\rho(A)^k$. For sufficiently large fixed $k$ the determinant is zero, and a diagonal determinant-one matrix with an eigenvalue one is the identity. This gives the required integral coset equality. All finite labels and degrees in the test were fixed in advance.
\end{proof}

\Needspace{9\baselineskip}
\section{Gluing hyperbolic pieces}\label{sec:joint}
\Needspace{5\baselineskip}
\begin{theorem}\label{thm:joint}
Let $M$ be a fixed compact connected orientable irreducible manifold with empty or incompressible toroidal boundary and with all JSJ pieces hyperbolic. Then $R_M\in\NP$. The JSJ graph may have loops and multiple edges.
\end{theorem}
The problem in gluing two pieces is to identify the two copies of each cutting torus after simplifying the triangulation on both sides. The input supplies no peripheral parametrisations. We first treat hyperbolic pieces, where a connected part of the cut triangulation carries the whole fundamental group. This case also supplies the boundary marking used later for doubles.

\Needspace{7\baselineskip}
\subsection{Marking a hyperbolic core on homology}
Recall from Agol \cite{AgR} that a group $\Lambda$ is \emph{residually finite rationally solvable} (RFRS) if there is a decreasing sequence $\Lambda=\Lambda_0\supseteq\Lambda_1\supseteq\cdots$ of finite-index normal subgroups with trivial intersection and $\ker(\Lambda_i\to H_1(\Lambda_i;\Q))\subseteq\Lambda_{i+1}$ at every stage. We need the following consequence. For a virtually RFRS group $G$ and a finite collection of free abelian subgroups $P$ of finite rank, there is a finite-index normal subgroup $K$ of $G$ such that, for every conjugate $P'$ of every $P$ in the collection,
\begin{equation}\label{eq:perinj}
                     H_1(K\cap P';\Q)\longrightarrow H_1(K;\Q)
                     \quad\text{is injective.}
\end{equation}
Indeed, in a finite-index RFRS subgroup take a descending filtration $G_i$ of finite-index subgroups with trivial intersection and with
$\ker(G_i\to H_1(G_i;\Q))\subset G_{i+1}$. Identify all $(P\cap G_i)\otimes\Q$ with $P\otimes\Q$. The kernels of their maps to rational homology are a descending sequence of rational subspaces. A nonzero vector in their intersection could be scaled to a nonzero $p\in P\cap G_0$ which by induction belongs to every $G_i$, impossible. The kernels thus vanish at a finite stage. Take a common stage and its normal core. Passing to finite-index subgroups preserves injectivity by composition, and normality handles conjugates. We apply this observation to hyperbolic and mixed three-manifolds. Their groups are virtually special by the work of Agol, Wise and Przytycki--Wise \cite{Agol,Wise,PW,AFW}. Agol's result on right-angled Artin groups \cite[Corollary~2.3]{AgR} then gives virtual RFRS, since the property passes to subgroups by intersecting the filtration.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:markboundary}
For a fixed hyperbolic core $V_0$ the positive certificate for $V\cong V_0$ can also specify the boundary permutation and integral homology maps of a homeomorphism on all boundary tori. Every realisable such system is attainable.
\end{lemma}
\begin{proof}
Choose the regular fibred cover $Y_f\to V_0$ of Section~\ref{sec:hyp} to have property \eqref{eq:perinj} on all cusps by passing to a common normal refinement. As before write $Y$ for the actual covering above $V$. We first recover the action on rational first homology of the marking $m:Y_f\to Y$ from Theorem~\ref{thm:marked}.

The Thurston norm on an integral class is the least sum of $\max\{0,-\chi\}$ over components of a properly embedded oriented surface representing its Poincar\'e--Lefschetz dual. The extension to real classes has a rational polyhedral unit ball \cite{ThurNorm}. On a hyperbolic core this is a genuine norm \cite{AFW}. Supply an integral lattice isomorphism
\[
 L:H^1(Y;\Z)\longrightarrow H^1(Y_f;\Z)
\]
and verify that it is an isometry. For each vertex of the fixed rational norm ball certify the norm of its inverse image after clearing denominators \cite[Theorem~1.5]{Lack}. This gives inclusion of one ball in the other. Their volumes in lattice coordinates agree because a homeomorphism has already been certified, so inclusion is equality. All entries of the true map have polynomial bit length. In a polynomial-bit integral cocycle basis the norm of each basis element is at most a constant times the sum of its absolute edge values over the tetrahedra, by taking a dual surface. Its coordinates after isometry to a fixed normed lattice are bounded by a fixed multiple of that norm. Minors bound the inverse.

Check that $L$ sends the oriented fibre-dual class to the model fibre-dual class, using the signed incidence test of Lemma~\ref{lem:nonfib}. Check also that its restrictions on fibre loops agree with the marking modulo one constant prime $p$. Explicitly, for a basis of $H^1(Y;\Z)$ evaluate modulo $p$ on the marked generators by the cyclic sheet test of Theorem~\ref{thm:marked} and compare with $L$ on the fixed generators. Choose $p$ larger than the order of the integral isometry group of the fixed norm ball, which is finite because the vertices span. Require $p$ also to separate the matrices of its distinct elements entrywise upon reduction, meaning that no two whole matrices agree. Then $U=L(m^*)^{-1}$ fixes the fibre-dual class and is the identity modulo $p$ on the quotient by its span. Indeed the kernel of restriction to the fibre over $\mathbb F_p$ is exactly the span of that class by the bundle presentation. Thus $(U-I)^2=0$ modulo $p$. The reduced matrix has order dividing $p$ and prime to $p$, hence is the identity. Our choice of $p$ forces $L=m^*$.

The fibre marking identifies the punctures by the peripheral faces of the crossing graph in Lemma~\ref{lem:curve-cert}. One needs to know the actual ambient cusp of each of these faces. For clarity this is a component test on the original normal surface. Mark the sectors of the graph, and on each boundary arc of a normal disc mark the index of the ambient boundary torus. On the polynomial support use the region pairings of Lemma~\ref{lem:curve-cert}. Outside it use intervals of the coned normal triangles, one interval per disc type and side in each tetrahedron. Split at the listed triangle addresses. Join neighbouring unlisted triangles along their common sides and join them to each incident region in a listed triangle across an empty common side. Mark only the presence of a boundary index by additive indicator weights. Identical disc types in a tetrahedron have identical boundary incidences. Edges between a listed and an unlisted triangle have no crossing of the graph. Thus the combined weighted orbit test associates a boundary torus to each peripheral face, without any arbitrary choice in filling the complement of the small support. Boundary circles in one monodromy orbit lie on the same torus and each torus arises this way.

For corresponding cusps upstairs both inclusions into first homology are injective over $\Q$. Solve for the map on the torus by composing its inclusion with the homology map dual to $L$ and inverting the other inclusion on its image. The result is the actual integral torus map. To allow a change of marking by any isometry of $Y_f$, compose by its fixed homology and cusp maps. In particular use the adjustment matching the deck actions in Theorem~\ref{thm:fixedhyp}. The extension isomorphism there restricts to the adjusted marking on the kernel up to inner automorphism. On peripheral homology the same compatibility holds. A cusp group in a torsion-free finite-volume orientable hyperbolic lattice is its own normaliser and is abelian, so choices of paths give no extra peripheral action.

For each downstairs cusp compute the induced linear map from the commutative square of covering maps and an upstairs cusp map. Both vertical maps are invertible over $\Q$. This determines the integral map of the resulting downstairs homeomorphism. All lift choices over a cusp must agree. Throughout we can report the map in either direction, by inversion. To obtain all realisable systems in the direction $V_0\to V$, precompose the resulting map with the isometries of $V_0$. This suffices by Mostow--Prasad rigidity and the description of peripheral normalisers \cite{Mostow,Prasad,AFW}. In particular the determinant in oriented boundary bases records the orientation of that map when there is a boundary. This proves the assertion.
\end{proof}

\Needspace{7\baselineskip}
\subsection{A component retaining the fundamental group}
In the following argument the term \emph{parallelity bundle} has its usual meaning for a normal cut. Parallel normal discs give interval bundles between successive sheets. Their union in a cut piece has horizontal boundary on the cut tori. Its vertical frontier is a disjoint union of properly embedded annuli. We refer to the closure of its complement as the guts.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:guts}
Suppose $V$ is a compact orientable hyperbolic core with nonempty torus boundary and is written as guts and parallelity bundles as above. One component $G$ of the guts surjects on $\pi_1 V$, and every other component has abelian image. Moreover $G$ meets each boundary torus in a set with nonempty relative interior.
\end{lemma}
\begin{proof}
First cut along all frontier annuli that inject on fundamental groups. In a finite-volume hyperbolic core they are boundary-parallel by the absence of essential annuli \cite{AFW,CM}. Each cuts off a product between an annulus in a boundary torus and the given annulus, and the other side carries the full group. The outermost such products have disjoint interiors. Indeed the parallelism side is characterized as the side with cyclic image, and for disjoint separating annuli these sides are disjoint or nested unless their union covers the manifold. In the last case the two opposite sides would both have cyclic image for one of the annuli, impossible since its nonparallelism side carries the full group. Pushing the boundary through them leaves a main copy of $V$. On each original boundary torus a nonempty open region of that copy still carries a nontrivial loop. Its removed bands are finitely many disjoint closed essential annuli separated by open annuli.

Cut the main copy along the remaining annuli. Their core groups map trivially into $\pi_1V$. Van Kampen, after killing the images of these core groups in each vertex group, gives a free product of the resulting vertex quotients and the free group of the dual graph. Indeed killing the core groups in the total group changes nothing. The lattice group of $V$ is noncyclic. It is freely indecomposable by the bounded case of the Kneser conjecture \cite{HeilBound,AFW}, since $V$ is irreducible with incompressible boundary. Hence exactly one component carries the full group and the others have trivial image in it. In the open region on each boundary torus one can still find a nontrivial loop avoiding all remaining annulus ends. These ends are null-homotopic circles, so one can detour off their outermost discs. If the region is an annulus the discs of circles in its interior lie in that annulus. Thus the full-group component meets every original boundary torus in an open set.

It cannot be a parallelity bundle component. A product interval bundle has image carried by its horizontal boundary in a torus. In a twisted bundle an index-two subgroup is carried there, so its image is virtually abelian. This proves the lemma, including the cases with no annuli of one or both kinds.
\end{proof}

\Needspace{7\baselineskip}
\subsection{From the actual cut to a small cut}
Here we detail how the lemma is used algorithmically. Denote the normal torus system in $X$ by $\mathcal T$. Construct the small triangulations of the pieces as in \cite[Theorems~9.3 and~11.4]{Lack}. Keep the guts, the attaching annuli, and a flag for whether a boundary patch is old or is a copy of a cutting surface. Only the interval bundles are replaced. We require polynomial size and cap the number of components of $\mathcal T$ by the fixed model count \emph{before} triangulating the cut, using \cite[Theorem~16]{AHT}. In particular, an entire interval bundle with closed horizontal boundary can be retained as its own bounded-size component. There are at most twice the model count of such components. The rest of the size bound follows from the nonparallel handle count and the bound on the number of attaching annuli in the proof of \cite[Theorem~11.4]{Lack}. Their base types and vertical attachments determine the replacement relative to the guts, with the orientation and horizontal sides of each attaching strip respected. For an orientable base use its two horizontal sheets and their boundary identifications. For a nonorientable base use its orientation interval bundle. On a base with boundary the prescribed boundary parametrisations extend when they preserve a common orientation in the orientable case. In the nonorientable case sliding a boundary around a one-sided loop allows either local sign. These facts follow by capping with marked discs and isotoping the boundary maps in collars. The relative signs for an orientable base are obtained by following the two horizontal sheets, or by the orientation double of the interval lists. In the orientable total space the interval sign then follows from the base sign and the total orientation. We thus have a homeomorphism between each actual and small cut piece equal to the given identification on the guts. No identification of the two entire triangulated copies of a cut torus is assumed.

Two elementary bookkeeping operations are useful here.
\begin{enumerate}
\item Retain the addresses of the nonparallel cells. In the dual handle construction there are boundedly many nonparallel pieces per original $0$- or $1$-handle. They are read at the ends of the stacks of each disc or arc type and between different types. Lower-dimensional faces are matched by the order of the parallel sheets, splitting index intervals at the listed ends. This is the explicit complement in the proof of \cite[Theorem~11.4]{Lack}. With a polynomial subdivision, an edge path in these pieces gives an itinerary of polynomial length through original tetrahedra, using the incident tetrahedra in order around an original edge as needed. In particular a spanning-tree list of generators of each guts component can be lifted in any given constant-degree cover of $X$. An ambient cocycle is evaluated on a closed itinerary by moving each crossing to a vertex of its common face and joining successive vertices within tetrahedra. This changes the loop only by homotopy in the ambient manifold.
\item An open boundary patch in the guts has a point in a named sheet on a specified side of a cutting torus, or on the old boundary. For a lifted point determine the component of the inverse image by the normal disc interval orbits, assigning an indicator at the queried address. The same procedure with two side states distinguishes the two copies after cutting. Transverse orientations are propagated by the side states of Lemma~\ref{lem:nonfib}, using \cite[Theorem~16]{AHT}. Thus a single point on each side suffices to identify the copies, including when both belong to one block. Equivalently use two indicators to test whether two addresses lie on the same lifted torus. This never requires expanding a long stack.
\end{enumerate}
To recognise $G$ from Lemma~\ref{lem:guts} it suffices to exhibit a homomorphism from the group of the small piece to a fixed finite group with noncommuting images on $G$. Such a quotient exists by residual finiteness of the fixed hyperbolic group \cite{AFW} and surjectivity. All other guts components have abelian image. Hence the test is sound once the individual hyperbolic type is certified.

Let $\widetilde X\to X$ be a supplied connected cover of fixed degree. The lifted pieces can be realised as covers of the small cut pieces, with the same restriction on $G$. Guess the sheet permutations on the small pieces and require that on $G$ they coincide with the actual restrictions, up to an explicitly given sheet identification at a basepoint. Compare generator permutations by the first bookkeeping operation. Since $\pi_1G\to\pi_1V$ is onto, this identifies the two coverings over the actual-to-small homeomorphism, including the prescribed identification over $G$. Every connected lifted piece $\widetilde V$ has a connected lift of $G$ in it surjecting on $\pi_1\widetilde V$. Indeed a loop downstairs representing an element of the covering subgroup can be represented in $G$, and then lifts closed. Every boundary component upstairs has a patch in this lift, so the second bookkeeping operation pairs the corresponding lifted boundary tori unambiguously.

Consequently each rational class on $\widetilde X$ restricts computably and exactly to each small lifted piece. Evaluate it on the lifted generators of the lifted guts component, then solve the linear equations for a class on $\widetilde V$ with these evaluations. It exists by the covering identification, and is unique by the surjectivity just proved. This argument is needed because the norm comparison in \cite[Addendum~11.5]{Lack} on its own would not justify equality of markings.

\Needspace{4\baselineskip}
\begin{lemma}[Passing to a subfamily of the cutting tori]\label{lem:nestedguts}
Let $\mathcal S\subseteq\mathcal T$ be an actual subfamily of a bounded normal torus system. In a small model of the cut along $\mathcal S$ one can compute the images in first homology of the loops in the retained handles of the full cut along $\mathcal T$. The time is polynomial in the size of the triangulation, the bit length of the normal coordinates and the lengths of the handle itineraries. The same holds after applying a specified simplicial automorphism of the triangulation that preserves $\mathcal T$.
\end{lemma}

\begin{proof}
Use the parallelity handles of \cite[Section~9.2 and the proof of Theorem~11.4]{Lack}, before any enlargement of the interval bundles. Realise both cuts in the same dual handles by erasing the sheets of $\mathcal T\setminus\mathcal S$ and retaining the others. A nonparallel handle of the full cut lies in a nonparallel handle of the partial cut. We verify this locally.

In a tetrahedron the prism between two normal discs of the same type contains no vertices. Each intervening normal disc separates the two ends of this prism, since otherwise one side of that disc would contain no vertex. It therefore gives the same partition of the vertices and has the same type. Thus the prism is a union of gaps between parallel discs of the full family. In a face the corresponding statement uses only arcs. The strip between parallel arcs contains only arcs cutting off that same corner. This works even when the discs responsible for those arcs in a neighbouring tetrahedron have different types. In the handle about an edge, the interior gaps between successive intersection points are parallelity handles, and end gaps remain at the ends. Vertex handles are unaffected. These assertions use the usual dual handles, in which sheets are discs, thickened arcs or thickened points according to the index.

For explicit bookkeeping, use weighted interval orbits of the full family \cite[Theorem~16]{AHT}. A unit indicator at a chosen disc names its component. A further weight counting the entries in a specified initial subinterval of a stack gives the rank after deletion by summing over the retained components. This adds at most two breakpoints. The same method works on a face or edge by counting in one incident tetrahedron. Consequently, for each visited handle we know the containing handle and the attaching region through which the path enters the next one. Equal component vectors cause no ambiguity because the indicators distinguish the components in the full family.

One may represent generators by the cores of the $1$-handles and connecting paths in the $0$-handles. The higher-index handles only impose relations on the fundamental group. For the image itinerary join corresponding attaching regions inside the containing $0$-handles and cross the indicated $1$-handles. The choices are homotopic there since the handles and individual attaching discs are balls. This gives the actual homology class in the partial cut, since the replacement of the partial parallelity bundle fixes all the handles used. With a simplicial symmetry first permute the original handle addresses and reverse local ranks where appropriate. This proves the assertion also for translates.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
The case of one hyperbolic piece without seams is Theorem~\ref{thm:fixedhyp}. Otherwise fix a normal cover of $M$ satisfying \eqref{eq:perinj} on all its JSJ tori. This is possible by virtual specialness of mixed manifolds \cite{PW}. Guess the normal tori in $X$ with the number and weight bound required for the JSJ family of a positive instance \cite[Proposition~2.4]{MijIII}, \cite[Theorem~11.3]{Lack}. In particular $2^{80t^2}$ normal discs suffice for $t$ tetrahedra. The interval orbits give the component counts and Euler characteristics, and the transverse double checks two-sidedness. Certify their topology and the types of the small cut pieces, together with boundary identifications to model pieces by Lemma~\ref{lem:markboundary}. In this argument any such decomposition with the required final gluing is sufficient for soundness. Guess a connected cover of the fixed degree and perform the preceding restriction tests.

For each lifted torus $\widetilde T$ take the two small boundary copies $T_1,T_2$. The two maps
\[
 H_1(T_i;\Q)\xrightarrow{\,J_i\,}H_1(\widetilde X;\Q)
\]
are known by dualizing the computed restrictions and composing with the small boundary inclusions. Require rank two and equal images. The actual lifted identification from side one to side two is the unique solution $A$ of $J_2A=J_1$. If $P_i$ are the two projected homology maps to the small downstairs boundary tori, their matrices are computed from the small simplicial covers and are invertible over $\Q$. The downstairs identification is exactly
\[
                                P_2 A P_1^{-1}.
\]
Require an integral unimodular answer and agreement for all lifts. Compare these matrices in the marked model bases to the target gluings, with a guessed correspondence of pieces and ends. No independent choice of a boundary symmetry on a single cusp is allowed unless realised by the same homeomorphism of that whole block. Equality suffices by the classification of torus maps up to isotopy \cite{FM} and collar extension. Conversely, pull back the fixed cover and the gluing data by a homeomorphism to obtain a certificate. Property \eqref{eq:perinj} gives rank two. The number of pieces and the covering degree are fixed, and all restriction computations are polynomial-bit linear algebra. This proves the claim.
\end{proof}

\Needspace{9\baselineskip}
\section{Descending marked boundary data}\label{sec:descent}
We now allow Seifert and hyperbolic blocks in the same decomposition. The input is still a single triangulation.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:assembled}
For every fixed compact connected orientable irreducible $M$ with boundary empty or a union of incompressible tori, $R_M\in\NP$. The same holds with a prescribed orientation and prescribed names on the original boundary components.
\end{theorem}
For closed geometric targets use Sections~\ref{sec:hyp}--\ref{sec:geomorient}, including Sol bundles and semi-bundles. For a single hyperbolic block with boundary use Lemma~\ref{lem:markboundary}. For a single Seifert piece with boundary use Jackson's recognition and naming theorems \cite[Theorems~1.1 and~1.2]{Jrec}, in that order, retaining the orientation as explained below. Ordinary boundary permutations and the allowed signs in such a block are realised by the maps of Section~\ref{sec:extension}. A torus collar also admits orientation-preserving interchange of its ends, by reversing both the interval and one circle. In the remaining cases consider the minimal JSJ decomposition. The pieces are hyperbolic cores, Seifert pieces with negative base orbifold Euler characteristic, or orientable twisted interval bundles over the Klein bottle. Call the last type a Klein piece. It has a single boundary. A product torus collar is unnecessary in a minimal system unless the manifold is already covered by the elementary cases. These alternatives follow from the JSJ and geometrisation theorems \cite{Ha,Scott,AFW}. For oriented recognition keep the prescribed orientations on all cuts. For ordinary recognition one may first guess a single global orientation. In either case prescribe the required correspondence on any named original boundary components.

\Needspace{7\baselineskip}
\subsection{Covers with scalar peripheral maps}
A torus cover is called $n$-characteristic here if the image of its lattice is $n$ times the whole base lattice. Use the same $n$ on all the cutting and uncut boundary tori. Division by $n$ after projection then identifies the upstairs lattice integrally with the downstairs lattice. In particular no action of a torus deck translation is visible in these coordinates.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:percover}
Suppose the minimal torus decomposition has at least one edge, with torus bundles and unions of two Klein pieces excluded. Alternatively, allow a single hyperbolic or negative-base Seifert piece with nonempty torus boundary. One can fix a connected regular finite cover of the target with the following properties.
\begin{enumerate}
\item The maps over the tori are $n$-characteristic. Every negative-base Seifert piece lifts to products of circles with orientable surfaces of positive genus. Klein pieces lift to torus collars.
\item If there is a hyperbolic piece or nonempty boundary, all these tori upstairs inject individually on rational first homology of the covering manifold.
\item In the remaining closed graph case, after suppressing the lifted Klein collars the graph of the lifted products can be required to be simple, with at least three incident edges at each vertex.
\end{enumerate}
\end{lemma}
\begin{proof}
If there is boundary, attach a fixed one-cusped hyperbolic core to each exposed torus solely to construct a cover. Incompressibility and irreducibility persist and these additional tori are JSJ tori. The covers eventually obtained restrict to regular covers on each component over the original manifold, since the preimage of a normal subgroup under the inclusion homomorphism is normal. Homological injectivity in the larger manifold implies injectivity in that component by composition. Thus work with a closed manifold.

When there is a hyperbolic piece, start with the normal cover provided by \eqref{eq:perinj} and virtual specialness \cite{PW,AFW}. Otherwise start with the identity. By efficiency of the JSJ decomposition \cite[Theorem~A]{WZ}, refine by a normal finite cover inducing on every Seifert group a subgroup of any prescribed finite-index subgroup. For the negative bases prescribe pullbacks of orientable surface covers of the base orbifolds. For existence, the base orbifold group with nonempty boundary is a free product of a free group and the cyclic cone groups. The kernel of projection to the product of the cone groups is torsion-free by the normal form for a free product. Intersect with the orientation subgroup. The resulting orbifold cover is an orientable surface, since the subgroup meets all conjugates of the cone groups trivially. Each of these surfaces has boundary, so the oriented circle bundle pulled back to it is trivial. Arrange positive genus by further base covers if necessary. For a planar surface with $b\ge3$ boundary circles the cyclic three-fold cover nonzero on every boundary has genus $b-2$. Use opposite pairs of nonzero values in $\Z/3$, together with a triple of ones for an odd count. Once the genus is positive, take another cyclic cover of degree three by sending a handle generator to $1\in\Z/3$ and all remaining standard generators, including the boundary loops, to zero. Every boundary circle then has three lifts. Each further connected finite cover still has at least three boundary components. On a Klein piece prescribe the torus double cover. Subsequent connected covers of these products retain the required types, since the circle bundle over the induced base cover is oriented, and a finite cover of a positive-genus surface has positive genus.

Choose an even integer $m$ for which $m\Z^2$ is contained in every current peripheral sublattice. By \cite[Theorem~3.2]{WZ} there are finite covers of all the original pieces with a common $n$-characteristic restriction, for $n$ a multiple of $m$. Take enough copies to give equal total degree at every vertex and match the lifts across each edge. Every boundary map lifts because the sublattices are characteristic. Take a connected component and the normal core. Intersecting conjugates preserves the exact sublattice $n\Z^2$ on each peripheral group, since every elevation has this same subgroup. Intersect with the previously chosen normal subgroup. This preserves the exact sublattice as well, and injectivity on rational homology of each torus persists by composition with projection.

For the closed graph case suppress the lifted collars. The remaining edges are transverse. At a Klein piece use the basis $x^2,y$ of the boundary in $\langle x,y\mid xyx^{-1}=y^{-1}\rangle$. The identification between the two ends of the torus double cover in projected coordinates is
$B=\operatorname{diag}(1,-1)$, by conjugation by $x$. The two eigenlines are precisely the two possible Seifert slopes. A neighbouring fibre along either line would amalgamate the pieces, contrary to minimality. Otherwise the two lifted fibre lines differ. The case of two Klein pieces joined to one another has already been disposed of.

The graph of the products can be made simple by a graph cover. Orient parallel edges consistently and give all edges distinct positive shifts at most the number of edges, modulo a prime larger than twice that number. Lifting an edge adds its shift to the sheet. There are no loops or repeated edges, including for the lifts of original loops. Use a connected component. Realise this cover by copies of the blocks and collars. Take the normal core over the original manifold. All conjugates of the graph-cover subgroup inside the previous normal cover contain all its vertex groups and their conjugates, as the deck maps permute those groups. The further covering is therefore again a graph covering, preserving simplicity and the peripheral lattices. The graph-cover constructions preserve the valences. If there is no edge to start with, the manifold has already been handled.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Information retained by the verifier}\label{sec:retain}
Guess the normal JSJ family in the input $X$, the regular cover $Y\to X$ of the fixed degree, and the piece correspondence. The number of tori and the degrees are constants. Use \cite[Theorems~11.3--11.4]{Lack} and the normal orbit checks of Section~\ref{sec:joint}. Certify the types of the pieces below and above, with the product and Klein tests of \cite{Jrec} and hyperbolic tests of Section~\ref{sec:hyp}. Only finitely many types upstairs are possible at the fixed degree. Jackson's naming result takes a Seifert space as input, so first check the Seifert promise by the recognition test. For a Seifert piece with negative base use the signs of the normalised exceptional invariants in the certificate of \cite[Proposition~2.10 and Section~7]{Jrec}. Fix the orientation of its tetrahedra to the inherited one before the final comparison in that certificate. For signs use the regular fibre $f$ and the filling meridian $\mu$ on each drilled boundary torus in that certificate. Complete $f$ to any oriented integral basis $(s,f)$ by the Euclidean algorithm. Write $\mu=p s+q f$ with $p>0$, and read $q/p$ modulo one. Replacing $s$ by $s+k f$ subtracts $k$ from the ratio, and simultaneous reversal of the basis does not change it. Use the same convention on the model. If all nontrivial multiplicities are two, negating a fraction makes no change modulo one. On a hyperbolic piece a boundary homology marking detects orientation by the boundary determinant. On all types include the exterior tori in the boundary bookkeeping.

Here are details on the incidence data used in the test. In the full normal cut mark each connected sheet component and each of its two sides by interval orbits. Every small cut piece with guts inherits the orientation on its nonparallel cells. Each of its boundary components has a patch in those cells. Indeed a boundary component with no such patch would be a whole closed horizontal surface of a parallelity bundle, making that bundle an entire component. Use an address in a patch to read the component and side by the orbit computation in Section~\ref{sec:joint}. Upstairs, projecting an address identifies its downstairs incidence. Applying a deck permutation identifies the translated incidence. These are operations on the actual discs, before replacement of any long bundle. A whole orientable interval bundle with closed horizontal torus boundary is a torus collar or a Klein piece. Its horizontal ends are read on the two neighbouring sheets at an interval, with a side indicator. One can find such an interval by the parallelity component lists of \cite[Theorem~9.3]{Lack}, or by guessing one and tracking its orbit in the interval lists. Tracking both endpoint states distinguishes one connected horizontal double from two horizontal components. A collar end on an old boundary uses its boundary flag. This records both ends even if two parallel tori have identical coordinate vectors. Equivalently the pairing of ends of an entire collar is obtained by following a single interval across it. Every vertex now has incident ends, and vertex and edge maps of the covering are known.

For additional precision, the lists of intervals between consecutive parallel normal discs are indexed by the gaps of each stack. Across a gluing strip the two end ranks either both increase or both decrease by one per step. Splitting at rank breakpoints gives the same signed interval pairings as on the sheets. Mark intervals incident to nonparallel cells to distinguish a whole closed-base component from one with frontier. A whole component has no marked interval. Apply orbit counting also to the endpoint states. Membership of a given sheet address can be checked by a unit indicator. Thus the preceding exceptional whole components do not require a choice of an unverified parametrisation or an exponential walk.

Check that the stabiliser of each upstairs torus in the specified regular deck group is isomorphic to $(\Z/n)^2$. It acts regularly on a torus covering fibre. Its kernel in the downstairs torus group contains $n\Z^2$ by the exponent and equals it by the index. This verifies the precise peripheral condition. The degree $D$ of a lifted block over its downstairs block is the sum of the torus degrees at the lifts in that block of any one specified end. Loop ends are distinguished throughout.

\Needspace{7\baselineskip}
\subsection{The local extension condition}\label{sec:extension}
Fix on a negative-base Seifert model $V$ a primitive regular fibre $f_e$ at each boundary torus and an integral complement $s_e$ with ordered basis $(s_e,f_e)$ positive in the outward orientation. On an orientable base give the fibres coherent orientations. Otherwise choose them separately. A lift $W$ which is a product has a coherent primitive fibre $f_W$. The covering of a Seifert fibration is Seifert, and the product has a unique fibre slope \cite[Theorem~2.11]{Jrec}. More explicitly, the lifted regular fibre generates a normal cyclic subgroup of $\pi_1W\simeq\pi_1 F\times\Z$. Its projection to the nonabelian free factor is trivial because that factor has no nontrivial normal cyclic subgroup. On a boundary torus the slope is primitive, so it is the product fibre up to sign. Its centrality forces the lifted base to be orientable, and the quotient by the fibre has no torsion, so there are no exceptional fibres upstairs. The scalar peripheral condition implies fibre degree $n$. On each end of $W$ use the lift of $(s_e,f_e)$ under the divided projection, reversing both signs if necessary to give $f_W$. Denote the resulting section by $s'_e$, indexing each lift separately. There is a model constant $C_V$ for which
\begin{equation}\label{eq:sectioncost}
                   \sum_{e'\subset\partial W}s'_{e'}=
                     (D/n^2) C_V f_W\quad\hbox{in }H_1(W;\Q).
\end{equation}
To compute it take the pullback $\check V$ to the base orientation cover, using the identity when the base is orientable. Write $l=1$ or $2$ for its degree. Orient the fibres coherently and reverse both boundary signs where necessary. The sum of the resulting sections is $l C_V f_{\check V}$ in rational homology. This is a multiple of the fibre by projection to the orientable base, with exceptional loops rationally eliminated. The fibre has infinite order there. The cover $W$ factors through $\check V$ because its base is orientable. Transfer of this equality gives \eqref{eq:sectioncost}. Each boundary term transfers to $n$ times the corresponding divided lift on each torus over it, by the degree $n^2$. The fibre transfers to $D/(ln)$ times the upstairs fibre. Reversing all local choices coherently changes both sides by the same sign.

Suppose now that candidate images of the model boundary bases have been specified on the actual tori, with correct orientations and regular fibre slopes. Require coherent fibre signs for an orientable base. Upstairs normalise both signs to the chosen $f_W$ as above. Then \eqref{eq:sectioncost} is necessary and sufficient for simultaneous extension over the oriented block, provided its oriented type has been certified.

Indeed an oriented reference isomorphism can realise the boundary permutation and the indicated fibre signs. On the base one can permute the ordinary boundary circles away from the cone points. For orientable base one may simultaneously reverse base and fibre, using a base reflection preserving the cone labels. In a nonorientable base, pushing an ordinary boundary disc round a one-sided loop changes its local sign independently. These maps lift on the complement of the exceptional neighbourhoods by taking the product with the circle, using conjugation of the circle coordinate in orientation-reversing base charts. This is the oriented circle bundle determined by the base orientation character over a surface with boundary. At exceptional discs choose the local base maps as rotations or reflections, reversing the fibre simultaneously in the latter case. Thus the meridian slopes are preserved and the solid tori can be restored. Equivalently use the normalised oriented Seifert data of \cite[Proposition~2.10]{Jrec}.

Relative to this reference, each remaining difference is $s_e\mapsto s_e+k_e f_e$. Reversing both basis vectors does not change $k_e$. Each downstairs end occurs $D/n^2$ times in the chosen lifted piece. Hence \eqref{eq:sectioncost} is equivalent to $\sum k_e=0$. These are exactly the twists realised by fibre rotations over the punctured base with no twist on the exceptional discs. For example, join ordinary boundary circles by arcs in a tree, missing exceptional discs. A strip along one arc realises opposite unit twists at its two ends by a circle rotation winding once across the strip and equal to the identity at the sides. Trivialise the bundle on this disc. A reversal of the local base and fibre orientations together leaves the twist coefficient unchanged. Such pairs generate the integral vectors with zero sum. This proves sufficiency.

Here and below all actual torus lattices are represented in divided coordinates of a chosen lift. A candidate basis on one lift is required to give its deck translates on all other lifts. Torus stabilisers act trivially in these coordinates. For orientable base check that one sign of $f_W$ works on all the ends at $W$ before any individual reversals. This checks precisely coherence downstairs since each downstairs end occurs and the base orientation lifts. For a nonorientable base use independent paired reversals.

To make the descent explicit, let $P_T=(p|_T)_*/n$ be the divided projection of an actual lift $T$ under the cover $p$. For each deck transformation $g$ we have $P_{gT}g_*=P_T$. If $A_T$ is a candidate map from the model torus lattice, then $A_{gT}=g_*A_T$ means precisely that $P_TA_T$ is independent of the lift. The maps $P_T$ justify the test and need not be computed.

For a Klein piece it suffices to compare the two ends of a lifted collar. In divided coordinates the transition through it agrees with the action $B$ above on the unique downstairs boundary. Indeed the collar cover factors through the torus double, whose two projections differ by conjugation by $x$. If $J$ is the homology identification from one physical end $T$ of the lifted collar to its other end $T'$, require $JA_T=A_{T'}B$. Applying $P_{T'}$ shows that the descended map intertwines $B$ with the actual transition $P_{T'}JP_T^{-1}$. In the model coordinates an integral automorphism commuting with $B$ is diagonal with entries $\pm1$. All four are realised, for instance on the model
\[
 (u,v,t)\sim(u+1/2,-v,-t),\qquad (u,v)\in\R^2/\Z^2,\quad |t|\le1
\]
by changing the signs of $u,v$ independently. Requiring the correct boundary orientation selects the required maps. A Klein piece thus imposes no further extension condition.

\Needspace{7\baselineskip}
\subsection{Manifolds with boundary or a hyperbolic piece}
Use the cover with property (2) of Lemma~\ref{lem:percover}. The next two observations let us work wholly in $H_1(Y;\Q)$, even for interfaces between two Seifert pieces. Write $L=H_1(Y;\Z)/\mathrm{torsion}$.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:wedge}
The oriented plane and full image lattice of each lifted boundary or cutting torus $T$ can be recovered in $L$ in polynomial time whenever the inclusion has rank two and its lattice index in the saturation is bounded by a fixed constant. Both conditions can be tested while imposing this bound.
\end{lemma}
\begin{proof}
Compute the skew form on $L^*$ given by
\[
                  (\alpha,\beta)\longmapsto
                     \langle\alpha\smile\beta,[T]\rangle .
\]
On an old boundary this uses simplicial inclusion. On a cutting torus use its signed dual one-cocycle relative to the old boundary, paired with the two absolute classes and the relative fundamental class of $Y$. Signed edge intersections follow from the two side states of normal discs as in Lemma~\ref{lem:nonfib}. One can sum signed contributions on the orbit located by one disc address even if a parallel component has the same vector. Fix the sign by a named incident side. This gives the exterior product of the two homology images of a positive basis, by the cup pairing on a torus. Its rank must be two. Its support gives the plane, and the gcd of its coefficients gives the index $m$ in the saturated rank-two lattice $S$ by the minors formula. Reject excessive index.

Extend a basis of $S$ to one of $L$. The image lattice contains $mS$. For each character of $S/mS$ into $\Z/m$, extend by zero on the other basis vectors. Test whether its restriction to $T$ vanishes by counting components over $T$ in the corresponding cyclic covering, allowing a disconnected covering. Vanishing gives exactly $m$ components. Orbit counting can use the coordinates of this torus alone. Taking the common kernel of all characters passing the test recovers the lattice modulo $mS$, by separation in finite abelian groups. For $m=1$ no test is needed. All indices can be capped by the maximum in the fixed target cover.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:gut-fibre}
For a cut product $W=F\times S^1$ in $Y$ with $\chi(F)<0$ and $\partial F\ne\varnothing$, the ambient image of its primitive fibre can be computed up to sign.
\end{lemma}
\begin{proof}
First find the primitive fibre in the small cut piece. Write $H=H^1(W;\Q)$. The scalar cup forms obtained by evaluation on all two-cycles span $f_W\wedge H^*\subset\bigwedge^2 H^*$ by the product formula. Thus the functionals wedging to zero against all these forms make up precisely $\Q f_W$, since the base has first Betti number at least two. Take a primitive generator in integral homology.

The fibre belongs to the span of the images of the first homologies of the guts components. If an incompressible frontier annulus is not boundary-parallel, it is vertical by the Seifert surface classification \cite{Ha,Jrec}. It cannot be horizontal since $\chi(F)<0$. Its core lies in the closure of the guts and carries the fibre. Otherwise the proof of Lemma~\ref{lem:guts} applies without change. Indeed every injective frontier annulus is then boundary-parallel, the product group is freely indecomposable (it has nontrivial centre) and not virtually abelian, and its boundary tori are incompressible. Hence one guts component even surjects on the group.

Solve for a rational expression of the primitive class in the images of a list of generators from all the guts components. Compute the same combination of their ambient images using the original cell itineraries of Section~\ref{sec:joint}. Since the small-cut homeomorphism is fixed on these components this yields the true image, regardless of which expression was found. No choice of an untested annulus as the fibre is involved.
\end{proof}

In applying Lemma~\ref{lem:gut-fibre} there is no choice of base orientation implicit in the sign of the primitive generator. Fix either sign at each lifted block and use it for every incidence of that block.

Now represent each actual downstairs torus by the lattice of one of its lifts from Lemma~\ref{lem:wedge}, using division after projection. Its other representatives are identified by the computed deck action on $L$. Supply integral unimodular maps from each corresponding oriented model torus to this lattice, respecting incidences. A cut torus has a single such map, with the two model boundary bases related by the model gluing. The orientation on the other incidence is of course opposite.

At a hyperbolic vertex use the marked downstairs small piece, the known lifted small covers and the restrictions to them from Section~\ref{sec:joint}. Invert the covering map on rational boundary homology and multiply by $n$ to obtain the integral lift of the marked boundary map. Compose with its ambient inclusion and compare to the supplied map. At a lifted Klein collar the two inclusion maps identify the same plane and lattice by the collar product. Thus the Klein transition can be checked directly, by comparing the two supplied maps in that common lattice using $B$.

At a negative-base vertex test the fibre images by Lemma~\ref{lem:gut-fibre} and the simultaneous extension test by summing the section vectors in ambient homology. This last check is exact. The discrepancy in \eqref{eq:sectioncost}, after fibres and orientations agree, is a multiple of the fibre even before mapping to ambient homology, by the local argument. Its image detects that multiple because the ambient torus map is injective. In particular there is no requirement that the vertex homology as a whole inject into ambient homology.

\Needspace{7\baselineskip}
\subsection{Reading the gluing data of a graph of products}\label{sec:prod-app}

We use signed versions of the fibre intersection numbers and rational vertex weights of graph manifold theory \cite{WaldGraph,NeuGraph}. We explain how to recover the required signs and the individual end residues from small partial cuts.

Suppose a closed oriented manifold has been split into products
$W_i=F_{g_i,b_i}\times S^1$ and possibly torus collars, where $F_{g,b}$ is the compact connected orientable surface of genus $g$ with $b$ boundary circles. Suppress each collar, using the homology identification through it. Assume the resulting graph is simple, $g_i\ge1$ and $b_i\ge3$. Choose an oriented primitive fibre $f_i$ once for each product and orient the base so that base followed by fibre gives the given orientation. At an end of an edge $e=ij$ let $s_{ie}$ be the oriented boundary of a single section chosen on all of $W_i$. Thus $(s_{ie},f_i)$ is positive for the outward orientation and $\sum_{e\ni i}s_{ie}=0$ in $H_1(W_i;\Z)$.

In the common edge lattice write
\begin{equation}\label{eq:glue}
 f_j=p_e s_{ie}+d_{ie} f_i,\qquad
 f_i=p_e s_{je}+d_{je} f_j .
\end{equation}
The two section coefficients agree since the transition has determinant $-1$. The fibres are transverse precisely when $p_e\ne0$, in which case
\[
 s_{je}=-d_{je}s_{ie}+\frac{1-d_{ie}d_{je}}{p_e}f_i,\qquad
 d_{ie}d_{je}\equiv 1\pmod{|p_e|}.
\]
For transverse edges put $r_{ie}=d_{ie}/p_e\bmod\Z$. At a vertex with all incident edges transverse put $c_i=-\sum_{e\ni i}d_{ie}/p_e$. Replacing the section adds $k_{ie} f_i$ to its boundary class, with $\sum_{e\ni i}k_{ie}=0$. This subtracts $p_e k_{ie}$ from $d_{ie}$ and leaves both $r_{ie}$ and $c_i$ unchanged.

For a partial cut keep the gluings in a specified set of edges and cut all others. At an edge through a collar, keep both physical gluings or cut both. A collar cut off in this way plays no role. The images of the chosen $f_i$ in the rational first homology of each partial cut are supplied by Lemmas~\ref{lem:gut-fibre} and~\ref{lem:nestedguts}. In particular their signs are fixed before comparing different partial cuts.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:pair}
Keep a single gluing $e=ij$ and let $Z$ be the resulting component containing $W_i$ and $W_j$. Its two fibre images, the inclusions of the external boundary tori into $Z$ on first homology, and their outward orientations determine whether the two slopes match. In the transverse case these data determine the signed $p_e$ and both $r_{ie},r_{je}$ in polynomial time.
\end{lemma}
\begin{proof}
If the slopes match, the images satisfy $f_i=\pm f_j$. Suppose that they are transverse. In rational first homology, each product has independent handle generators, one fibre generator and boundary section generators subject only to their zero sum. In the Mayer--Vietoris presentation for $Z$, eliminate the two internal sections by \eqref{eq:glue}. The remaining relations are
\begin{equation}\label{eq:sum}
 \sum_{\nu\ne e}s_{i\nu}
     =\frac{d_{ie}}{p_e}f_i-\frac1{p_e}f_j,\qquad
 \sum_{\nu\ne e}s_{j\nu}
     =\frac{d_{je}}{p_e}f_j-\frac1{p_e}f_i ,
\end{equation}
where each sum is over external ends at the indicated vertex. Eliminating one external section on each side shows that $f_i,f_j$ are independent. Thus a rank test decides transversality.

Modulo the two fibres, each individual external section is nonzero since there are at least two such sections on its side. The map on rational first homology of each external torus is therefore injective. Its image meets the span of the two fibres in exactly the fibre line on its own side. This also identifies the two groups of external tori.

On each external torus on side $i$, pull $f_i$ back by this injection. Its preimage is a primitive integral class since it is the actual product fibre. Complete it to a positive integral basis $(s,f_i)$ by the Euclidean algorithm. Each such $s$ differs from the product section by an integral multiple of $f_i$. Consequently the sum of the images of these $s$ has $f_j$ coefficient exactly $-1/p_e$ and $f_i$ coefficient congruent to $r_{ie}$ modulo $\Z$. Use the other side for $r_{je}$. These computations use polynomial-bit linear algebra and integral basis completions \cite{KB}.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:starapp}
Assume that every edge is transverse. Keep exactly the gluings incident to $i$. The resulting component containing $W_i$ determines $c_i$ in polynomial time from the signed $p_e$ and the chosen fibre images.
\end{lemma}
\begin{proof}
Simplicity makes this component a star with distinct neighbouring products. Even when two neighbours are adjacent elsewhere, that gluing is cut. Eliminate the two section variables on each retained edge as in Lemma~\ref{lem:pair}. At each neighbour $j$ at least one external section remains, so the section sum at $j$ eliminates one such variable. At the centre no external section remains. Its zero sum gives the sole relation on the fibre generators,
\[
                    c_i f_i+\sum_{e=ij}\frac{1}{p_e}f_j=0 .
\]
There are no other relations by Mayer--Vietoris along the edges of the star. Since each coefficient $1/p_e$ is nonzero, this relation does not kill $f_i$. The displayed equation therefore determines $c_i$ uniquely by rational linear algebra. Only one partial cut per vertex and one per edge are required.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Closed graph manifolds}

For a closed graph manifold a regular fibre can vanish in ambient rational homology. We recover its images in several partial cuts, using the \emph{same} choice of fibre at every occurrence of a block. Use the cover of Lemma~\ref{lem:percover}(3). Verify that each product has positive base genus and at least three boundary tori. Suppressing the lifted Klein collars gives a simple graph, which we also check. Keep the unsuppressed normal family $\mathcal T$ with its individual sheet and side addresses throughout.

At every product $W_i$ in the full cut choose one sign of its primitive fibre $f_i$ and express it as a rational combination of retained loops by Lemma~\ref{lem:gut-fibre}. For any partial cut, Lemma~\ref{lem:nestedguts} gives its actual image in the new component. The same calculation on the full cut with a deck transformation gives its sign on $f_i$ by comparison with the chosen generator of the translated product. These signs are well defined since $f_i$ is nonzero in the homology of the individual product. This computation requires no choice of a homeomorphism of the replaced interval bundles under the deck transformation.

Apply Lemma~\ref{lem:pair} to each edge. Reject any failure of transversality. At an edge through a collar, leaving both physical gluings uncut allows one to retract the collar onto either end without changing any external boundary orientation or inclusion. We know the component containing the two products from the incidence test, or from either retained fibre itinerary. After computing the signed $p_e$ and both residues, apply Lemma~\ref{lem:starapp} at each vertex to obtain the coefficients $c_i$. These calculations use polynomial-bit linear algebra in a bounded number of small partial cuts.

At $e=ij$ use an abstract rational plane with independent symbols $f_i,f_j$. Realise its integral lattice as
\[
        \Z f_i+\Z s_{ie},\qquad
        s_{ie}=(f_j-d_{ie} f_i)/p_e,\qquad
        d_{ie}/p_e\equiv r_{ie}\pmod{\Z}.
\]
Give it the orientation of $(s_{ie},f_i)$ at $i$. The lattice is independent of the representative and is the actual torus lattice by \eqref{eq:glue}. The same lattice serves the opposite end, across a collar if present. Under a deck transformation the images of the two fibres are already known, with signs. Since they are independent they determine the entire rational map, including for a transformation interchanging the two ends. For a collar this uses the identification of its two boundary lattices by inclusion into the collar. This identification is natural under every homeomorphism of the collar. The actual physical ends and their images under the group remain recorded separately.

Supply the images of the model boundary bases in the actual lattices, with a single map for a shared torus and all its deck translates. For a suppressed collar use its two physical ends in the common plane and impose the Klein transition. Compare the fibre vectors with the chosen $f_i$, reversing pairs as in Section~\ref{sec:extension}. Write the normalised proposed section at the $i$ end as
\[
                  (f_j-d'_{ie}f_i)/p_e .
\]
The coefficient $d'_{ie}$ is integral since the section and $f_i$ are a positive basis. To test \eqref{eq:sectioncost} let $d_{ie}$ temporarily denote the coefficients from one common product section at $i$. The boundaries of that section sum to zero. The sum of the proposed sections thus equals
\begin{equation}\label{eq:coefficient}
                 \left(\sum_{e\text{ at }i}
                                \frac{d_{ie}-d'_{ie}}{p_e}
                          \right)f_i
                  =\left(-c_i-\sum_{e\text{ at }i}d'_{ie}/p_e\right) f_i .
\end{equation}
The right side uses only the computed $c_i$ and the proposed sections. This verifies the simultaneous extension condition without needing the individual coefficients of a common product section.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:assembled}]
Pulling back the model along an actual homeomorphism supplies the prescribed cover, oriented types and boundary maps. The rank conditions in the first case and the simplicity and transversality conditions in the second hold by Lemma~\ref{lem:percover}. Conversely the torus lattices used in either case are actual ones. Deck consistency makes each candidate a single map downstairs. The vertex extension tests give a homeomorphism of every block inducing all its required boundary matrices at once. Boundary maps inducing the same homology map are isotopic on a torus. Collar extension therefore glues the homeomorphisms.

To check the size of the guessed maps, in the ambient case equip the fixed model cover with fixed integral bases and finitely many chosen peripheral vectors. Under an actual identification their coordinates in the input basis need a bound, since an arbitrary change of basis of $L$ could be large. At an edge between products with transverse fibres the two computed vectors already form a rational basis. The desired coordinates relative to them are fixed. At a hyperbolic end the marked maps are polynomial-bit by Section~\ref{sec:joint}, so this also bounds every adjacent map. At a Klein collar adjacent to a product the two incident product fibres are independent by minimality, giving the same bound. On an unglued boundary of a product the section is determined only up to integral shear. Choose any polynomial-bit completion of the known primitive fibre in the computed rank-two lattice by the Euclidean algorithm. At each vertex with free ends put the entire remaining integral discrepancy of \eqref{eq:sectioncost} on one free end. This has polynomial bit length since its image is a known nonzero vector times the discrepancy and all other data have polynomial bit length. For a positive instance integrality follows by comparison with the true sections. In the closed graph case every plane has the two independent fibre coordinates and all desired coefficients can be taken from the fixed decorated model and its fixed cover. All the stages use a fixed number of covering and cutting levels, polynomial-bit linear algebra, and the indicated polynomial certificate tests. This proves the theorem.
\end{proof}

\Needspace{9\baselineskip}
\section{Oriented hyperbolic blocks and reflection}\label{sec:pairedhyp}

We apply the marked-fibre certificate and the hyperbolic marking lemmas of Sections~\ref{sec:fibre}, \ref{sec:hyp} and~\ref{sec:joint}. We need the data of one and the same homeomorphism throughout. In particular, a choice of a symmetry at an individual cusp is not sufficient.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:orienthyp}
Recognition of a fixed oriented hyperbolic core, including the closed case, admits an oriented certificate. In the marked-cover test one can compute the sign of the marking and of the descended map.
\end{lemma}
\begin{proof}
Give the normal fibre its orientation from the chosen coorientation and the ambient orientation. It is read at an addressed triangle, propagating the two side states of the normal discs. The homeomorphism of the fibre in the marked certificate has a sign read from the cyclic order at one crossing of its labelled filling graph. The mapping-torus marking preserves the chosen forward direction, so this is also its ambient sign, with consistent product conventions. If the model has been given the opposite orientation to that convention, include this fixed sign. Any adjustment of the marking by an outer automorphism of the model covering group has its known sign, since the outer automorphism group is a fixed finite group of isometries. The isometric representative has the same sign as the marked map. In the closed case this follows from asphericity and degree, and in the cusped case from a peripheral determinant. Give each finite cover the pullback orientation. A map descending from the adjusted marking then has that same sign, by local degrees. For completeness a prescribed oriented homeomorphism supplies the cover and an identification upstairs. Its discrepancy from the certified marking is among the allowed fixed outer adjustments.
\end{proof}

Let $V$ be a compact connected oriented three-manifold and let $B\subset\partial V$ be a nonempty compact subsurface. Its components, called the mirror components, have negative Euler characteristic. The closure of the rest of the boundary consists of tori and annuli, the latter meeting $B$ along their two boundary circles. The annuli are disjoint, including their boundary circles. Let $W=D_B V$ be the double along $B$, with involution $\tau$. The first half is given the specified orientation and the second the opposite orientation.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:pairedhyp}
Suppose the fixed double $W$ has complete finite-volume hyperbolic interior. From an arbitrary triangulation of such a boundary pattern, with the subsurfaces given as subcomplexes and no hyperbolicity assumption on the input, oriented recognition of the fixed pair $(V,B)$ is in $\NP$. The certificate includes three kinds of data of a single homeomorphism from the model to the input.
\begin{enumerate}
\item the permutation of the mirror components,
\item the correspondence and integral homology maps of all torus faces,
\item the correspondence of annular faces, the signs on their oriented cores and the correspondence of their individual boundary circles.
\end{enumerate}
Every realisable set of these data is attainable.
\end{theorem}

\Needspace{7\baselineskip}
\subsection{Distinguishing the two halves}
Coorient each mirror from the first half into the second. If there is just one mirror, its dual class in the double is zero. Thus the action on ordinary homology of the double may fail to distinguish the two sides. We arrange a test on a finite cover. An elevation of a connected subspace means one component of its full inverse image.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:mirror}
Under the hypotheses of Theorem~\ref{thm:pairedhyp} there is a connected finite cover $W'\to W$ such that the cooriented elevations of the mirrors have nonzero dual classes in $H^1(W';\Q)$, no two of which are negative multiples of one another. The property holds in every connected finite refinement.
\end{lemma}
\begin{proof}

Fix a mirror component $S$ and choose a basepoint there. Put $H=\pi_1 V$ and $F=\pi_1 S$ in $\pi=\pi_1W$. These inclusions are injective. Indeed the folding map retracts the double onto the half. By the equivariant geometrisation theorem of Dinkelbach and Leeb \cite[Theorems H and 5.5]{DL}, the involution is isometric in a suitable hyperbolic structure with invariant cusp truncations. Here and below smooth the halves with product collars and smooth the double at the circles of the pattern. Equivalently, in the two-dimensional normal slice to such a circle use the reflection of a half disc across its perpendicular radius. The mirrors complete to totally geodesic finite-area surfaces, extending along the fixed cusp strips. In particular their groups inject, as seen by lifting their complete hyperbolic planes. The two half groups $H$ and $\tau_*H$ intersect in $F$. This follows from the normal form for the graph of groups with two vertices and one edge per mirror, taking $S$ as the tree edge \cite[Chapter~I]{AnnSerre}. Since $\tau$ fixes $S$ pointwise, the equalizer of the identity and $\tau_*$ on $H$ is precisely $F$.

We have $[H:F]=\infty$. In the universal cover the closure of a chamber corresponding to the first half is bounded by disjoint complete planes. The planes are locally finite by proper embeddedness of the mirrors. The chamber closure is convex, being an intersection of half-spaces. There are at least two boundary planes, since a single half-space modulo its plane stabiliser has infinite volume. Indeed, the area of each parallel surface grows by the factor $\cosh^2 r$ at distance $r$ from the plane, whereas each half has finite volume. The full stabiliser of each such plane preserves the adjacent first-half chamber, since covering translations preserve the labels of the two halves. It therefore lies in $H$ and is the finite-area surface group of the corresponding mirror. If $F$ had finite index in $H$, its intersection with the stabiliser of a second plane would have finite index in that stabiliser. Such a group cannot preserve the first plane. Two disjoint planes either have a unique common perpendicular, or share a unique point at infinity. In the first case the group would fix a point of the second plane, and in the second it would fix an ideal point of that plane. Both contradict the fact that a finite-index subgroup of a finite-area hyperbolic surface group is non-elementary \cite{AFW,FM}.

Choose three distinct left cosets $h_iF$ in $H$. For every $i\ne j$, $h_j^{-1}h_i$ and its reflected element are distinct. By residual finiteness of the hyperbolic lattice \cite{HempelRF,AFW}, take one finite quotient $\rho$ of $\pi$ distinguishing these finitely many pairs. In
\[
              h\longmapsto\bigl(\rho(h),\rho(\tau_*h)\bigr)
\]
the image of $F$ is diagonal, so the images of the three cosets remain distinct modulo the image of $F$. The connected cover of $V$ given by the kernel therefore has at least three elevations of $S$. Indeed, the orbits of $F$ on the covering fibre are exactly the cosets of its image in this finite quotient of $H$. Double it along all elevations of $B$. This is a connected finite cover of $W$ formed from two connected halves with at least three mirrors between them.

In this last cover a loop can cross a specified mirror once positively and another once negatively while avoiding the rest. Join the crossing points in each connected half. The relative classes of the mirrors are therefore nonzero and no two are negative multiples of each other, using a third mirror when needed. This property persists in every finite refinement. Indeed pushforward on relative homology sends each lifted class to a positive degree times the corresponding class in the preceding cover. If two elevations project to the same component, their two pushforwards are positive multiples of the same nonzero class. In all other cases they are positive multiples of two classes already distinguished. Apply Poincar\'e--Lefschetz duality to conclude.
\end{proof}

\Needspace{7\baselineskip}
\subsection{The simultaneous verification}
\begin{proof}[Proof of Theorem~\ref{thm:pairedhyp}]
Check the stated boundary pattern and orientability on the input. Double the input pair to obtain $(W_X,\tau_X)$ in polynomial size. On the model take a connected characteristic finite cover $Y_0\to W$ refining the cover of Lemma~\ref{lem:mirror}, the fixed fibred cover used for hyperbolic recognition and a cover making every cusp inject on rational first homology. For the last requirement use the peripheral injection construction in Section~\ref{sec:joint}, omitting the condition when $W$ is closed. Intersect the subgroups and then all subgroups of the resulting index. This gives a characteristic refinement because $\pi$ is finitely generated. Fibering and peripheral injectivity persist under finite covers.

Use the marked-fibre test on the corresponding guessed regular cover $Y\to W_X$. Require a simplicial lift of $\tau_X$ after the compatible subdivision. It need not square to the identity. It normalises the deck group and its square is a deck transformation, so the full group of lifts has twice the covering degree. Test its multiplication and its outer actions with the fixed labels of Lemma~\ref{lem:deck}. For a lift of the reflection use the same list $u_i$ as for a deck transformation. The argument works for orientation-reversing maps because the commutator subgroup is characteristic and the rows distinguish the entire outer automorphism group. Match the whole group to the model group of lifts, preserving the deck subgroup. Allow one overall adjustment of the marking by a model outer automorphism. Require positive sign by Lemma~\ref{lem:orienthyp}.

For soundness the checked marking, after adjustment, is induced by an isometry for hyperbolic structures making each lift group isometric. Indeed the covers are hyperbolic by the marked test, the finite actions are smooth in the lifted smoothings, and one applies \cite[Theorems H and 5.5]{DL} and Mostow--Prasad rigidity \cite{Mostow,Prasad}. To see the equivariance explicitly, let $h$ be the isometry inducing the adjusted marking and let $g_0,g$ be any matched elements of the two lift groups. Then $h g_0 h^{-1}$ and $g$ have the same outer action on the input cover. They are equal by uniqueness in rigidity. Thus the adjusted isometry intertwines the actual actions and descends to an equivariant homeomorphism of doubles. In particular $h$ carries the full inverse image of the fixed set downstairs onto its counterpart. In the cusped case choose compatible invariant truncations, extending across the product ends. This argument alone does not select a half.

Use the cohomological marking test of Lemma~\ref{lem:markboundary} on this same marking. It computes its actual action on rational first cohomology even for a closed cover, since the norm-ball and marked-fibre restriction arguments precede any use of cusps. Compute the duals in $H^1$ of all lifted mirrors by signed crossings with the indicated coorientations. They are explicit subcomplexes in a constant-degree cover. One may equivalently compute their relative fundamental classes and use Poincar\'e--Lefschetz duality. Require the pullback of the multiset for the input to equal the model multiset. The complement of the fixed set downstairs has exactly two connected components. A map interchanging them reverses the coorientation at every mirror, so the pulled-back multiset would instead be the negative of the model multiset. By Lemma~\ref{lem:mirror} the two multisets are disjoint. Thus the descended map sends the chosen first half to the first half.

To read the individual mirror permutation downstairs, apply the same comparison to the sums of the lifted duals for each downstairs component. These are pullbacks of its dual class. Pullback in degree one is injective over $\Q$ by transfer. Downstairs, if there are two or more mirrors, their dual classes are pairwise distinct by loops crossing two mirrors in opposite directions. If there is just one, no permutation is required.

The peripheral marking calculation for the same adjusted map gives the integral homology maps on the tori of the double. The two tori above an ordinary torus face lie on opposite halves, now distinguished. The double of an annular face is a single invariant cusp torus carrying the primitive class of its core, which determines the core sign. For an oriented annulus the two boundary orientations give opposite generators of its first homology. The core sign together with preservation of the induced face orientation therefore determines the permutation of the two ends, even when both lie on the same mirror. Check all requested data. Conversely, a homeomorphism of marked pairs doubles equivariantly. Pull back the chosen cover and adjust the certified marking to have the outer action of the lifted homeomorphism. Its cohomology action, its cusp correspondence and its peripheral maps are then the prescribed ones. The multiset and individual mirror tests recover the same sides and face correspondence, so the isometric representative supplies precisely the required data. The entire lift group and all model adjustments have constant size. All remaining computations are polynomial in the size of the triangulation.
\end{proof}

\Needspace{9\baselineskip}
\section{Cutting along annuli with labelled ends}\label{sec:cutIII}

In this section a \emph{patch} is one of the two copies of a component of a cutting surface on the boundary of the cut manifold. The closures of the remaining boundary regions will be called the \emph{old faces}. For an annulus we distinguish its two boundary circles, called its \emph{ends}. Both patches inherit these names. In particular we record which ends are identified under reconstruction, even when all four circles lie on a single boundary component of a cut piece. No basepoints or parametrisations of the circles are prescribed.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:annulusIII}
Let $S$ be a disjoint union of a bounded number of two-sided normal discs, annuli, spheres or tori in a triangulated compact oriented three-manifold $X$. Given its total normal coordinates, one can construct a polynomial-size triangulation of the cut, with the labelled patches just described. The running time is polynomial in the original number of tetrahedra and the bit length of the normal coordinates. The assertion gives the incidence of torus copies but makes no claim about the gluing matrices of the tori.
\end{lemma}

\begin{proof}
Let $w$ be the weight of $S$. The empty cut is immediate. For the other cases we use Lackenby's algorithm for a pair \cite[Theorem~9.3 and the description preceding it]{Lack}. Write $B$ for the parallelity bundle in the cut and $G$ for the closure of its complement. The algorithm constructs a handle structure on $G$ and gives the base type and the attaching data for each component of $B$. It records the squares along each vertical annulus in cyclic order, the intervening strips lying on the old boundary, and their incidence with the squares. For a product bundle it distinguishes the two horizontal sheets on the attachments. The time bound is polynomial in $t$ and $\log(2+w)$, where $t$ is the number of tetrahedra. We detail what is required to keep the extra labels.

\smallskip\noindent\emph{Sizes.}
The horizontal boundary of $B$ embeds in the copies of $S$. For an orientable base each horizontal copy has genus at most one. For a nonorientable base its orientation double has genus at most one, so the nonorientable genus is at most two. Charge each base boundary meeting an attaching square to one such square. Each remaining base boundary gives a free vertical annulus, with two ends that are entire boundary circles of the copies of $S$. A bundle component missing $G$ is an entire cut component and contains an entire horizontal patch. These observations give polynomial bounds on the number of components, the total number of base boundary circles and the number of distinguished intervals on them. Small models of all the bases with the indicated subdivisions can therefore be triangulated in polynomial size.

\smallskip\noindent\emph{Addresses.}
Use the weighted interval-orbit algorithm \cite[Theorem~16]{AHT}. Number the discs in each stack by consecutive integers. Across each face the normal arcs of a given type match in rank order, possibly reversed. Splitting where the incident disc type changes gives polynomially many affine interval pairings of slope $1$ or $-1$. The same construction on boundary arcs with the identifications at their endpoints gives the individual circles of $\partial S$. Use two side states on each disc and transport the states across the paired arcs by local incidence. The orbits of discs with states are the components of the two-sided copy of $S$. The projections of any two states of a single disc associate its two patches with the same component of $S$. Likewise the two states of any one boundary arc identify the copies of the same end. Euler characteristic is computed from the component coordinates by counting the normal cells. The number of side orbits over each component tests two-sidedness.

These tests still distinguish orbits with identical normal coordinates. Indeed a weight equal to one at a specified address and zero elsewhere marks a single orbit. After placing such indicators on known orbits, add the characteristic function of a subinterval. The sum of this coordinate over the unmarked orbits counts unmarked addresses in that subinterval. Binary search thus finds a representative of a new orbit in polynomial time. Use the compressed multiplicities to reject excessive component counts before listing representatives.

\smallskip\noindent\emph{Attaching the labels.}
The nonparallel cells have addresses at the ends of the individual stacks or between successive types. Their incidences determine the old faces and the adjacent horizontal labels. To follow the parallel parts, number the gaps between consecutive parallel discs in each elementary stack of the handle construction of \cite[Section~9.4]{Lack}. Where two consecutive ranks remain consecutive in the adjacent stack one obtains another interval pairing on gaps. A gap meeting an exceptional rank at a change of type is handled separately. There are polynomially many breakpoints, obtained from the same rank lists. Use the gaps themselves for bundle components, and gaps with a choice of endpoint for the horizontal sheets. Incidences with the explicitly retained squares are detected by indicator weights as above.

A free strip adjacent to an attaching square inherits the two end labels from the square. To account for a whole free annulus, use the gap lists on the old boundary alone. Their adjacency across intervals of the boundary edges joins the rectangles between successive normal arcs. A component with no incidence to a retained square is a whole free annulus. Any gap in it supplies a representative in the bundle list and its two endpoint states supply the two circle labels on the copies of $S$. In the product case these states also specify the corresponding horizontal sheets. Thus no search along a possibly long chain of boundary rectangles is needed. The construction includes bundles that constitute whole cut components.

\smallskip\noindent\emph{Replacement.}
Give the retained cells their induced orientations. Over each small orientable base take a product, with the two sheets as specified. Over a nonorientable base take the interval bundle whose total space is orientable. Attach the vertical squares in their recorded order respecting the endpoint states. To see that the replacement is correct relative to $G$, match base boundaries with the prescribed intervals. For an orientable base the order agrees with a single orientation because the total orientation and the two sheets specify the base orientation. For a nonorientable base local signs on different boundary circles can be prescribed independently. Cap the relevant circle and push its disc once around a one-sided loop missing all the other capped discs. Removing the disc reverses that boundary direction alone. Surface classification and interpolation in collars extend the required boundary maps. Lift to the interval bundles, taking the interval sign specified by the total orientation and the local base sign. This realises the given maps on the attachment squares, with the same horizontal and free strip labels. For a whole bundle start with an orientation chart at any one gap. Triangulating these bundles in product charts gives the required polynomial-size replacement.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:patchglueIII}
For oriented gluing across disjoint annular patches the data of the paired patches and the pairing of their ends suffice. A collection of oriented homeomorphisms of cut pieces respecting those data can be changed in collars to descend to an oriented homeomorphism.
\end{lemma}
\begin{proof}
Compose the two proposed patch maps with the model and input identifications around a paired annulus, returning to the initial patch. Both identifications reverse the induced boundary orientations. Thus the discrepancy preserves the orientation on the patch and each end separately. It is isotopic to the identity through maps preserving the two ends separately. Indeed boundary homeomorphisms of degree one can first be isotoped to the identity on each circle. The remaining relative mapping class is a power of a Dehn twist \cite[Proposition~2.4]{FM}, undone by allowing one circle to rotate through the corresponding number of turns. In coordinates $(x,t)\in(\R/\Z)\times[0,1]$ the isotopy to a twist of power $k$ is $(x,t)\mapsto(x+ukt,t)$ for $0\le u\le1$. Extend the boundary motions over thin adjacent collars on the old boundary and then extend the isotopy over a collar in the piece. This works simultaneously on disjoint patches, including two copies on the same piece. For a disc patch one first matches the boundary and then uses the Alexander trick. No end data are required.
\end{proof}

\Needspace{7\baselineskip}
\subsection{The pieces of a canonical system}
Assume $M$ is compact, connected, orientable and irreducible with incompressible boundary, with at least one boundary component of negative Euler characteristic and no spherical component. An essential annulus or torus is a properly embedded incompressible one which is not boundary-parallel. It is \emph{canonical} if every essential annulus or torus can be isotoped off it. Use the Waldhausen system of Neumann and Swarup \cite[Definition~2.1 and Lemma~2.2]{NSIII}, consisting of a maximal disjoint family of pairwise nonparallel canonical surfaces. In particular we keep the annuli that are removed in passing to their JSJ-system. In any triangulation with $t$ tetrahedra the union can be made normal with polynomial-bit coordinates by \cite[Propositions~2.4--2.5 and the remarks on p.~156]{MijIII}, see also \cite[Theorem~6.13]{LSurveyIII} for the weight bound $2^{81t^2}$. In particular its annular subfamily has this bound. Its number of components is fixed for a fixed target. In the cut write $\partial_0 V$ for the old boundary of a piece $V$ and $\partial_1 V$ for its cutting patches.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:piecesIII}
Every component $V$ after the full cut has one of the following descriptions.
\begin{enumerate}
\item Its whole boundary consists of tori. Marked annular patches on any one boundary torus are parallel essential strips. A solid torus is allowed.
\item It is an interval bundle over a surface of negative Euler characteristic, with horizontal boundary $\partial_0 V$ and vertical boundary $\partial_1 V$. The base can be nonorientable.
\item The union $F$ of the negative-Euler-characteristic components of $\partial_0 V$ is nonempty. All annular cutting patches have both ends on $F$. The double $D_F V$ along $F$ has complete finite-volume hyperbolic interior. Its boundary consists of the doubled annuli and the two copies of each whole torus face.
\end{enumerate}
\end{lemma}

\begin{proof}
The old and new faces are incompressible in the pieces, since the original boundary and cutting surfaces are incompressible and the cutting circles are essential on the original boundary. An interior sphere bounds a ball before cutting. The ball cannot contain a proper annulus with ends on the original boundary or a $\pi_1$-injective torus. Hence the pieces are irreducible. The old boundary has no disc face because all the cutting circles are essential. By \cite[Definition~3.1 and Propositions~3.2--3.3]{NSIII}, the non-simple and special simple pieces are Seifert pieces or interval bundles, including the elementary torus cases. Seifert pieces have toroidal boundary, and the annular patches inject, hence are essential on their boundary tori. Interval bundles with horizontal old boundary and negative base give the second case. The remaining interval bundles have toroidal boundary, since disc and sphere faces have been excluded. If the system is empty, use also the consequence of Proposition~3.2 for a manifold containing essential annuli or tori but no canonical one. A piece without any negative old face has toroidal boundary by additivity of Euler characteristic on each component.

The remaining piece has negative old faces and is simple in the sense of that definition. There is no old annulus, since that would give a special simple piece. Hence every annular patch joins two ends on $F$. Any incompressible torus is boundary-parallel. Every incompressible annulus with ends in the interior of $F$ is parallel into $F$ or parallel to one of the annular patches, with collars added at its ends. This is the relative simplicity assertion. For an annulus parallel into the whole boundary, a boundary strip joining its ends can cross at most one annular patch, since two consecutive patches in the strip would have an old annulus between them.

For clarity, consider the double directly. It is irreducible and the mirror $F$ injects on fundamental groups by gluing along incompressible surfaces. Boundary tori are incompressible since an irreducible orientable manifold with compressible torus boundary is a solid torus, impossible in the presence of the injected surface group. Minimize the number of intersection curves of any incompressible torus with the mirror. All intersection circles are essential on both surfaces by the innermost-disc argument. A torus missing the mirror is peripheral in one half, hence peripheral in the double. Otherwise the torus is cut into incompressible annuli. None can be parallel into the mirror. Indeed an innermost such parallelism removes two intersections. To see the innermost choice, the product between the annulus and the mirror strip is a solid torus, and any intervening annuli have longitudinal boundary in that strip. They are boundary-parallel there by the classification of annuli in a solid torus \cite[Proposition~2.13]{Jrec}, and one takes an innermost strip.

Thus each annulus is parallel to a marked annulus. On a negative surface a peripheral essential circle specifies a unique boundary circle. Consequently consecutive annuli correspond to the same marked annulus in opposite halves. In each half the parallelisms order the ends identically, measured out from that patch. Indeed the product between a given annulus and its boundary strip separates any annulus with one end closer to the patch from those further out, so its other end is closer as well. This remains true when the two ends are on the same negative surface, since they use distinct boundary circles. Thus the pairing of intersection circles is the same on the two sides. Connectedness gives just one annulus in each half. Their parallelisms join to exhibit a peripheral torus. Thus every embedded incompressible torus is peripheral.

It remains to exclude a Seifert double except in the interval bundle case. Here is an argument that accounts for disconnected $F$. Write $W=D_FV$, $H=\pi_1 V$, and $F=\coprod_i F_i$. The injected group of each $F_i$ is non-elementary and has no nontrivial cyclic normal subgroup. For example it acts on the hyperbolic plane as a surface group, and a normal cyclic subgroup would force the whole group to preserve its set of one or two fixed ideal points. If $W$ is Seifert fibred, its group contains a normal infinite cyclic subgroup $C$ generated by a regular fibre \cite{Scott,AFW}. Thus $C$ intersects every conjugate of every $\pi_1 F_i$ trivially.

Consider the Bass--Serre tree of the splitting of $W$ into the two halves \cite[Chapter~I]{AnnSerre}. It has two vertex orbits, one of each colour, and each edge joins different colours. A generator of $C$ cannot fix an edge. If it fixes a vertex, that vertex is unique, so normality makes it fixed by the entire group. A neighbour has stabiliser fixing their common edge. Consequently the corresponding $\pi_1 F_i$ equals the half group at that neighbour. By symmetry it also equals the half group at the fixed vertex, contrary to the trivial intersection with $C$. Hence the generator translates along a line, which is invariant under the group by normality. The line meets both vertex orbits, so it is the entire tree. Computing the valence at a lift of the first half gives
\[
                     \sum_i [H:\pi_1 F_i]=2 .
\]
Apply Hempel's finite index theorem \cite[Theorem~10.5]{AnnHempel} in the subsurface form of \cite[Theorem~2.1.1]{CM}. In the single index-two case $V$ is a twisted interval bundle with the stated horizontal boundary. In the other case $V=F_1\times I$ with $F_1$ one horizontal side, and $F_2$ also carries the whole group. The closure of $\partial V\setminus F_1$ is connected and consists of $F_2$ and the annular patches, so no such patch joins two ends on $F_1$. Nor can a patch join two ends on $F_2$. Such an annulus would give a loop crossing its core once in this complementary surface, whereas all loops of $F_2$ have intersection zero. This contradicts surjectivity because the complementary surface is the opposite side with collars and is homotopy equivalent to $V$. Thus all patches run between the two sides, and adjusting collars gives precisely the asserted product pattern. The same argument when $F_1$ is closed simply identifies the other side with $F_2$.

For a non-Seifert double, the torus decomposition and geometrisation theorems \cite[Theorem~1.14 of the preprint]{AFW} now give a finite-volume hyperbolic interior. Indeed a minimal family of splitting tori is empty by the preceding embedded-torus argument. This completes the proof.
\end{proof}

The canonical family guarantees existence in a positive instance. Soundness only requires checking the actual cut types and obtaining compatible maps on the paired boundaries. No recognition algorithm for canonicity is assumed.

\Needspace{9\baselineskip}
\section{Interval bundles and marked torus boundaries}\label{sec:stripIII}

The markings here are actual subsurfaces in small triangulations. A boundary component may have a name, and a specified annulus has names for its two ends. There are no preferred points on its boundary circles. Orient the manifold throughout the verification.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:intIII}
Fix an orientable interval bundle over a compact connected surface of negative Euler characteristic. Mark its entire vertical boundary by annuli and its horizontal boundary by surfaces. Oriented recognition with prescribed face and end correspondences lies in $\NP$. One may also specify the signs on the annular cores.
\end{lemma}
\begin{proof}
For comparison, Haraway and Hoffman \cite{AnnHH} treat recognition of the underlying orientable interval bundles. We need the specified boundary partition even for a base with nonempty boundary, where the homeomorphism type of the handlebody alone does not certify the partition.

For an orientable base, require the two horizontal components with their prescribed surface types, each vertical annulus running from one to the other. Use the product test with this precise horizontal and vertical boundary partition \cite[Theorem~3.1]{Bar}. For nonempty vertical boundary this invokes \cite[Theorem~12.1]{Lack}. When the base is closed use the closed-base correction explained immediately after Theorem~3.1 of \cite{Bar}. We give the details, including a possible separating annulus, since the product disc argument requires nonempty sutures.

For a closed orientable base $F$ of genus at least one, Corollary~6.7 of \cite{JT} gives a two-sided essential vertex normal annulus in $F\times I$ with one end on each horizontal surface. Its coordinates have polynomial bit length. Indeed the matching matrix has bounded entries and size linear in the triangulation, so minors bound the primitive integral vector of a vertex ray, and the two-sided vertex representative uses at most twice this vector. An essential spanning annulus in this product is vertical up to isotopy by Waldhausen's verticality lemma \cite[Lemma~3.4]{AnnWald}. Guess one such normal annulus, check that it has one end on each indicated component and cut using Lemma~\ref{lem:annulusIII}. Apply the nonempty-suture product test on every component, with the two copies of the annulus as the vertical boundary and the old sides as the two horizontal parts. Check explicitly that the horizontal parts on each component are connected and that each vertical annulus runs from side zero to side one. Each component has nonempty vertical boundary. In the separating case there are two products.

Conversely replace the identification of the two vertical copies by a product identification with the same ends and the same sign on the core. Lemma~\ref{lem:patchglueIII} gives the requisite collar correction. The result is a product, with base the original side zero. This needs no verification of essentiality of the guessed annulus. The same closed-surface correction is available for the product tests used in Section~\ref{sec:fibre}, since the marked annular cut of Section~\ref{sec:cutIII} is independent of those tests.

In a product the horizontal permutation specifies the interval sign, so use that same sign on the base to preserve total orientation. Either sign of base homeomorphism can realise any permutation of boundary components by surface classification. This gives exactly the required maps if the end names agree. The orientation of each annular face and its end map determine its core sign.

For a nonorientable base $N$ the horizontal boundary is its connected orientation double $F$. Check that the horizontal surface is connected of the required type and that the other faces are precisely the required vertical annuli with their incidences. Supply a connected double cover of the three-manifold $V$. Require that the horizontal surface lift to two copies and each vertical annulus to two annuli. Certify the marked product $F\times I$ upstairs. Its covering involution interchanges the two horizontal ends. Thus $F\to V$ induces an injection with image of index two on fundamental groups, since either lift is a homotopy equivalence with the cover. The product is aspherical, so $V$ is aspherical. Every embedded interior sphere is therefore null-homotopic and bounds a ball by the three-dimensional Poincar\'e theorem \cite{AFW,Ha}. Hempel's finite index theorem in the subsurface version \cite[Theorem~2.1.1]{CM} now identifies the pair with a twisted interval bundle and its entire horizontal boundary. The remaining annuli are its vertical boundary. The base is nonorientable, with Euler characteristic $\chi(F)/2$ and one boundary per vertical annulus. Conversely the stated product cover exists for such a bundle.

Here any boundary permutation of the base is realisable and the ends of each annulus may be swapped independently. Cap the chosen boundary by a disc and push it once round a one-sided loop missing the other discs. On the orientation cover this interchanges the two lifts of that boundary. A base homeomorphism acts on the orientation cover by its natural orientation-preserving lift. Taking the product with the identity on $I$ descends to an orientation-preserving map of the bundle. As before the core sign is forced by the end assignment.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:stripIII}
On an oriented boundary torus consider disjoint marked annuli with essential cores and distinguished ends. Compatibility of an integral boundary homology map with an assignment of the annuli and ends can be tested in polynomial time. In the ambient homology test of Section~\ref{sec:descent} such a requirement at a free product end preserves the polynomial bit bound on the maps.
\end{lemma}
\begin{proof}
Orient a primitive common slope $u$. It gives a transverse direction by the torus orientation. Read the cyclic order of the annuli and which end of each is first in that direction. These are computed by homology and by following complementary annuli. A proposed determinant-one map must send $u$ to the corresponding primitive slope up to sign. Compare orders and transverse directions with that sign, as well as separately named core signs. These tests suffice. Straighten both annular systems on flat tori, use an affine map realising the matrix and then an isotopy of the transverse circle to match the intervals. Two torus homeomorphisms with the same integral homology map are isotopic \cite[Section~2.2.4]{FM}, so the required change extends in a collar. The same proof with the transverse sign adjusted applies in negative determinant conventions.

For a given fibre image choose an oriented integral section complement. All possible sections at this end differ by $k$ fibres. The image of a model strip slope $a s+b f$ in such a basis has coordinates $(a,b+ak)$. If $a\ne0$, a specified signed target slope fixes $k$ by integer division. If $a=0$, there is no constraint on $k$ once the fibre and order tests pass. In the ambient method, a specified slope on an old boundary torus can be transported to its lift by inverting the simplicial covering map on rational homology and multiplying by $n$. Thus it is expressed in the same lattice as the fibre and section. Use the one remaining sum condition of Section~\ref{sec:extension} on the unconstrained ends. If none remain, test the equality itself.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:singletorusIII}
For a fixed oriented Seifert piece with nonempty boundary, oriented recognition with names of all boundary tori and annular markings as above is in $\NP$.
\end{proposition}
\begin{proof}
Certify the underlying type by Jackson's recognition test followed by her naming test \cite[Theorems~1.1 and~1.2]{Jrec}, retaining its oriented data as explained in Section~\ref{sec:retain}. For a negative base orbifold use a fixed regular cover by a product with at least two boundary tori and scalar peripheral maps. Use the capping construction of Lemma~\ref{lem:percover}, adjoining one hyperbolic piece at each boundary torus and then restricting the regular cover to a component over the Seifert piece. Each boundary torus of the product injects on rational first homology. In a product with only one boundary torus the boundary curve of the base would vanish in homology, so there must be at least two.

Check this cover and name its product type. There is no cutting at this step. The fibre in product homology is the primitive generator supplied by the cup test of Lemma~\ref{lem:gut-fibre}. On each boundary torus solve for its preimage under inclusion. It is the primitive fibre since the inclusion injects and the product fibration agrees in slope with the lifted Seifert fibration \cite[Theorem~2.11]{Jrec}. The divided projection sends this vector to the primitive downstairs fibre up to sign. In divided coordinates choose the boundary maps and use Section~\ref{sec:extension} and Lemma~\ref{lem:stripIII}. This permits arbitrary labelled boundary permutations compatible with the marked oriented block.

The exceptional manifolds with boundary require only the following tests.
\begin{itemize}
\item In a solid torus the primitive kernel of the boundary inclusion is the meridian. A unimodular boundary map extends precisely if it preserves the meridian line, by extension across a meridian disc and then a ball. In a meridian basis try both diagonal signs compatible with orientation. The remaining integral shear is free or determined by a strip slope.
\item In $T^2\times I$ identify the two boundary lattices through first homology. Require the same linear map on both, with determinant dictated by the permutation of ends and the total orientation. Any such map is realisable by a product map. Two independent prescribed slope images determine it rationally. For dependent slopes check consistency and complete one primitive vector by the Euclidean algorithm. If no slope is prescribed, any unimodular map of the required determinant suffices.
\item For the orientable twisted interval bundle over a Klein bottle, recover the two boundary eigenlines by the product double. Use the kernel of the map to $\Z/2$ obtained from the free integral first homology by reduction. In the presentation of Section~\ref{sec:extension} this sends $x$ to one and $y$ to zero. The boundary has two degree-one lifts. Their inclusions into the product double give the transition $B$, expressed in the actual downstairs lattice. Check the prescribed boundary data using the four possible signs on the two primitive eigenvectors, with the required orientation.
\end{itemize}
All matrices in these tests have polynomial-bit choices by the integral basis calculations and Lemma~\ref{lem:stripIII}. An orientable Seifert manifold with nonempty incompressible torus boundary and zero base orbifold Euler characteristic gives exactly one of the last two elementary cases. A compressible torus boundary in the irreducible setting gives a solid torus.
\end{proof}

\Needspace{9\baselineskip}
\section{Torus identifications after the annular cut}\label{sec:ambientIII}

Here we combine the preceding boundary tests with the marked torus arguments of Sections~\ref{sec:joint} and~\ref{sec:descent}. We use the annuli first. The resulting manifolds need not have incompressible boundary when all boundary markings are forgotten. The shortness of the next family of surfaces therefore deserves a separate argument.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:afterannIII}
Fix the manifold of Lemma~\ref{lem:piecesIII}. In any triangulation there is a choice of the canonical system in normal form with polynomial coordinate bit length such that the following also holds. On replacing the cut along the annuli alone by the small models of Lemma~\ref{lem:annulusIII}, the remaining tori, or any subfamily, admit simultaneous normal representatives with polynomial coordinate bit length there.
\end{lemma}
\begin{proof}
Start in the uncut manifold with the simultaneous normal bound for the canonical annuli and tori \cite[Theorem~6.13]{LSurveyIII}. It suffices that the total number of normal discs is $2^{\operatorname{poly}(t)}$ for $t$ input tetrahedra. For this existence argument only, expand the cut along the annuli. The expanded cellulation, with the tori drawn in it, has complexity $N\le 2^{\operatorname{poly}(t)}$. Normal discs can be made polygonal at this cost by using the usual stacked models in the tetrahedra. The parallelity regions between successive sheets of the annuli have prism cellulations with at most polynomially many cells in $N$. Subdividing at the traces of the remaining tori still has complexity polynomial in $N$. We may increase $N$ by an absolute power to include these operations.

We explain why replacement of parallelity bundles admits, for the purpose of the existence bound, a piecewise linear identification of complexity at most $(N+2)^{\operatorname{poly}(t)}$. The verifier uses only the resulting bound on the second normal vector. The large subdivision appears solely in the existence proof. We measure complexity by the number of simplices in source and target subdivisions on which the map is simplicial. Use product cells and their fibre coordinates in the strips of attachment, as in the marked cut construction. A connected orientable base has genus zero since one horizontal copy lies in an annulus. For a nonorientable base its orientation double lies in an annulus, hence its nonorientable genus is one. The number of boundary components and distinguished strips is polynomial in $t$ by the marked cut construction. Endpoints on the base boundary common to the old and new descriptions can be matched by linear interpolation along each intervening interval. In comparing the expanded base to its small replacement one thus needs a homeomorphism matching the prescribed boundary identifications, respecting their local orientation signs.

We give details of the extension bound. The total complexity of the two triangulated bases and of the prescribed boundary maps is polynomial in $N$. Every base has boundary since its horizontal surface lies in a union of annuli. On each of the two surfaces with $b$ boundary circles, take one root boundary and join it to each other boundary by disjoint arcs with matching distinct root endpoints. Cut successively, always joining distinct boundary circles of the current surface. Each arc can use a simple dual path between prescribed boundary intervals and has linear complexity in the current triangulation. Each triangle is traversed at most once and cut into a bounded number of triangles. This multiplies the size by at most an absolute constant per step. Endpoints may be chosen in the interiors of boundary edges after subdivision. The sizes after the $b-1$ cuts are bounded by $(N+2)^{O(b+1)}$. For genus zero this leaves discs with the same marked order up to global reversal. A piecewise linear extension with polynomial complexity in the disc sizes follows by drawing the two discs with the same strictly convex boundary and overlaying the drawings. First take matching subdivisions of the boundaries so that their prescribed map is simplicial. Use the same parametrisation on both copies of each cut arc. Make the discs simplicial and remove all interior edges joining boundary vertices by subdividing such edges. Apart from the single triangle, the resulting graphs are 3-connected. Indeed, coning the boundary from outside gives a triangulated sphere, so deletion of at most two vertices leaves every surviving disc component meeting the surviving boundary. If two nonadjacent boundary vertices are removed, the link of one joins the two remaining boundary paths, since no chord joins the removed vertices. Otherwise the remaining boundary is connected. Tutte's convex drawing theorem \cite{Tutte} therefore applies. The overlay is quadratic in the edge counts, and matching the duplicate arcs permits regluing.

For nonorientable genus one, first match the named boundary circles without prescribing their signs. The last cut leaves a M\"obius band in each surface. The order of the excursion to each other circle is specified by the order at the root. Within an excursion, follow the direction at that circle induced by traversing the cut boundary. Match the duplicated arcs by identical parametrisations. For a polynomial-size identification of two triangulated M\"obius bands take a simple one-sided polygonal core, thicken it in strips and match the strips in order. Such a core is obtained from a shortest orientation-reversing closed walk in the dual graph, which cannot repeat a vertex except at closure. The region left outside its neighbourhood is an annulus, handled by the disc construction. A reflection of the model band allows either boundary direction, so the boundary map needed for the annulus can be taken to have compatible signs on its two circles. To change just one local sign after regluing, slide a boundary disc around a one-sided loop. More explicitly, join the selected circle to a one-sided loop by an arc missing the other circles. A neighbourhood of the circle, arc and loop is a once-punctured M\"obius band. Its strips, vertex discs and collar identify it with a subdivided fixed model of polynomial complexity by following the loop and arc, with the selected boundary corresponding to the puncture. On that fixed model move a small disc once round the core by an ambient isotopy fixed on the outer boundary, returning the disc to itself with reversed local orientation. Restrict the final map to the punctured model. Each such correction has polynomial piece count in the target size, since its supporting graph can be chosen anew in the original target triangulation. Composing at most $b$ corrections costs at most $(N+2)^{O(b+1)}$. Indeed, two simplicial maps with $m$ and $n$ triangles admit a common intermediate refinement with $O(mn)$ triangles by straight overlays within the triangles of the intervening fixed triangulation. Boundary maps with the now prescribed signs are adjusted exactly in collars. For each circle lift the discrepancy to an increasing map of the line commuting with unit translation, normalised to move the origin by at most one. On one fundamental strip use triangles joining the two ordered subdivisions on its boundary lines to interpolate between this lift and the identity. The number of triangles is polynomial in the number of breakpoints. This proves the size assertion for the bases.

Lift these identifications to the oriented interval bundles. The interval signs on the attaching strips are fixed by the total orientation and local base signs. Take product coordinates on every attaching square in both models. Lift the base maps by the identity or reflection in these interval coordinates. This gives the prescribed strip maps after a common subdivision and preserves the two horizontal labels where they are distinct. This identification extends the one on the retained cells. All subdivisions used in lifting have polynomial cost in the base subdivisions. The number $b$ is polynomial in $t$. Intersecting the subdivisions with the polygonal tori and the new triangulation costs a fixed power of their total size by linear overlays in dimension three. A small perturbation to general position has the same bound, since each linear triangle meets each transverse straight edge at most once in a common chart. Thus the weight of the torus system in the small triangulation is bounded by
\[
      (N+2)^{\operatorname{poly}(t)} \le 2^{\operatorname{poly}(t)} .
\]
The same estimate covers a bounded preliminary subdivision for taking a simplicial double.

The cut components are irreducible, because a ball bounded by an interior sphere before cutting cannot contain any of the proper annuli. The tori are still incompressible since a compressing disc would also compress in the original manifold. Apply the closed-surface part of the normalisation argument in \cite[Section~5]{LSurveyIII}. In this application it is important that the tori are in the interior. No boundary compression occurs, so we need no hypothesis on compressibility of the new boundary. To recall the argument, minimise weight and then the number of curves in the faces by isotopies of the whole family. A compression of the intersection with a tetrahedron gives a disc exchange since the tori are incompressible and the ambient component is irreducible. The exchange ball contains no other torus, by injectivity of its fundamental group. The same argument removes innermost circles in faces. An outermost return to an edge in a face reduces weight, as does an edge compression of a tetrahedral disc meeting the same edge twice. All these moves are interior. This gives normal discs without increasing weight. Counting disc corners bounds the number of discs by a linear multiple of the weight times the number of tetrahedra in the small triangulation. The coordinates consequently have polynomial bit length.
\end{proof}

\Needspace{7\baselineskip}
\subsection{The residual pieces and their doubles}

Write $U$ for a connected component after cutting the target along the canonical annuli alone. If there is no annulus, take the original manifold. Every $U$ has boundary. Its remaining interior tori are disjoint from all the labelled annular patches. Let $F_U$ be the union of the negative-Euler-characteristic old faces of $U$, with their labels. We describe a convenient subfamily of the remaining tori on the fixed target.

An interval bundle of the second type of Lemma~\ref{lem:piecesIII} has no torus cutting face. Thus it already comprises the entire component $U$. In the other cases every vertex meeting $F_U$ is of the third type in that lemma. Each vertex not meeting $F_U$ has only torus boundary. A torus of the remaining family is still incompressible and two distinct such tori cannot become parallel, since a parallelism would remain one in the original manifold. If one is now boundary-parallel in $U$, omit it and carry the actual strips of the exposed boundary through its $T^2\times I$ collar onto the adjoining block. Any interior torus of the family in such a collar would have to be parallel to the first one. No such second torus occurs. Carrying the strips through a collar does not impose a fibre-slope condition on their images. In particular an ordinary whole torus face of a block meeting $F_U$ may now carry annular strips. This is separate from the annular cusps on its higher-genus boundary. The ordinary torus remains entirely outside the mirror.

All unexposed torus faces of toroidal pieces are incompressible. A solid torus cannot be incident to an interior incompressible torus as a cut piece. If a toroidal piece has a compressible outside torus it must itself be a solid torus by irreducibility. A product torus collar with both ends internal would give parallel tori or a closed component. For the remaining toroidal pieces use their hyperbolic or Seifert descriptions. Indeed an incompressible torus internal to one such piece, if not boundary-parallel, would contradict the local simplicity conclusion in the nonfibred case of the Waldhausen decomposition \cite[Propositions~3.2--3.3]{NSIII}. The Seifert case requires no atoroidality. Apart from the single elementary pieces already mentioned, the Seifert possibilities are negative base orbifold Euler characteristic and the Klein piece. Omit a torus if the adjacent Seifert structures can be made to agree along it, choosing either possible slope on a Klein piece. Such a union is still Seifert fibred, with base orbifold Euler characteristic equal to the sum, and any exposed marked strips remain on its boundary. The same observation applies to identifying two ends of one Seifert piece. Cases involving only two Klein pieces with no other ends would be closed. Thus we can assume that all surviving Seifert adjacencies are transverse. All omissions here concern only the choice of the fixed model. Lemma~\ref{lem:afterannIII} works for the retained subfamily, so the verifier need not test a boundary parallelism or find any omitted torus.

Suppose the retained family is nonempty. Form
\[
       P(U)=
       \begin{cases}
          D_{F_U}U &\text{if }F_U\ne\varnothing,\\
          U &\text{otherwise}.
       \end{cases}
\]
If $F_U$ is nonempty, use the tori of the retained family in each half. On cutting $P(U)$, a vertex $V$ meeting $F_U$ gives a single hyperbolic piece $D_{F_U\cap V}V$. An ordinary vertex gives two separate copies. A whole torus face of a doubled vertex likewise has two copies, whereas each annular cusp gives one boundary torus invariant under reflection. In particular each internal torus occurs twice and none is a torus obtained by doubling an annular patch. If $F_U$ is empty, there is just the ordinary decomposition of $U$, and $U$ has nonempty torus boundary.

In either case all the blocks now have incompressible torus boundary and are irreducible. Gluing along the internal tori gives an irreducible manifold with incompressible boundary by the gluing theorem \cite{Ha}. The tori are the JSJ family by the minimal decomposition criterion \cite[Proposition~1.9 of the preprint]{AFW}, since there are no collars and all possible Seifert amalgamations have been removed. In the doubled case at least one piece is hyperbolic. Hence property (2) of Lemma~\ref{lem:percover} applies in both cases. This is the reason for doubling only along the negative old faces. Even if the original manifold has a closed graph manifold as its full double, the ambient homology calculation here requires only the case with a hyperbolic piece or nonempty torus boundary.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:ambientIII}
In the recognition test for the original fixed target, the components $U$ with a nonempty retained torus family admit polynomial certificates for the oriented identifications of their marked pieces, including all the prescribed annular incidences. If the family is empty, a vertex meeting $F_U$ is handled by Lemma~\ref{lem:intIII} or Theorem~\ref{thm:pairedhyp}, with the additional ordinary torus markings tested by Lemma~\ref{lem:stripIII}.
\end{proposition}
\begin{proof}
Write $U_X$ for the corresponding small component obtained in the annular cut of the input. Guess the polynomial-bit normal vectors for the retained family in $U_X$, check that the family consists of the required number of disjoint two-sided tori by the orbit tests of Lemma~\ref{lem:annulusIII}, and compute the marked cut. Orientations and all exposed faces are retained. The annular patches are part of the old boundary for this second cut. Guess the component and incidence bijection to the fixed model. For $F_U\ne\varnothing$ take the prescribed negative faces in the input and construct the partial double $P(U_X)$ with the two copies of the guessed tori. This construction has polynomial size in the triangulations and binary vectors. If a subdivision is required to take the double simplicially, make it before the choice of normal tori in Lemma~\ref{lem:afterannIII}. Normal discs of the tori have no arcs on the old boundary, so the union in the double is normal with the copied coordinates.

For clarity, the small model of a doubled cut piece can be taken to be the double of its small half. The parallelity bundles for a cut along closed interior tori have no part of their vertical boundary on the old boundary. In the handle construction a gap between consecutive parallel sheets incident to an old boundary face would require normal arcs on that face. One can also retain a thin collar of the old boundary in the nonparallel part, with the original boundary subdivision. The dual handles created at mirror faces, edges and vertices contain no sheets and therefore belong to the retained part. The two copies of the replacement glue along the unchanged mirror. The comparison to the actual doubled piece agrees on the retained cells and on that mirror. In applying the hyperbolic marking calculation of Section~\ref{sec:joint}, the annular cusps completed to tori are ordinary old boundary components of the doubled piece. The frontier annuli in Lemma~\ref{lem:guts} arise only from the interior torus cut. Thus the full-group component is sought in the doubled hyperbolic block. The nonparallel cells include the retained mirror and its collar. Itineraries in the double are obtained from the two halves by concatenation across the explicit mirror faces.

Use the fixed regular cover of $P(U)$ from Lemma~\ref{lem:percover}, and the tests of Section~\ref{sec:descent} on $P(U_X)$. For each lifted internal or old torus compute its oriented plane and its full integral image lattice by Lemma~\ref{lem:wedge}. Use the characteristic restrictions and deck translations as in that section. Supply the model boundary bases on these lattices. Check gluing across each internal edge. At an exposed torus with marked strips use the actual simplicial torus in $U_X$, transporting its basis to the lift by the inverse rational covering map multiplied by the common characteristic degree parameter $n$. Test all strips, their cyclic order, ends and signs by Lemma~\ref{lem:stripIII}. Apply this test on the ordinary torus boundary only. The doubled annular cusps are tested on the half as follows.

Make the following additional requirements on the boundary maps. At a vertex meeting the mirror, demand the oriented certificate of Theorem~\ref{thm:pairedhyp} on the small half with the specified faces. Use its one doubled identification for all torus maps of that vertex. For each whole torus face, take its specified map on the first copy and the reflected map on the other. For an annular cusp its core and end data are checked directly on the half. The map of the doubled cusp is also available from the peripheral calculation in that theorem. Compare all these doubled torus maps to the supplied vectors using the small lifted hyperbolic pieces as in Section~\ref{sec:joint}. Indeed, the restrictions of the ambient covering and of the ambient cohomology classes to those pieces are determined on the retained full-group component, regardless of which markings are chosen on the small hyperbolic pieces. Thus the vectors being compared are the actual images in the same ambient lattice. This checks the boundary action of a homeomorphism preserving the indicated half.

At vertices not meeting the mirror, use the hyperbolic marking, Seifert extension and Klein tests of Section~\ref{sec:descent}. In the doubled case use the prescribed ordinary incidence assignment on the first copy and its reflected assignment on the second. The checks on each copy give an actual simultaneous extension on that copy. There is no need to identify their interior maps with one another. For soundness use just the first copies, together with the selected halves of the invariant hyperbolic pieces. In particular no lift of the reflection to the global peripheral cover is required. The only equivariant markings needed are within the doubled hyperbolic vertices, where Theorem~\ref{thm:pairedhyp} provides them.

The first-copy torus maps agree up to isotopy under the actual identifications, so extend the isotopies over disjoint interior collars. The exposed torus strip assignments are achieved by the boundary collar adjustments of Lemma~\ref{lem:stripIII}. The labels of the mirror components and annular ends have already been checked, so these changes give the required marked homeomorphism of $U$. Conversely, in a positive instance transport the entire model decomposition across a homeomorphism and use Lemma~\ref{lem:afterannIII}. A marked identification then doubles on the indicated faces and supplies the certificates. The bit estimates of Section~\ref{sec:descent} apply to all internal maps and to the ordinary hyperbolic markings. At an exposed Seifert boundary use the shear bound of Lemma~\ref{lem:stripIII}. If a shear is forced by a slope, use it before solving the single sum condition on each block. The unconstrained shears can then absorb the remaining discrepancy on a single end, exactly as in Section~\ref{sec:descent}. The number of cuts, blocks and covers is bounded in terms of the model. All additional tests are polynomial.

For an empty retained system at a vertex with negative old faces, the two alternatives follow directly from the cited local tests. If a whole torus face acquired strips by omission of a collar, its single marked homology map is checked against those strips as before. This proves the assertion.
\end{proof}

\Needspace{9\baselineskip}
\section{Assembly with named boundary components}\label{sec:leafIII}

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:leafIII}
Fix a compact connected oriented irreducible three-manifold $M$ with empty or incompressible nonspherical boundary. Recognition with its orientation and prescribed names on its boundary components belongs to $\NP$.
\end{theorem}
\begin{proof}
Retain the single prescribed orientation in every test. If $M$ is closed and geometric use Proposition~\ref{prop:orientgeom}. For closed nongeometric $M$ use Theorem~\ref{thm:assembled} with the orientation fixed from the start. For nonempty toroidal boundary and a nontrivial decomposition, prescribe the bijection on all uncut tori in that theorem. For a single hyperbolic piece use Lemmas~\ref{lem:markboundary} and~\ref{lem:orienthyp}, and for a single Seifert piece use Proposition~\ref{prop:singletorusIII}. The bundle and semi-bundle exceptions of Sol geometry are closed.

Suppose now that a boundary component has negative Euler characteristic. Fix the system of Section~\ref{sec:cutIII} on the model. Record its annuli, the two copies of each, and the bijection of the two pairs of ends for regluing each annulus. Name each connected old boundary face in the annular cut, recording the original boundary label to which it belongs. The original torus components are included. In each component $U$ fix the subfamily of tori of Section~\ref{sec:ambientIII}. Either cutting family may be empty.

Guess the annular system on the input by total normal coordinates. Verify the matching and quadrilateral equations, and check the component counts, Euler characteristics, two-sidedness and boundary circles by the interval orbits of Lemma~\ref{lem:annulusIII}. Require the stipulated number of annuli. Construct the small cut with its patch and end labels. A connected old face disjoint from all ends is identified at an old boundary vertex. For a face incident to an end, any one incident boundary arc of the original cut, with its side specified, identifies its original boundary component. This works even when the face occupies only parallel bands, since the annular cut records the association of each end with a specific boundary arc orbit. Assign the individual face names by a guessed bijection, checking the original names and all patch incidences. Check the assignment of cut components to the model.

On each component with a nonempty retained torus family require the identification of Proposition~\ref{prop:ambientIII}. On a component with empty family and negative old faces use the last assertion of that proposition. In the remaining case the component is a single piece whose boundary consists of tori. Use the marked hyperbolic or Seifert test above, with Lemma~\ref{lem:stripIII} on every exposed marked torus. Throughout, if a complementary annulus carries an old face name, check its image too. It is specified by adjacency to a named end. If a torus has no strips, check its own name. This verifies the prescribed assignments of all old faces.

Acceptance now supplies oriented maps on the actual annular cut with precisely the recorded end pairings. Lemma~\ref{lem:patchglueIII} adjusts these maps simultaneously, giving an oriented homeomorphism respecting each original name. This argument also covers self-incidences. Conversely a homeomorphism transports the model systems and labels. The simultaneous weight bound in Section~\ref{sec:cutIII}, followed by Lemma~\ref{lem:afterannIII}, provides the two successive normal certificates. The number of stages and pieces depends only on $M$. All tests consequently have polynomial cost. Canonicity of an input system is used only to obtain witnesses on positive inputs.
\end{proof}

\Needspace{9\baselineskip}
\section{Sphere and disc reductions with boundary labels}\label{sec:compressionIII}

A boundary label specifies a connected surface. It imposes no parametrisation on that surface. The distinction is important when reconstructing a manifold by attaching handles. Even two boundary components of the same genus need not be interchangeable by a homeomorphism.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:compressionIII}
Assume that oriented recognition with boundary labels is in $\NP$ for each fixed connected compact oriented irreducible three-manifold with empty or incompressible nonspherical boundary. Then oriented labelled recognition is in $\NP$ for every fixed compact oriented three-manifold. Ordinary recognition is in $\NP$ for every fixed compact orientable three-manifold.
\end{theorem}

\Needspace{7\baselineskip}
\subsection{The information retained by a single cut}

We first record a consequence of the cutting procedures of Lackenby and Yazdi \cite[Theorems~8.2, 8.3 and 8.6]{LYcut}. The labels needed below can be recovered without locating every simplex of a disc copy in the new triangulation.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:onedisc}
Let $X$ be connected, compact and oriented, with named boundary components. Suppose that a connected normal sphere in the interior or a properly embedded normal disc $D$ is specified by normal coordinates. In time polynomial in the number $t$ of tetrahedra and the bit length of the coordinates, one can construct a triangulation of the oriented cut manifold and retain the names of all untouched boundary components. For a sphere one can identify the two new spheres as an unordered pair. For a disc one can determine the old component meeting $D$ and the number of disc copies on each resulting boundary component.
\end{lemma}
\begin{proof}
Use the construction of \cite[Section~8]{LYcut} with zero auxiliary cocycle. The unmarked triangulation uses at most $200t$ tetrahedra. We explain why the extra information can be retained in polynomial time.

Write $B$ for the parallelity bundle in the cut manifold and $G$ for the closure of its complement. In the induced handle structure the nonparallel handles are read at the ends of stacks of parallel elementary discs or arcs and between different types. Keep their original addresses and induced orientations. The output in \cite[Theorem~9.3 and the description preceding it]{Lack} specifies the vertical attachments to $G$, including the order and incidence of attaching squares and free strips. For a product interval bundle it specifies how the two horizontal sheets meet these attachments.

To see why these data suffice for an oriented replacement relative to $G$, choose one horizontal sheet in a product bundle. This orients the interval fibres and hence, using the total orientation, the base. The given attaching squares then specify compatible cyclic orders on the corresponding boundary circles of the base. Fill any gaps between consecutive prescribed intervals by homeomorphisms of intervals. The boundary identifications extend over a model base of the same genus, by the classification of surfaces with boundary and isotopy in collars. The lift respecting the chosen interval ends preserves total orientation. For a twisted bundle the base is nonorientable and its orientation double cover is the horizontal boundary. In this case one can change the local sign at each boundary circle separately. Cap that circle by a disc, push this disc once around a one-sided loop avoiding the other capped discs, and remove it again. The resulting base identification lifts to the orientation interval bundle with the fibre sign determined by the total orientation. These constructions realise the given attachments, with interval reparametrisations extended over collars. The replacement therefore preserves the induced orientation on every component meeting $G$.

If an entire component is an interval bundle, its horizontal boundary consists of whole copies of the disc or sphere. For a product these give $D^2\times I$ or $S^2\times I$. In the twisted case the connected orientation cover cannot be a disc, by Euler characteristic, and a sphere cover gives the orientable interval bundle over $\mathbb{R}P^2$. The latter is $\mathbb{R}P^3$ minus an open ball, as is seen by taking a neighbourhood of the standard projective plane. Each of the three possibilities admits an orientation reversal. In the projective case one can use a reflection commuting with the antipodal map and preserving a ball about a fixed point in the quotient. No untouched boundary component lies in such a bundle.

Indeed, the vertical strips on the old boundary run between arcs of the cutting surface. On a boundary component disjoint from that surface, keep a patch near an old vertex in the explicitly retained cells. Its image locates the unique boundary component carrying the old name. After a sphere cut the two unnamed components are exactly the two new spheres. For a disc cut the boundary arcs identify the old surface $F$ meeting the disc. The unnamed components are obtained from $F$ by cutting along $\partial D$ and capping the two resulting circles. If there is one component it contains both disc copies. If there are two, each contains one. This description applies even to an inessential $\partial D$.

All the extra records are attached to the explicit cells and to the bundle data in the cited algorithms. Their running times are polynomial in $t$ and $\log(2+w)$, where $w$ is the weight of the normal surface. Since $w$ is at most four times the sum of its coordinates, this has the required bit complexity.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Bounded sequences and reconstruction}

\begin{proof}[Proof of Theorem~\ref{thm:compressionIII}]
First suppose the target $M$ is connected. Check the input for connectedness, orientation and the prescribed boundary data, including all genera. Cap each spherical boundary component by the cone on its triangulation, both on the input and on the model. Keep the list of names that have been removed. Capping loses no information needed for this recognition problem. In a connected manifold any two ordered systems of the same finite number of disjoint interior balls are ambiently isotopic, relative to the boundary. Shrink each ball in a collar, move the small balls successively along arcs avoiding the others, and expand them at their prescribed destinations. Auxiliary intermediate positions may be used to keep all destinations free. Thus an oriented labelled identification of the capped manifolds can be adjusted to carry each cap to the specified cap.

\smallskip\noindent\emph{Bounds on positive inputs.}
In the capped model $\widehat M$ perform nontrivial spherical reductions, cutting on a sphere and capping both copies, until all components are irreducible. Kneser's finiteness lemma \cite{Kn}, in the form of \cite[Lemma~1]{HMroot}, bounds the number of steps by a constant depending on $\widehat M$. Next cut the irreducible components on properly embedded discs with essential boundary. Each such cut preserves irreducibility. A sphere in the cut interior bounds a ball in the old manifold. The disc is connected, misses this sphere and meets the old boundary, so it misses the ball. Each disc cut strictly decreases
\[
                   \sum_{F\text{ a boundary component}} g(F)^2 .
\]
A nonseparating boundary circle lowers genus by one. A separating essential circle splits a genus into two positive genera. Hence the combined number of operations is bounded by a constant $b_M$. All intermediate component and boundary counts are bounded as well.

An irreducible connected manifold with a spherical boundary component is a ball, by pushing the sphere into a collar and applying irreducibility. Otherwise the loop theorem of Papakyriakopoulos \cite{Pap57a,Pap57b}, in the form of \cite[Theorem~1.2 in the preprint]{AFW}, gives incompressible boundary at the end of the procedure. The sphere-and-disc root theorem of Hog-Angeloni and Matveev \cite[Theorem~4]{HMroot} fixes the terminal unlabelled, unoriented types up to deletion of balls and three-spheres. Include both orientations and all labellings of these types, and allow balls and three-spheres up to the bound on the number of components. The resulting list is finite. Three-sphere recognition is in $\NP$ by Ivanov and Schleimer \cite{Iv,Sch}. A ball is recognised by checking for a single spherical boundary component and testing its cap for $S^3$. Both exceptional types admit orientation reversal.

\smallskip\noindent\emph{Encoding the reductions.}
Use one connected normal surface at each step. When a component with no spherical boundary is reducible, a complete system as in \cite[Theorem~8.8]{LYcut} must be nonempty. A sphere from it has weight at most $2^{185t^2}$ in a triangulation of size $t$. This is the version of King's bound \cite[Lemma~4]{King} for compact manifolds used by Lackenby and Yazdi. For a boundary-reducible irreducible component one can take a compressing disc of weight at most $28t\,2^{7t-1}$ by \cite[Theorem~8.9]{LYcut}, using Jaco and Tollefson \cite[Theorem~6.2]{JT} and the coordinate bound \cite[Lemma~3.2]{HL}. These weights give polynomial-bit coordinates since at most $O(t)$ elementary disc corners are incident to any one intersection with the one-skeleton.

At each step verify the matching equations, quadrilateral constraints, connectedness, Euler characteristic and presence or absence of boundary using the interval-orbit algorithm of Agol, Hass and Thurston \cite{AHT}. With connectedness, Euler characteristic two gives a sphere and Euler characteristic one with nonempty boundary gives a disc. Apply Lemma~\ref{lem:onedisc}, capping the new spheres in the spherical case and assigning distinct temporary names to the compressed boundary components in the disc case. Keep the incidence of the new components and names at every step. The number of iterations is at most $b_M$, so the successive polynomial size and time bounds compose to polynomial bounds in the initial size.

\smallskip\noindent\emph{Why the record determines the manifold.}
Reverse the operations starting with the terminal oriented labelled types. The inverse of a disc cut attaches a three-dimensional one-handle at the two recorded locations. An ordered pair of disjoint discs in one named connected surface, or one disc in each of two named surfaces, is unique up to boundary isotopy. Such isotopies extend in collars. The orientation fixes the attaching type. After choosing coherent coordinates on the two ends of $D^2\times I$, the differences between any two oriented choices are orientation-preserving disc maps. They can be joined by an isotopy, first on the boundary circles and then relative to the boundary by Alexander's trick \cite{Alex}, shrinking the support into a concentric disc of radius tending to zero. This gives a homeomorphism of the attached handles. Restore the original name of the affected boundary component. Neither the equality of two genera nor the connectedness of the cut manifold creates an extra identification.

The inverse of a sphere reduction removes the two recorded caps and identifies their boundary spheres by an orientation-reversing map in the induced orientations. Interior ball positions are immaterial by the isotopy above. Any two of these sphere maps are isotopic by the classification of sphere homeomorphisms \cite{FM}. This operation is the oriented connected sum when the two caps lie in different components. Otherwise it adds an $S^2\times S^1$ summand. All components use the orientations induced from the input throughout the reconstruction.

\smallskip\noindent\emph{The finite table.}
There are finitely many records of length at most $b_M$, up to renaming temporary labels, with terminal types from the fixed list. Store those reconstructing $\widehat M$ with its orientation and surviving labels. This is fixed finite information for a single language. The verifier checks the cuts, verifies the terminal types by the hypothesis or the sphere and ball tests, and checks the resulting record in this table. A positive input has a record by the preceding bounds and the root theorem. Conversely, the record reconstructs the actual input after capping, and the table gives the same oriented labelled type for the model. The cap adjustment completes the identification. This soundness argument allows arbitrary verified sphere or disc cuts, so we need no separate certificate of their essentiality.

For ordinary recognition guess a global orientation of the connected input and a bijection on the boundary components. For disconnected targets first check the component count, guess a bijection on the connected components, and apply the connected argument to each. The empty target has an immediate test.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Theorem~\ref{thm:leafIII} supplies the hypotheses of Theorem~\ref{thm:compressionIII} for the finitely many terminal targets. The latter theorem gives both recognition bounds.
\end{proof}

\Needspace{9\baselineskip}
\section{Polynomial reductions for spherical targets}\label{sec:degreeIII}

The comparisons in this section are independent of the general upper bound. Lackenby and Schleimer \cite[Theorems~1.1 and~1.2]{LS} established the $\NP$ bound for recognising the spherical geometry and an $\FNP$ algorithm for naming a spherical manifold. Here we compare individual recognition languages by deterministic polynomial-time many-one reductions. We ignore orientation in these languages. Put $\Sigma=S^3/I^*$, the Poincar\'e homology sphere, where $I^*$ is the binary icosahedral group. Write $M^\circ_r$ for $M$ with the interiors of $r$ disjoint balls deleted, allowing $r=0$.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:sphdegree}
For every fixed connected closed spherical three-manifold $M$ and fixed $r\geq 0$,
\[
 R_{S^3}\ \leq_m^{\mathsf P}\ R_{M^\circ_r}
 \ \equiv_m^{\mathsf P}\ R_M\ \leq_m^{\mathsf P}\ R_\Sigma .
\]
If $\pi_1 M$ is solvable, then $R_M\equiv_m^{\mathsf P} R_{S^3}$. This includes every fixed lens space. Thus $S^3$ and $\Sigma$ realise the least and greatest degrees among these targets. The two degrees may coincide.
\end{theorem}

\Needspace{7\baselineskip}
\subsection{The classification and the cover constructions}

We recall the precise classification facts in use. By elliptisation \cite{Per1,Per2,Per3,MT}, a closed connected orientable three-manifold with finite fundamental group is spherical. In this class a noncyclic fundamental group determines the unoriented homeomorphism type \cite[Theorems~1.12 and~2.2 in the preprint]{AFW}, \cite[Chapter~6]{Orlik72}. For a nontrivial cyclic group of order $n$ the possibilities are lens spaces $L(n,q)$ and the parameter $q$ is taken up to sign and inversion modulo $n$ \cite{Reid35}, \cite[Fact~2.3]{LS}. In the spherical group list of Hopf \cite{Hopf26}, the nonsolvable groups are precisely
\begin{equation}\label{eq:nonSolv}
                  I^*\times C_m,\qquad \gcd(120,m)=1 ,
\end{equation}
where $C_m$ is the cyclic group of order $m$ \cite[Theorem~3.1]{EvM}. The group $I^*$ is perfect of order $120$, with centre $C_2$ and quotient by its centre isomorphic to $A_5$. See \cite[Proposition~2.1 and the tables in Section~2]{GWZ} and \cite[pp.~12--13 in the preprint]{AFW}.

We will repeatedly construct the cover associated to a finite quotient of bounded order. Choose a spanning tree in the one-skeleton. The remaining edges give generators and the triangle boundaries give relations, with tree edges assigned the identity. Given a generating tuple in a group $Q$ satisfying these relations, label the lifts of every vertex by $Q$ and lift each directed edge by right multiplication by its label. The relations ensure that triangles and tetrahedra lift consistently. The result is the connected regular cover for the kernel. For a finite abelianisation we obtain the generating images by Smith normal form with change-of-basis matrices \cite{KB}. The construction is performed only after checking the required bound on the order. In particular the procedure runs in polynomial time on negative as well as positive inputs.

\begin{proof}[Proof of Theorem~\ref{thm:sphdegree}]
Proposition~\ref{prop:lower} gives the first reduction. To puncture a closed input, replace the interior of a tetrahedron by a fixed triangulated punctured ball with $r$ inner spheres and matching outer boundary, subdividing if necessary. Conversely, check for exactly $r$ spherical boundary components and no others, and cap them by cones. The isotopy of systems of balls gives correctness. In each direction also check connectedness, orientability and validity of the input. A failed check anywhere in a reduction produces a fixed negative instance of its destination language. It remains to consider connected closed orientable inputs $X$.

\smallskip\noindent\emph{Solvable groups.}
Let $G=\pi_1 M$ and set $G_0=G$, $G_{i+1}=[G_i,G_i]$, with $G_d=1$. Starting at $X_0=X$, for $i<d$ require
\[
                    H_1(X_i;\Z)\cong G_i/G_{i+1}.
\]
Construct $X_{i+1}\to X_i$ from the kernel of abelianisation. The successive indices are fixed and their product is $|G|$. By induction the composite $X_d\to X$ corresponds to the $d$th derived subgroup of $\pi_1 X$. It is regular because this subgroup is characteristic. Determine its deck group by computing the permutations of a fibre that commute with the monodromy permutations of the generators. Indeed, commuting is precisely the condition for a permutation of this fibre to extend by path lifting to a deck transformation. The fibre has fixed cardinality. Compute the multiplication table by composition and require it to give a group isomorphic to $G$.

If $X\cong M$ all checks pass and $X_d\cong S^3$. Conversely, if $X_d\cong S^3$ then it is the universal cover and the checked deck group is $\pi_1 X$. Thus for noncyclic $G$ we may output $X_d$ by the classification above. For $G=1$ the output is $X$.

For cyclic $G$ of order $n>1$, choose a deterministic orientation of $X$ and run Kuperberg's lens space naming algorithm \cite[Theorem~1.1]{KupLens} with a polynomial time limit valid for promised inputs. Require an output identifying the fixed unoriented lens type, allowing sign and inversion of the lens parameter. Failure or timeout gives a negative instance. Otherwise output $X_d$. A positive input satisfies the promise. If the output is a sphere, the deck group check and elliptisation guarantee that $X$ was a lens space, so the naming algorithm was correct on this input. This proves the reduction to $R_{S^3}$ without assuming a promise on the original language.

\smallskip\noindent\emph{Nonsolvable groups.}
Write $G$ as in \eqref{eq:nonSolv}. Require $H_1(X;\Z)\cong C_m$ and output the connected cover $Z\to X$ given by the kernel of abelianisation. Its degree is $m$. For $X\cong M$ the group upstairs is $I^*$, so $Z\cong\Sigma$. Conversely, if $Z\cong\Sigma$, the group $\pi_1X$ has order $120m$ and contains the nonsolvable subgroup $I^*$. Elliptisation and \eqref{eq:nonSolv} force $\pi_1 X\cong I^*\times C_m$. The noncyclic classification gives $X\cong M$. For the solvable case compose the reduction to $R_{S^3}$ with Proposition~\ref{prop:lower} for $\Sigma$.
\end{proof}

Taking $r=0$ in Theorem~\ref{thm:sphdegree} and applying Proposition~\ref{prop:lower} proves Theorem~\ref{thm:compare}.

\Needspace{5\baselineskip}
\begin{corollary}\label{cor:frontierIII}
For $\mathcal C=\mathsf P$ or $\mathcal C=\coNP$ the following equivalences hold.
\begin{enumerate}
\item $R_{S^3}\in\mathcal C$ if and only if some nonempty fixed compact orientable target other than $S^3$ has recognition in $\mathcal C$.
\item $R_\Sigma\in\mathcal C$ if and only if every fixed connected spherical target has recognition in $\mathcal C$.
\end{enumerate}
\end{corollary}
\begin{proof}
In the first assertion use $\mathbb{R}P^3$ for the forward implication and Proposition~\ref{prop:lower} for the converse. The second follows from Theorem~\ref{thm:sphdegree}, since the class of targets includes $\Sigma$. Both complexity classes are closed under polynomial-time many-one reductions.
\end{proof}

\Needspace{7\baselineskip}
\subsection{An unambiguous verification relative to sphere recognition}

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:upIII}
Every language in Theorem~\ref{thm:sphdegree} belongs to $\mathsf{UP}^{R_{S^3}}$, with at most one oracle query on each computation path.
\end{proposition}
\begin{proof}
An unambiguous polynomial-time machine has at most one accepting computation on each input. Apply the deterministic reduction to $R_\Sigma$. Check that the resulting input is closed, connected and orientable. Order the generators of its group presentation deterministically. Guess their images in a fixed ordered copy of $I^*$ using a unique fixed-length encoding for each tuple. Check all relators and surjectivity. Require that the tuple be lexicographically least among its images under postcomposition by $\operatorname{Aut}(I^*)$. This comparison takes polynomial time since the group is fixed.

Build the associated regular cover and ask whether it is a three-sphere. Accept precisely for an affirmative answer. The kernel must then be trivial, so the epimorphism is an isomorphism and the base is $\Sigma$. Conversely, for $\Sigma$ all isomorphisms onto $I^*$ lie in a single orbit under postcomposition. Exactly one tuple therefore accepts. There are no other nondeterministic choices.
\end{proof}

The argument gives another proof of the $\NP$ bound for these fixed languages, since a positive sphere query can be certified by \cite{Iv,Sch}. The use of a guessed epimorphism leaves open a deterministic many-one reduction from $R_\Sigma$ to $R_{S^3}$. The abelianisation tower for $\Sigma$ stops at once. In a related direction Kuperberg and Samperton \cite[Corollary~1.2 in the preprint]{KSz} prove $\NP$-completeness of detecting a nontrivial homomorphism to a fixed nonabelian simple group, even for integral homology spheres. Their result applies to $A_5$. It does not give hardness for recognising $\Sigma$, where the topology of the associated cover is crucial.

\Needspace{7\baselineskip}
\subsection{Negative certificates for spherical targets}

The next statement uses the same number-theoretic input as the sphere recognition bound of Baldwin and Sivek \cite{BS}. Cureton and Thorner \cite{CT} report a formal proof of a zero-free half-plane with $\operatorname{Re}s>31/32$. We follow Baldwin and Sivek in making the required hypothesis explicit. The deterministic reductions above do not use it.

\Needspace{5\baselineskip}
\begin{corollary}\label{cor:bs}
Assume the zero-free region in \cite[Hypothesis~1.2]{BS}, namely that there is an $\epsilon>0$ such that for every number field $K$ the Dedekind zeta function $\zeta_K(s)$ has no zero with $\operatorname{Re}s>1-\epsilon$. Then $R_{M^\circ_r}$ lies in $\NP\cap\coNP$ for every fixed connected closed spherical three-manifold $M$ and every fixed $r\geq 0$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:sphdegree} and Proposition~\ref{prop:upIII}, it suffices to give polynomial certificates for $X\not\cong\Sigma$. Validity, connectedness, closedness, orientability and integral homology are tested directly. Thus assume that $X$ is an integral homology sphere. One possible certificate is a positive certificate for $X\cong S^3$ from \cite{Iv,Sch}.

If $X\not\cong S^3$, Zentner's theorem \cite[Theorem~9.4 in the preprint]{Zen} gives an irreducible representation of $\pi_1X$ in $\mathrm{SL}_2(\mathbb C)$. Its image is nonabelian, since commuting complex matrices have a common eigenline. The small-prime argument of Kuperberg \cite{KupUnk}, in the form of \cite[Theorem~2.2]{BS} under the stated hypothesis, gives a representation with nonabelian image in $\mathrm{SL}_2(\mathbb F_p)$ for a prime $p$ of polynomial bit length. Here the spanning-tree presentation has length polynomial in the triangulation size.

The second form of certificate begins with generator matrices modulo an integer $q\geq2$ of polynomial bit length. Test that they have determinant one, satisfy the relators and include a noncommuting pair. It suffices to allow arbitrary $q$, since every such list defines a homomorphism to a finite group and the existence argument supplies a prime modulus. Starting with the identity, close the list of reached elements under multiplication by the generators and their inverses. Stop upon reaching $121$ distinct elements or exhausting the image. This requires only polynomially many matrix operations with polynomial-bit entries.

If $121$ elements are reached, then $X\not\cong\Sigma$ since $|I^*|=120$. Otherwise compute the multiplication table of the image $Q$. The only nontrivial quotients of $I^*$ are $I^*$ and $A_5$. Indeed the image of a normal subgroup in $A_5$ is trivial or all of $A_5$ by simplicity. In the second case the corresponding quotient of $I^*$ is generated by the image of its centre, hence is abelian and therefore trivial by perfectness. In the first case the subgroup lies in the centre of order two. Thus if $Q$ is neither of the two possible groups, accept the negative certificate.

In the remaining cases construct the regular cover $Y\to X$ for the kernel of the verified homomorphism. For $\Sigma$ the required cover types are
\[
\begin{array}{c|c|c}
 Q & \text{covering degree} & \text{type of }Y\\ \hline
 I^* &120&S^3\\
 A_5 &60&\mathbb{R}P^3 .
\end{array}
\]
In the second row the kernel has order two. Conversely, either displayed cover type forces $|\pi_1 X|=120$ by the index formula. Since $X$ is an integral homology sphere, $\pi_1 X$ is perfect. A solvable perfect group is trivial. Thus elliptisation, \eqref{eq:nonSolv} and the noncyclic classification force $X\cong\Sigma$.

Require a certificate that $Y$ fails the test in its row. In the second row first reduce $\mathbb{R}P^3$ recognition to sphere recognition using Theorem~\ref{thm:sphdegree}. In both rows a negative sphere certificate is available by \cite[Theorems~1.1 and~1.3]{BS}. The cover has bounded degree, so the additional certificate and all verification times have polynomial bounds. The converse just proved ensures that a negative input always admits the required certificate whenever this branch is reached. No branch can accept for $\Sigma$.
\end{proof}

\Needspace{9\baselineskip}
\section*{Scope and further questions}
\addcontentsline{toc}{section}{Scope and further questions}
The tables used here depend on a single target. Even a procedure constructing all of them would need quantitative bounds on their sizes to give a useful uniform result. Two issues remain separate. Can one avoid the fixed finite quotient chosen by compactness in the Seifert argument? Can one recognise the Poincar\'e homology sphere by a deterministic many-one reduction to three-sphere recognition? The second question already occurs among closed geometric targets. The results above leave open the general deterministic complexity of recognition and the existence of negative certificates for arbitrary fixed targets.

\Needspace{9\baselineskip}
\section*{Use of artificial intelligence}
The author selected the problem and directed the investigation. OpenAI's ChatGPT and Codex generated substantial parts of the mathematical arguments and most of the exposition. They were also used to search the literature, check arguments and citations, and prepare the \LaTeX{} source. These checks do not constitute independent human review or formal verification. The proofs do not rely on an enumeration of examples.

\Needspace{9\baselineskip}
\phantomsection
\end{document}